\documentclass{article}

\usepackage{arxiv}
\usepackage{paper}
\RequirePackage{amsthm}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\usepackage{xstring}
\usepackage{needspace}
\newcommand{\rev}{d81f01849f3eec5bd81c005be8a2d44f61cec65f7f05fb9013ffd9a01ec01e58}

\newcommand{\N}{\mathbb N}
\newcommand{\Rl}{\mathbb R}
\newcommand{\nset}[1]{[#1]}

\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\card}[1]{\lvert #1\rvert}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\newcommand{\cl}[1]{\lceil #1\rceil}
\newcommand{\FM}[3]{\mathcal M_{#1}(#2,#3)}
\newcommand{\dm}[1]{d_{#1}}
\newcommand{\hr}[1]{h_{#1}}
\newcommand{\rk}[1]{r_{#1}}
\newcommand{\act}[2]{#1_{#2}}
\newcommand{\pad}[1]{\widetilde{#1}}
\newcommand{\blk}[3]{D(#1,#2,#3)}
\newcommand{\one}{I_1}
\newcommand{\close}[1]{\sim_{#1}}
\newcommand{\jim}[2]{E_{#1}(#2)}
\newcommand{\tup}{\mathcal U}
\newcommand{\Kr}[2]{\Lambda_{#1}(#2)}
\newcommand{\RT}{R_{12}}
\newcommand{\HC}[1]{H(#1)}
\newcommand{\Bt}[1]{B_{#1}}
\newcommand{\aclo}[1]{\overline{#1}}
\newcommand{\matmap}[2]{#1(#2)}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\Syl}{Syl}
\DeclareMathOperator{\Sub}{Sub}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\cols}{cols}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\pr}{pr}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\spn}{span}
\DeclareMathOperator{\finrank}{finrank}

\makeatletter
\renewcommand{\@maketitle}{%
  \vbox{%
    \hsize\textwidth
    \linewidth\hsize
    \@toptitlebar
    \centering
    {\LARGE\sc \@title\par}
    \@bottomtitlebar
    \begin{tabular}[t]{c}\bf\@author\end{tabular}%
    \vskip 0.15in
  }%
}
\makeatother

\title{Finite rank tests for hyperfinite families of modules and a counterexample to Elek's rank approximation conjecture}

\author{Yifeng Li\,\orcidlink{0009-0001-3340-8104}\\
  Department of Information Engineering and Computer Science\\
  University of Trento, Trento, Italy\\
  \texttt{yifeng.li@studenti.unitn.it}}

\date{}

\renewcommand{\shorttitle}{Finite rank tests for hyperfinite families of modules}

\hypersetup{
  pdftitle={Finite rank tests for hyperfinite families of modules and a counterexample to Elek's rank approximation conjecture},
  pdfauthor={Yifeng Li},
  pdfsubject={For a field K, a K-algebra R, a matrix A over R with l columns and a nonzero finite-dimensional left R-module M, r\_M(A) is the K-dimension of AM\textasciicircum l divided by dim M; a set of modules is hyperfinite if for every eta > 0 there is b such that every member M has independent submodules of dimension at most b whose sum has dimension at least (1 - eta) dim M; for K finite and R finite-dimensional, for every hyperfinite set H and every epsilon > 0 there are finitely many matrices and delta > 0 such that every M in H and every nonzero N with dim M / dim N in [1 - delta, 1 + delta] and ranks on these matrices differing by less than delta have isomorphic submodules of dimensions at least (1 - epsilon) dim M and (1 - epsilon) dim N, and the same holds for every metric inducing the pointwise topology on Sylvester rank functions; with hyperfiniteness defined by uniformly bounded summands, finite rank tests fail over every infinite field for the two-arrow Kronecker algebra, and over countably infinite fields the metric assertion also fails; for K finite and R finite-dimensional, every homomorphism F from a direct sum B of copies of fixed modules A\_c into a module Y has dim ker F at least the deficiency of every tuple of subspaces of the A\_c, and some F has q\textasciicircum(dim ker F) <= L q\textasciicircum beta when beta bounds all deficiencies and L is the number of tuples, a sequence of nonzero modules whose ranks approach those of a hyperfinite sequence is hyperfinite, and if all modules form a hyperfinite set, every stable parameter is testable; over every finite field K there is a homomorphism from K x Lambda, Lambda the twelve-arrow Kronecker algebra, into a regular rank algebra with an exhaustive Folner sequence whose induced rank is a pointwise limit of ranks of nonzero modules but no such limit along a hyperfinite sequence},
  pdfkeywords={Sylvester rank functions, finite-dimensional algebras, hyperfinite families of modules, amenable algebras, Kronecker algebras, property testing, formal verification}
}

\setlist[enumerate]{align=left}

\begin{document}
\maketitle

\begin{abstract}
For a field $K$, a $K$-algebra $R$ and a matrix $A\in R^{k\times l}$, and for a nonzero
finite-dimensional left $R$-module $M$, write $r_M(A)=\dim_K(AM^l)/\dim_KM$ and $d_M=\dim_KM$. A set
of modules is hyperfinite if for every $\eta>0$ there is $b$ such that each member $M$ has
independent submodules of dimension at most $b$ with sum of dimension at least $(1-\eta)d_M$. Let
$K$ be finite and $\dim_KR<\infty$. For every hyperfinite set $H$ and $\varepsilon>0$ there are
finitely many matrices and $\delta>0$ such that every $M\in H$ and nonzero $N$ with
$\abs{d_M/d_N-1}\le\delta$ and ranks on them differing by less than $\delta$ have isomorphic
submodules of dimensions at least $(1-\varepsilon)d_M$ and $(1-\varepsilon)d_N$; likewise for every
metric inducing the pointwise topology on Sylvester rank functions. With hyperfiniteness defined by
uniformly bounded summands, finite rank tests fail over every infinite field for the two-arrow
Kronecker algebra. Over countably infinite fields the corresponding metric assertion also fails.
For $K$ finite and $\dim_KR<\infty$ we bound the least kernel of homomorphisms from sums of copies of
fixed modules into a module by deficiencies of subspace tuples, ranks approaching those of a
hyperfinite sequence force hyperfiniteness, and if all modules form a hyperfinite set, every stable
parameter is testable.
Over every finite field we construct a homomorphism from $K\times\Lambda_{12}(K)$, where
$\Lambda_{12}(K)$ is the twelve-arrow Kronecker algebra, into a regular rank algebra with an
exhaustive F{\o}lner sequence whose induced rank is a pointwise limit of ranks of nonzero modules
but cannot be obtained as such a limit along any hyperfinite sequence. The results are formalised in Lean~4.
\end{abstract}

\keywords{Sylvester rank functions, finite-dimensional algebras, hyperfinite families of modules,
amenable algebras, Kronecker algebras, property testing, formal verification}

\section{Introduction}\label{sec:intro}

% Introduction
Let $K$ be a field and $R$ a $K$-algebra. A module $M$ over $(K,R)$ of finite dimension $\dm M$
over $K$ lets every matrix $A$ over $R$ with $l$ columns and $k$ rows act as a $K$-linear map
$M^l\to M^k$, and the normalised rank $\rk M(A)$ is the dimension of its image divided by $\dm M$
(\cref{def:normrank}). For a finite field $K$ and $\dim_KR<\infty$, Elek records that $\rk M$ is a
Sylvester matrix rank function for every module $M\ne0$, and he studies the compact space of
Sylvester functions with the topology of pointwise convergence and, inside it, the rank spectrum
of $R$, the functions pulled back from homomorphisms of $R$ into rank algebras
\cite[Section~1, pp.~3--4]{Elek2016v2}. Two of his questions on this space are the subject of the
present paper.

The first question asks how much of a module its ranks determine. Elek calls a set of modules
hyperfinite if for every $\eta>0$ there is a finite list $N_1,\dots,N_t$ of modules such that every
module $M$ of the set has a submodule of dimension at least $(1-\eta)\dm M$ isomorphic to a direct
sum of copies of $N_1,\dots,N_t$, and he says that an algebra of infinite representation type has
amenable representation type if the set of all its modules is hyperfinite
\cite[Section~1, p.~5]{Elek2016v2}. His Conjecture~1 \cite[p.~5]{Elek2016v2} states that for such
an algebra and a metric $d_R$ inducing the topology of the Sylvester rank functions, for every
$\varepsilon>0$ there is $\delta>0$ such that any two modules $M$ and $N$ with
$1-\delta\le\dm M/\dm N\le1+\delta$ and $d_R(\rk M,\rk N)<\delta$ have isomorphic submodules of
dimensions at least $(1-\varepsilon)\dm M$ and $(1-\varepsilon)\dm N$. His Theorem~1
\cite[p.~6]{Elek2016v2} proves this for string algebras; the path algebra of the two-arrow
Kronecker quiver is a string algebra \cite[Section~10, Example~3, p.~30]{Elek2016v2}, and string
algebras are of hyperfinite type \cite[Proposition~10.1, p.~31]{Elek2016v2}. In the journal edition
\cite{Elek2017} this conjecture is Conjecture~2, and the question on representations below is
Conjecture~3; Theorem~1 is stated in the countable-field setting, while Section~11 fixes a finite
field for the proof in Sections~11--13. Elek also gives the conjecture an interpretation in property
testing: a module parameter is stable if it changes little under passing to a submodule of almost
full dimension and has a limit along the powers of every module
\cite[Definition~14.1, p.~39]{Elek2016v2}, it is testable if it can be computed up to $\varepsilon$
from the ranks of finitely many matrices known up to $\delta$ on modules of large dimension
\cite[Definition~14.2, p.~42]{Elek2016v2}, and his Theorem~8 \cite[p.~42]{Elek2016v2} states that
if Conjecture~1 holds for $R$, then every stable parameter is testable. Among his examples of
stable parameters is the normalised dimension of $\Hom_R(Q,M)$ for a fixed module $Q$
\cite[Proposition~14.1, p.~40]{Elek2016v2}.

The second question concerns representations. A rank algebra is a von Neumann regular $K$-algebra
with a Sylvester rank function that vanishes only on zero matrices, and a homomorphism $\rho$ from
$R$ into a rank algebra $(S,r)$ pulls $r$ back to the function $A\mapsto r(\matmap\rho A)$ on
matrices over $R$ \cite[Section~1, pp.~3--4]{Elek2016v2}. A countable-dimensional algebra is
called amenable if it has finite-dimensional subspaces $W_n$ with
$\dim(W_n+aW_n)/\dim W_n\to1$ for every element $a$ \cite[Section~7, p.~19]{Elek2016v2}. Elek calls
a pulled-back rank amenable if it is the pointwise limit of the ranks along a hyperfinite sequence
of modules \cite[Definition~1.1, p.~6]{Elek2016v2}, and his Conjecture~2
\cite[p.~6]{Elek2016v2} states that every rank pulled back from an amenable rank algebra has this
property. His Theorem~5 \cite[p.~20]{Elek2016v2} proves it for infinite-dimensional
representations into matrix algebras $\Mat_{l\times l}(D)$ over a countable-dimensional amenable
skew field $D$.

Over finite fields we prove the implication of Conjecture~1 for every finite-dimensional algebra in
a one-sided form (\cref{thm:close}(a)). The strengthening over the conjecture is the hypothesis: only
one of the two modules is required to lie in a hyperfinite set, and the other module is arbitrary.
The single finite list of test matrices in \cref{thm:close}(a)(ii), which serves in all dimensions,
is a formulation of this strengthening, and \cref{thm:close}(a)(iii) is the form with a compatible
metric. By \cref{rem:finite-list}, over finite fields the hyperfinite sets of \cref{def:hyperfinite}
are those with the finite-list property of \cite[p.~5]{Elek2016v2}, written with injective maps,
and by \cref{thm:close}(a) with $H=\FM wKR$ the implication of the conjecture holds for all pairs of modules whenever the set of all
modules is hyperfinite.

Over an infinite field we keep the definition of hyperfiniteness by uniformly bounded summands of
\cref{def:hyperfinite}. Eckert shows that the path algebra of the two-arrow Kronecker quiver has
amenable representation type over every field \cite[Theorem~6, p.~2]{Eckert2022}. For this
definition, \cref{thm:close}(b) shows that finite rank tests fail for $\Kr2K$ over every infinite field
already on one hyperfinite set of modules of dimension $2$, and that over a countably infinite field
the metric tolerance fails as well. By \cref{prop:infinite-fields}(d) and (e) the witnesses can be
taken in every positive even dimension inside one hyperfinite set and for every tolerance $\varepsilon<1/2$
in place of $1/4$. The proof of the metric assertion there works for every compatible metric, and
such metrics exist precisely when $K$ is countable (\cref{sec:finite-metrics,sec:finite-infinite}).

The tools are a bound on the least kernel of a homomorphism from a direct sum of copies of fixed
modules, with an additive error independent of the multiplicities and of the target
(\cref{thm:commonmap}), and a transfer of hyperfiniteness along sequences with approaching
ranks (\cref{thm:transfer}). As an application every stable parameter is testable from noisy ranks
when all modules form a hyperfinite set (\cref{thm:testing}). Finally we construct, over every finite
field, a rank algebra with an exhaustive F{\o}lner sequence and a pulled-back rank that is a limit
of ranks of modules (\cref{cor:approx}) but no limit of ranks along a hyperfinite sequence of
modules (\cref{thm:counterexample}); this answers
Conjecture~2 in the negative.

\subsection{Main results}\label{sec:intro-main}

The objects in the statements are defined in \cref{sec:defs}: modules in $\FM wKR$
(\cref{def:finmod}), matrices in $\Mat R$ and normalised ranks $\rk M$ (\cref{def:mat,def:normrank}),
Sylvester functions, the space $\Syl R$ and compatible metrics (\cref{def:sylvester}),
$\varepsilon$-closeness $M\close\varepsilon N$ (\cref{def:close}), hyperfinite sets
(\cref{def:hyperfinite}), joint images $\jim UY$ (\cref{def:jointimage}), stable and testable
parameters (\cref{def:stable,def:testable}), the Kronecker algebras $\Kr mK$ and $\RT=K\times\Kr{12}K$
(\cref{def:kronecker}), rank algebras (\cref{def:rankalg}) and exhaustive F{\o}lner sequences
(\cref{def:folner}). A hyperfinite set is defined by a uniform bound on the dimensions of
independent submodules that fill all but a fraction $\eta$ of each member.

\begin{theorem}\label{thm:close}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a finite field, $R$ a $K$-algebra with $\dim_KR<\infty$ and $H\subseteq\FM wKR$ a
hyperfinite set.
\begin{enumerate}[label=(\roman*)]
\item For every $M\in\FM wKR$ with $\dm M>0$ the function $\rk M$ is Sylvester.
\item For every real number $\varepsilon>0$ there are $t\in\N$, a list $T_0,\dots,T_{t-1}$ in
$\Mat R$ and a real number $\delta>0$ such that $M\close\varepsilon N$ for every $M\in H$ and every
$N\in\FM wKR$ with $\dm N>0$,
\[
1-\delta\le\frac{\dm M}{\dm N}\le1+\delta\qquad\text{and}\qquad
\abs{\rk M(T_i)-\rk N(T_i)}<\delta\quad\text{for every }i\in\nset t .
\]
\item For every compatible metric $d$ on $\Syl R$ and every real number $\varepsilon>0$ there is a
real number $\delta>0$ such that $M\close\varepsilon N$ for every $M\in H$ and every
$N\in\FM wKR$ with $\dm N>0$ and $1-\delta\le\dm M/\dm N\le1+\delta$ such that $\rk M$ and $\rk N$
lie in $\Syl R$ and $d(\rk M,\rk N)<\delta$.
\end{enumerate}
\item Let $K$ be an infinite field in the universe $u$, and consider modules in
$\FM uK{\Kr2K}$.
\begin{enumerate}[label=(\roman*)]
\item The set $\{M\in\FM uK{\Kr2K}:\dm M=2\}$ is hyperfinite.
\item For every $t\in\N$ and every list $T_0,\dots,T_{t-1}$ in $\Mat{\Kr2K}$ there are
$M,N\in\FM uK{\Kr2K}$ with $\dm M=\dm N=2$ and $\rk M(T_i)=\rk N(T_i)$ for every $i\in\nset t$ such
that $M\close{1/4}N$ does not hold.
\item If $K$ is countable, then for every compatible metric $d$ on $\Syl{\Kr2K}$ and every real
number $\delta>0$ there are $M,N\in\FM uK{\Kr2K}$ with $\dm M=\dm N=2$ such that $\rk M$ and $\rk N$
lie in $\Syl{\Kr2K}$, $d(\rk M,\rk N)<\delta$, and $M\close{1/4}N$ does not hold.
\end{enumerate}
\end{enumerate}
\end{theorem}
% Lean: EpsCloseFiniteFields (B0037/Statements/Main.lean), eps_close_finite_fields (B0037/Main.lean), R0082 (B0037/Verify.lean), thm_close (P0032/Theorems.lean)

In (a)(ii) the list $T$ is the same for all members of $H$ and all dimensions, and $N$ is an
arbitrary module of positive dimension. For $\varepsilon\ge1$ the conclusion $M\close\varepsilon N$
holds for all $M$ and $N$, with zero submodules.
% Lean: epsClose_of_one_le (B0037/FiniteTest.lean)

\begin{theorem}\label{thm:commonmap}
Let $K$ be a finite field with $q$ elements, $R$ a $K$-algebra with $\dim_KR<\infty$, $t\in\N$,
$A_0,\dots,A_{t-1}\in\FM wKR$, $m\colon\nset t\to\N$ and $Y\in\FM wKR$. Let
$B=\prod_{c\in\nset t}A_c^{m_c}$, let $\tup=\prod_{c\in\nset t}\Sub_K(A_c)$ as in
\cref{def:jointimage}, $L=\card\tup$, and $\sigma_m(U)=\sum_{c\in\nset t}m_c\dim_KU_c$ for
$U\in\tup$.
\begin{enumerate}[label=(\alph*)]
\item For every $R$-linear map $F\colon B\to Y$ and every $U\in\tup$,
\[
\sigma_m(U)\le\dim_K\ker F+\dim_K\jim UY .
\]
\item For every $\beta\in\N$ with $\sigma_m(U)\le\dim_K\jim UY+\beta$ for every $U\in\tup$ there is an
$R$-linear map $F\colon B\to Y$ with
\[
q^{\dim_K\ker F}\le L\,q^\beta .
\]
\end{enumerate}
\end{theorem}
% Lean: CommonMapKernel (B0037/Statements/Main.lean), common_map_kernel (B0037/Main.lean), R0083 (B0037/Verify.lean), thm_kernel (P0032/Theorems.lean)

Both parts hold for every $K$-algebra $R$, without the hypothesis $\dim_KR<\infty$, and (a) holds
for every field $K$.
% Lean: common_map_kernel_general, finrank_ker_comp_equiv (P0032/Kernel.lean)
For $\beta\ge\sum_cm_c\dm{A_c}$ the zero map satisfies (b).
% Lean: kernel_zero_of_le (P0032/Kernel.lean)
The number $L$ depends on $q$ and the modules $A_c$ only, not on the multiplicities $m_c$ or on
$Y$. Taking for $\beta$ the largest deficiency $\sigma_m(U)-\dim_K\jim UY$ gives a homomorphism
whose kernel exceeds the lower bound of (a) by at most $\log_qL$ (\cref{cor:deficiency}).

\begin{theorem}\label{thm:transfer}
Let $K$ be a finite field and $R$ a $K$-algebra with $\dim_KR<\infty$. Let $(M_n)_{n\in\N}$ be a
sequence in $\FM{w_1}KR$ and $(N_n)_{n\in\N}$ a sequence in $\FM{w_2}KR$ with $\dm{M_n}>0$ and
$\dm{N_n}>0$ for every $n$, such that
\[
\rk{M_n}(A)-\rk{N_n}(A)\to0\qquad\text{for every }A\in\Mat R .
\]
If $(M_n)$ has hyperfinite range, then $(N_n)$ has hyperfinite range.
\end{theorem}
% Lean: HyperfiniteByRanks (B0037/Statements/Main.lean), hyperfinite_by_ranks (B0037/ByRanks.lean), R0084 (B0037/Verify.lean), thm_transfer (P0032/Theorems.lean)

No relation between $\dm{M_n}$ and $\dm{N_n}$ is assumed, and the ranks need not converge. For
linear representations of a free group of finite rank over a finite field, Elek's Theorem~3
\cite[p.~6]{Elek2015} states that a convergent sequence of representations satisfying the Atiyah
condition is hyperfinite if and only if the skew field of its limit representation is amenable.

\begin{theorem}\label{thm:testing}
Let $K$ be a finite field and $R$ a $K$-algebra with $\dim_KR<\infty$ such that $\FM wKR$ is
hyperfinite. Then every stable parameter $p\colon\FM wKR\to\Rl$ is testable.
\end{theorem}
% Lean: StableTestable (B0037/Statements/Main.lean), stable_testable (B0037/Testing.lean), R0085 (B0037/Verify.lean), thm_testable (P0032/Theorems.lean)

Thus the conclusion of \cite[Theorem~8, p.~42]{Elek2016v2} holds over every finite field when
$\FM wKR$ is hyperfinite, with the estimator reading real numbers within $\delta$ of the ranks of a
finite list of matrices. For the normalised dimension of $\Hom_R(A,M)$ a single test matrix
suffices, over every field and for every algebra of finite dimension (\cref{cor:hom-param}).

\begin{theorem}\label{thm:counterexample}
Let $K$ be a finite field in the universe $u$ and $\RT=K\times\Kr{12}K$. There are a rank algebra
$(S,r)$ over $K$ and a homomorphism of $K$-algebras $\rho\colon\RT\to S$ such that $S$ has an
exhaustive F{\o}lner sequence and such that for every sequence $(N_n)_{n\in\N}$ in $\FM wK\RT$ with
$\dm{N_n}>0$ for every $n$ and hyperfinite range it is not the case that
\[
\rk{N_n}(A)\to r(\matmap\rho A)\qquad\text{for every }A\in\Mat\RT .
\]
\end{theorem}
% Lean: RankAlgebra, ExhaustiveFolner, AmenableRankAlgebraCounterexample (B0037/Statements/Counterexample.lean), amenable_rank_algebra_counterexample (B0037/NoLimit.lean), R0086 (B0037/Verify.lean), thm_counterexample (P0032/Theorems.lean)

The universe $w$ of the modules $N_n$ is arbitrary and independent of $u$, and the matrix at which
the convergence fails may depend on the sequence. The amenability in \cite[Conjecture~2,
p.~6]{Elek2016v2} is the F{\o}lner condition of \cite[Section~7, p.~19]{Elek2016v2}, which is
condition (v) of \cref{def:folner}; conditions (i) to (iv) add that the spaces are
finite-dimensional, increase, contain the unit and exhaust the algebra. The approximation property
asked for is that of \cite[Definition~1.1, p.~6]{Elek2016v2}, a pointwise limit of ranks along a
hyperfinite sequence of modules, which by \cref{rem:finite-list} is the property excluded in
\cref{thm:counterexample} over every finite field for the algebra $K\times\Kr{12}K$. Eckert's
proof of \cite[Proposition~15, pp.~8--9]{Eckert2022} shows that Kronecker modules given by dimension expanders of unbounded
dimension, with $\dim\sum_jT_jW\ge(1+\alpha)\dim W$ for $\dim W\le\theta\dim V$, admit no
decomposition with error below $\alpha/(2(1+\alpha))$. In \cref{prop:small-blocks} the expanders
have twelve arrows and $\theta=\alpha=1/2$, the coverage bound is $5/6$, and \cref{lem:expander}
obtains such expanders over every finite field by counting, in every dimension $n\ge4$.

\subsection{Outline of the proof}\label{sec:intro-outline}

\Cref{sec:tests} computes the ranks of block matrices and products (\cref{lem:matact}), which
gives \cref{thm:close}(a)(i), and of powers and submodules (\cref{lem:sums}). It reads the dimension of $\Hom_R(A,Y)$
from the rank on $Y$ of one matrix depending on $A$ (\cref{lem:hom-equations}) and the dimension of
a joint image $\jim UY$ from the ranks of two matrices (\cref{lem:joint-tests}), and over a finite
field, for each prescribed error, every member of a hyperfinite set contains a submodule of the
required relative dimension which is a sum of copies from a single finite list
(\cref{lem:finite-list}). For \cref{thm:commonmap} a vector $x$ of the direct sum $B$ is fixed and
the tuple of homomorphisms from the summands is varied: the possible images of $x$ form the joint
image of the tuple of the spans of the coordinates of $x$ of each type (\cref{prop:counting}(c)). A
double count of the pairs of a tuple and a vector in its kernel, over these finitely many tuples of
spans, gives a homomorphism with small kernel (\cref{prop:counting}(e)), and such a homomorphism is
injective on the vectors supported on all copies but at most $\beta+c_0$ of them, where $L\le
q^{c_0}$ (\cref{lem:deleting}). In \cref{sec:finite}, equal ranks of the matrices of
\cref{lem:hom-equations} in all small sizes detect isomorphism over a finite field
(\cref{lem:exact-detection}), which handles small dimensions; in large dimensions the joint-image
tests and the common homomorphism carry the blocks of the module of $H$ into the other module
(\cref{prop:finite-tests}). Compactness of the Sylvester functions turns the finite list into a
tolerance for every compatible metric (\cref{sec:finite-metrics}), and the modules $D_x$ give part
(b) (\cref{prop:infinite-fields}). For \cref{thm:transfer} the multiplicities of the blocks of $M_n$
are rescaled by $\dm{N_n}/\dm{M_n}$ and rounded down, losing less than one block of each type in the
rescaled multiplicities, and the common homomorphism of \cref{lem:deleting} produces independent
bounded blocks in $N_n$. For \cref{thm:testing}, when all modules form a hyperfinite set, every
module of large dimension has a submodule of almost full dimension whose normalised ranks equal
those of one member of a fixed finite list, and the estimator returns the limit of the parameter
along the powers of the member whose ranks fit the noisy values.

\Cref{sec:expander} proves \cref{thm:counterexample}. Twelve matrices that expand every subspace of
at most half the dimension by the factor $3/2$ exist over every finite field in every size $n\ge4$
(\cref{lem:expander}). Every sequence of the corresponding expanding modules $V(X)$ over $\RT$ with
dimensions tending to infinity has nonhyperfinite range (\cref{prop:small-blocks}), and the transfer
theorem then excludes a hyperfinite sequence with the same limiting rank. The image of
$\Kr{12}K$ under the product of these representations lies in a countable regular subalgebra $D$
obtained by repeatedly adjoining chosen inner inverses and closing under the algebra operations,
and a subsequence of their ranks converges on $D$ to a rank $r_\infty$ (\cref{lem:regular-closure}).
The quotient of $D$ by the elements of rank zero is the factor $S_0$ with a faithful rank, and the
algebraic closure $T$ of $K$ is the other factor of $S=T\times S_0$
(\cref{lem:quotient,prop:product-rank}). The dimensions of the F{\o}lner spaces of $S$ are dominated
by the growing finite subalgebras of $T$ and do not depend on the weights that the rank of $S$
gives to its two factors, and the factor $S_0$ keeps the rank weight $1/2$ although it contributes
little to these dimensions (\cref{prop:exhaustion}). The central idempotent $e=(0,1)$ of $\RT$ has
rank $1/2$, and dividing the ranks of $B_e$ by that of $[e]$ (\cref{def:central}) turns an
approximation of $r\circ\rho$ by a hyperfinite sequence into one of the ranks of the expanding
modules, to which \cref{thm:transfer} and \cref{prop:small-blocks} apply
(\cref{lem:central,prop:no-limit}).

\paragraph{Formal verification.} Every numbered statement is formalised in Lean~4 with Mathlib: in
batch \href{https://github.com/clareLab/math/tree/\rev/batches/B0037}{\texttt{B0037}} (commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}) of the repository
\cite{clarelab2026math}, published by the author, where
\cref{thm:close,thm:commonmap,thm:transfer,thm:testing,thm:counterexample} are the results
\texttt{R0082}, \texttt{R0083}, \texttt{R0084}, \texttt{R0085} and \texttt{R0086}, and in the Lake
project \href{https://github.com/yifen9/math/tree/main/papers/P0032/lean}{\texttt{papers/P0032/lean}}
of \cite{li2026math}, which contains the restatements of the five theorems and the proofs of the
further statements whose declarations lie in its directory \texttt{P0032}.
\Cref{app:lean} lists the declarations of every numbered statement.

\section{Rank tests for Hom spaces and evaluation images}\label{sec:tests}

\subsection{Definitions}\label{sec:defs}

This subsection fixes the conventions and defines the objects in the statements of \cref{sec:intro}.
Further definitions are made where they are used.

The natural numbers $\N$ contain $0$. For $t\in\N$ we write $\nset t=\{0,1,\dots,t-1\}$; a list of
length $t$ in a set $X$ is a function $\nset t\to X$, written $c\mapsto X_c$, and lists of length
$0$ are allowed. Floors $\fl x$ and ceilings $\cl x$ are taken only of real numbers $x\ge0$ and are
natural numbers. In $\Rl$ we put $x/0=0$ for every $x$. The cardinality of a finite set $X$ is
$\card X$, and a limit of a sequence is a limit as the index tends to infinity along $\N$. The
letters $u$, $v$, $w$, $w_1$, $w_2$ name universes of sets, as explained in the preamble of
\cref{app:lean}; a field $K$ lies in $u$, an algebra $R$ in $v$ and the underlying set of a module in
$w$ unless another letter is named. A $K$-algebra, for a field $K$, is a ring $R$ (associative, with
$1$) with a ring homomorphism $\iota\colon K\to R$ into the centre of $R$; we write $\lambda a$ for
$\iota(\lambda)a$. For a $K$-vector space $X$, $\Sub_K(X)$ is the set of its $K$-linear subspaces.
All dimensions are over $K$, with one exception in \cref{sec:rankalg}, where it is named.
Finite-dimensional has its ordinary meaning throughout; in numerical expressions involving possibly
infinite-dimensional spaces, $\finrank_KV$ denotes the dimension of $V$ if it is finite and $0$
otherwise.

\begin{definition}\label{def:finmod}
Let $K$ be a field and $R$ a $K$-algebra.
\begin{enumerate}[label=(\alph*)]
\item A \emph{module} over $(K,R)$ in the universe $w$ is a set $M$ in $w$ with the structures of a
left $R$-module and of a $K$-vector space with the same addition, such that $(\lambda a)x=\lambda(ax)$
for $\lambda\in K$, $a\in R$, $x\in M$, and such that $\dim_KM$ is finite. $\FM wKR$ is the class of
these modules and $\dm M=\dim_KM\in\N$.
\item For $M\in\FM wKR$ and $k\in\N$, the \emph{power} $M^k\in\FM wKR$ is the set of functions
$\nset k\to M$ with the coordinatewise operations.
\item An $R$-submodule $P$ of $M\in\FM wKR$, with the operations of $M$, is a module in $\FM wKR$,
denoted again by $P$: it is a $K$-subspace since $\lambda x=(\lambda1)x$.
\item $M,N\in\FM wKR$ are \emph{isomorphic}, $M\cong N$, if there is an $R$-linear bijection $M\to N$.
\end{enumerate}
Unless $K$ is named, submodules and maps between modules are $R$-submodules and $R$-linear maps, and
$\Hom_R(X,Y)$ is the set of $R$-linear maps $X\to Y$.
\end{definition}
% Lean: FinMod, FinMod.dim, FinMod.pow, FinMod.ofSubmodule (B0037/Statements/Main.lean), finiteDimensional_submodule_restrictScalars (B0037/Act.lean)

\begin{definition}\label{def:mat}\label{def:block}
Let $S$ be a ring. $\Mat S$ is the set of all $k\times l$ matrices over $S$ with $k,l\ge1$, rows
indexed by $\nset k$ and columns by $\nset l$; for $A\in\Mat S$ we write $\cols A=l$. Thus every matrix
in $\Mat S$ has at least one row and one column. We write $\one$ for the $1\times1$ identity matrix.
For a map $f\colon S\to S'$ into a ring $S'$, $\matmap fA\in\Mat{S'}$ is the matrix of the same size
with entries $f(A_{ij})$. For a $k\times l$ matrix $A$, a $k'\times l$ matrix $C$ and a $k'\times l'$
matrix $B$ in $\Mat S$, $\blk ACB\in\Mat S$ is the $(k+k')\times(l+l')$ matrix
\[
\blk ACB=\begin{pmatrix}A&0\\C&B\end{pmatrix},
\]
whose first $k$ rows are those of $A$ followed by zeros.
\end{definition}
% Lean: Mat, Mat.map, blockMat (B0037/Statements/Main.lean)

\begin{definition}\label{def:normrank}
Let $K$ be a field, $R$ a $K$-algebra and $M$ an abelian group with the structures of a left
$R$-module and of a $K$-vector space such that $(\lambda a)x=\lambda(ax)$ for $\lambda\in K$, $a\in R$,
$x\in M$.
\begin{enumerate}[label=(\alph*)]
\item For a set $I$, a finite set $J$ and a matrix $A=(A_{ij})_{i\in I,j\in J}$ over $R$, the
\emph{action} of $A$ on $M$ is the $K$-linear map $\act AM\colon M^J\to M^I$,
$(\act AMx)_i=\sum_{j\in J}A_{ij}x_j$, and $\hr M(A)=\finrank_K\im\act AM$.
\item For $M\in\FM wKR$ and $A\in\Mat R$, the \emph{normalised rank} of $A$ on $M$ is
$\rk M(A)=\hr M(A)/\dm M$.
\item For finite sets $I$, $J$ with fixed bijections $\epsilon_I\colon I\to\nset{\card I}$,
$\epsilon_J\colon J\to\nset{\card J}$ and a matrix $A$ over $R$ indexed by $I\times J$, the
\emph{padded matrix} $\pad A\in\Mat R$ is the $(\card I+1)\times(\card J+1)$ matrix with
$\pad A_{\epsilon_I(i),\epsilon_J(j)}=A_{ij}$ and with zero last row and zero last column; the zero
row and column are added also when $I$ and $J$ are nonempty.
\end{enumerate}
\end{definition}
% Lean: matAct, normRank (B0037/Statements/Main.lean), matAct_apply, rankOn, normRank_eq, toMat (B0037/Act.lean)

\begin{definition}\label{def:sylvester}
Let $S$ be a ring. A function $r\colon\Mat S\to\Rl$ is \emph{Sylvester} if (i) $r(\one)=1$;
(ii) $r(\blk A0B)=r(A)+r(B)$ for all $A,B\in\Mat S$; (iii) $r(A)+r(B)\le r(\blk ACB)$ for all
$A,C,B$ as in \cref{def:block}; and (iv) $r(AB)\le r(A)$ and $r(AB)\le r(B)$ for all $A,B\in\Mat S$
with $\cols A$ equal to the number of rows of $B$. $\Syl S$ is the set of Sylvester functions, with
the subspace topology of the product topology (pointwise convergence) on $\Rl^{\Mat S}$. A
\emph{compatible metric} on $\Syl S$ is a metric on the set $\Syl S$ whose metric topology is this
topology.
\end{definition}
% Lean: IsSylvester, Syl (B0037/Statements/Main.lean)

\begin{definition}\label{def:close}\label{def:hyperfinite}
Let $K$ be a field and $R$ a $K$-algebra.
\begin{enumerate}[label=(\alph*)]
\item For $M,N\in\FM wKR$ and $\varepsilon\in\Rl$, $M$ and $N$ are \emph{$\varepsilon$-close},
$M\close\varepsilon N$, if there are submodules $P\le M$ and $Q\le N$ with $P\cong Q$,
$(1-\varepsilon)\dm M\le\dim_KP$ and $(1-\varepsilon)\dm N\le\dim_KQ$.
\item A set $H\subseteq\FM wKR$ is \emph{hyperfinite} if for every real $\eta>0$ there is $b\in\N$
such that every $M\in H$ has, for some $s\in\N$, submodules $P_0,\dots,P_{s-1}$ that are independent
($P_i\cap\sum_{j\ne i}P_j=0$ for every $i$), satisfy $\dim_KP_i\le b$ for every $i$, and
$(1-\eta)\dm M\le\dim_K\sum_iP_i$. A sequence $(M_n)_{n\in\N}$ in $\FM wKR$ has \emph{hyperfinite
range} if $\{M_n:n\in\N\}$ is hyperfinite.
\end{enumerate}
\end{definition}
% Lean: EpsClose, Hyperfinite (B0037/Statements/Main.lean)

Over a finite field hyperfiniteness has the following form with a finite list of blocks. For a list
$A_0,\dots,A_{t-1}$ and $\tau\colon\nset s\to\nset t$, $\prod_{i\in\nset s}A_{\tau(i)}$ carries the
coordinatewise operations.

\begin{remark}\label{rem:finite-list}
Let $K$ be a finite field and $R$ a $K$-algebra with $\dim_KR<\infty$. A set $H\subseteq\FM wKR$ is
hyperfinite if and only if for every real $\eta>0$ there are $t,L\in\N$ and
$A_0,\dots,A_{t-1}\in\FM wKR$ with $\dm{A_c}\le L$ for every $c\in\nset t$ such that for every
$M\in H$ there are $s\in\N$, a map $\tau\colon\nset s\to\nset t$ and an injective $R$-linear map
$j\colon\prod_{i\in\nset s}A_{\tau(i)}\to M$ with $(1-\eta)\dm M\le\dim_K\im j$.
If there are $t\in\N$ and $A_0,\dots,A_{t-1}\in\FM wKR$ such that every $M\in\FM wKR$ is isomorphic to
$\prod_{i\in\nset s}A_{\tau(i)}$ for some $s\in\N$ and $\tau\colon\nset s\to\nset t$, then $\FM wKR$ is
hyperfinite (take $L=\max(\{0\}\cup\{\dm{A_c}:c\in\nset t\})$ and $j$ an isomorphism in the
condition above).
% Lean: cor_single_list (P0032/Lists.lean)
If $\FM wKR$ is hyperfinite, then the assertions (a)(ii) and (a)(iii) of \cref{thm:close} hold with
$H=\FM wKR$, that is for all $M,N\in\FM wKR$ satisfying their hypotheses.
% Lean: cor_all_close, cor_all_close_dist (P0032/Lists.lean)
If $K$ is an infinite field in the universe $u$ and $\eta<1/2$ a real number, the condition above
at $\eta$ fails for the set $\{D_x:x\in K\}\subseteq\FM uK{\Kr2K}$ of \cref{sec:finite-infinite},
which is hyperfinite by \cref{prop:infinite-fields}(a) with $L=2$.
% Lean: kmod2_span, not_finite_list_kmod2 (P0032/Lists.lean)
\end{remark}
% Lean: blocks_of_injective, cor_hyperfinite_iff_list, cor_single_list, cor_all_close, cor_all_close_dist, kmod2_span, not_finite_list_kmod2 (P0032/Lists.lean), supported, mem_supported (B0037/CommonMap.lean), pieces_indep, map_supported_le_iSup, finrank_supported_single_le (B0037/ByRanks.lean)

\begin{proof}
We prove the equivalence. If $H$ is hyperfinite, the condition holds by \cref{lem:finite-list}(b) with $L=b$. Conversely, let
$\eta>0$, take $t$, $L$, the $A_c$ and, for $M\in H$, the data $s$, $\tau$, $j$ of the condition, and
let $B=\prod_{i\in\nset s}A_{\tau(i)}$. For $i\in\nset s$ the vectors of $B$ supported on $\{i\}$
form a submodule $B_{\{i\}}$ (as in the preamble of \cref{lem:deleting}), of dimension at most
$\dm{A_{\tau(i)}}\le L$, and $B=\sum_iB_{\{i\}}$. Put $P_i=j(B_{\{i\}})$. If $\sum_iy_i=0$ with
$y_i=j(x_i)$, $x_i\in B_{\{i\}}$, then $j(\sum_ix_i)=0$, so $\sum_ix_i=0$ and, the supports being
disjoint, every $x_i=0$; hence the $P_i$ are independent. Since $j$ is injective,
$\dim_KP_i\le L$, and $\sum_iP_i=\im j$. Thus $b=L$ satisfies the condition of
\cref{def:hyperfinite} for $\eta$.

For the infinite field, suppose that $t$, $L$ and the $A_c$ satisfy the condition at $\eta<1/2$
for all $D_x$, and let $x\in K$ with data $s$, $\tau$, $j$. As $(1-\eta)\cdot2>1$, $j$ is
surjective, so $j(b)=(1,0)$ for some $b$. Writing $b=\sum_ib^{(i)}$ with $b^{(i)}\in B_{\{i\}}$, some
$w=j(b^{(i)})$ has $w_0\ne0$. The restriction $g$ of $j$ to $B_{\{i\}}\cong A_{\tau(i)}$ is
injective, and its image contains $v=\frac{v_0}{w_0}\langle1,0,0,0\rangle w+\frac{v_1}{w_0}\langle0,1,0,0\rangle w$
for every $v\in D_x$, so $A_{\tau(i)}\cong D_x$. Since $K$ is infinite and $t$ finite, there are
$x\ne y$ with $D_x\cong A_c\cong D_y$ for one $c$, which contradicts \cref{prop:infinite-fields}(b).
\end{proof}

\begin{definition}\label{def:jointimage}
Let $K$ be a field, $R$ a $K$-algebra, $t\in\N$, $A_0,\dots,A_{t-1}\in\FM{w_1}KR$ and
$Y\in\FM{w_2}KR$. Let $\tup=\prod_{c\in\nset t}\Sub_K(A_c)$ be the set of tuples
$U=(U_c)_{c\in\nset t}$ of $K$-subspaces $U_c\subseteq A_c$. The \emph{joint image} of $U\in\tup$ in
$Y$ is the $K$-subspace
\[
\jim UY=\sum_{c\in\nset t}\ \sum_{f\in\Hom_R(A_c,Y)}f(U_c)\ \subseteq Y.
\]
\end{definition}
% Lean: jointImage (B0037/Statements/Main.lean)

\begin{definition}\label{def:stable}\label{def:testable}
Let $K$ be a field, $R$ a $K$-algebra and $p\colon\FM wKR\to\Rl$ a function.
\begin{enumerate}[label=(\alph*)]
\item $p$ is a \emph{stable parameter} if (i) there is $C\in\Rl$ with $\abs{p(M)}\le C$ for every
$M$; (ii) $p(M)=p(N)$ whenever $M\cong N$; (iii) for every real $\varepsilon>0$ there is a real
$\delta>0$ with $\abs{p(M)-p(P)}<\varepsilon$ for every $M\in\FM wKR$ and every submodule $P\le M$
with $(1-\delta)\dm M\le\dim_KP$; and (iv) for every $M$ there is $x\in\Rl$ with $p(M^k)\to x$ as
$k\to\infty$.
\item $p$ is \emph{testable} if for every real $\varepsilon>0$ there are a real $\delta>0$, $t\in\N$,
$T_0,\dots,T_{t-1}\in\Mat R$, $n\in\N$ with $n\ge1$ and $F\colon\Rl^{\nset t}\to\Rl$ such that
$\abs{F(x)-p(M)}\le\varepsilon$ for every $M\in\FM wKR$ with $\dm M\ge n$ and every
$x\in\Rl^{\nset t}$ with $\abs{x_i-\rk M(T_i)}\le\delta$ for every $i\in\nset t$.
\end{enumerate}
\end{definition}
% Lean: IsStableParameter, IsTestable (B0037/Statements/Main.lean)

\begin{definition}\label{def:kronecker}
Let $K$ be a field and $m\in\N$. $\Kr mK$ is the set of $(m+1)\times(m+1)$ matrices $A$ over $K$,
indexed by $\nset{m+1}$, with $A_{0,j}=0$ for $1\le j\le m$, $A_{i,j}=0$ for $1\le i,j\le m$ with
$i\ne j$, and $A_{i,i}=A_{j,j}$ for $1\le i,j\le m$. For $m\ge1$, writing $a=A_{0,0}$,
$v=(A_{1,0},\dots,A_{m,0})\in K^m$ and $c$ for the common value of the $A_{i,i}$, $1\le i\le m$, we
write
\[
A=(a,v,c)=\begin{pmatrix}a&0\\v&cI_m\end{pmatrix}.
\]
We put $\RT=K\times\Kr{12}K$, the product of the $K$-algebras $K$ and $\Kr{12}K$ (\cref{lem:kronecker})
with the componentwise operations.
\end{definition}
% Lean: kroneckerSet, kronecker (B0037/Statements/Main.lean)

\begin{lemma}\label{lem:kronecker}
Let $K$ be a field and $m\in\N$. $\Kr mK$ is closed under addition and multiplication and contains
$\lambda I_{m+1}$ for every $\lambda\in K$, so it is a $K$-subalgebra of the $(m+1)\times(m+1)$
matrices over $K$, and we regard it as a $K$-algebra. For $A,B\in\Kr mK$ and $1\le j\le m$,
\[
(AB)_{0,0}=A_{0,0}B_{0,0},\qquad (AB)_{j,0}=A_{j,0}B_{0,0}+A_{j,j}B_{j,0},\qquad
(AB)_{j,j}=A_{j,j}B_{j,j},
\]
and for $m\ge1$, $(a,v,c)(a',v',c')=(aa',a'v+cv',cc')$.
\end{lemma}
% Lean: kroneckerSet_add_mem, kroneckerSet_mul_mem, kroneckerSet_algebraMap_mem, kronecker (B0037/Statements/Main.lean), kron_mul_00, kron_mul_j0, kron_mul_jj (B0037/KronModule.lean)

All assertions follow by expanding the matrix products with the vanishing entries $A_{0,k}=0$ and
$A_{j,k}=0$ for $1\le k\le m$, $k\ne j$.

\begin{definition}\label{def:rankalg}\label{def:folner}
Let $K$ be a field in the universe $u$.
\begin{enumerate}[label=(\alph*)]
\item A \emph{rank algebra} over $K$ is a pair $(S,r)$ of a $K$-algebra $S$ whose underlying set lies
in $u$ and a Sylvester function $r\colon\Mat S\to\Rl$ that is \emph{faithful} ($r(A)=0$ implies that
all entries of $A$ are $0$), such that $S$ is \emph{von Neumann regular}: for every $a\in S$ there is
$b\in S$ with $aba=a$.
\item For a $K$-algebra $S$, $a\in S$ and a $K$-subspace $W\subseteq S$, $aW=\{aw:w\in W\}$. An
\emph{exhaustive F{\o}lner sequence} of $S$ is a sequence $(W_n)_{n\in\N}$ of $K$-subspaces of $S$
such that (i) $\dim_KW_n$ is finite for every $n$; (ii) $W_m\subseteq W_n$ for $m\le n$;
(iii) $1\in W_0$; (iv) every $a\in S$ lies in some $W_n$; and (v)
$\dim_K(W_n+aW_n)/\dim_KW_n\to1$ as $n\to\infty$ for every $a\in S$. $S$ \emph{has an exhaustive F{\o}lner
sequence} if there is one.
\end{enumerate}
\end{definition}
% Lean: RankAlgebra, ExhaustiveFolner (B0037/Statements/Counterexample.lean)

% Matrix actions and homomorphism tests
\subsection{Ranks of matrix actions}\label{sec:tests-images}

A \emph{$(K,R)$-space}, for a field $K$ and a $K$-algebra $R$, is an abelian group $M$ with the
structures of a left $R$-module and of a $K$-vector space such that $(\lambda a)x=\lambda(ax)$, as in
\cref{def:normrank}; its dimension over $K$ may be infinite. For linear maps $Q\colon V\to W$ and
$P\colon V\to W'$ we write $(Q,P)\colon V\to W\times W'$ for $x\mapsto(Qx,Px)$. For sets
$I_a,I_b,J_1,J_2$ and matrices $A$, $B$, $C$, $D$ over a ring indexed by $I_a\times J_1$,
$I_a\times J_2$, $I_b\times J_1$ and $I_b\times J_2$, $\begin{pmatrix}A&B\\C&D\end{pmatrix}$ is the
matrix indexed by $(I_a\sqcup I_b)\times(J_1\sqcup J_2)$ with these blocks, and for $A_1$, $A_2$
indexed by $I_a\times J$ and $I_b\times J$, $\begin{pmatrix}A_1\\A_2\end{pmatrix}$ is the matrix
indexed by $(I_a\sqcup I_b)\times J$ with the rows of $A_1$ followed by those of $A_2$. We identify
$M^{J_1\sqcup J_2}$ with $M^{J_1}\times M^{J_2}$, and write $1_I$ and $0$ for the identity matrix
indexed by $I\times I$ and for zero matrices.

\begin{lemma}\label{lem:matact}
Let $K$ be a field, $R$ a $K$-algebra, $V,V',W,W'$ $K$-vector spaces and $M$ a $(K,R)$-space.
\begin{enumerate}[label=(\alph*)]
\item If $V$ is finite-dimensional, then $\dim f(S)+\dim(S\cap\ker f)=\dim S$ for every linear map
$f\colon V\to W$ and every subspace $S\subseteq V$.
\item For every linear map $f\colon V\to W$ and all linear bijections $e\colon W\to W'$ and
$e'\colon V'\to V$, $\finrank_K\im(e\circ f\circ e')=\finrank_K\im f$.
\item For a set $I$, finite sets $L$, $J$ and matrices $A$, $B$ over $R$ indexed by $I\times L$ and
$L\times J$, $\act{(AB)}M=\act AM\circ\act BM$. For every finite set $I$, $\act{(1_I)}M$ is the
identity of $M^I$, and the action of a zero matrix is $0$.
\item For sets $I_a,I_b$, a finite set $J$ and matrices $A_1,A_2$ indexed by $I_a\times J$ and
$I_b\times J$, $\hr M\begin{pmatrix}A_1\\A_2\end{pmatrix}=\finrank_K\im(\act{(A_1)}M,\act{(A_2)}M)$.
\item Let $M$ be finite-dimensional over $K$, let $I,I_a,I_b,J,J_1,J_2,L$ be finite sets and let
$A,B,C,D$ be matrices over $R$ of the sizes indicated by their use. Then $\hr M(1_I)=\card I\dim_KM$;
$\hr M(A)\le\card J\dim_KM$ for every $A$ indexed by $I'\times J$, $I'$ an arbitrary set;
$\hr M(A)\le\card I\dim_KM$ for $A$ indexed by $I\times J$; $\hr M(AB)\le\hr M(A)$ and
$\hr M(AB)\le\hr M(B)$ for $A$ indexed by $I\times L$ and $B$ by $L\times J$;
\[
\hr M\begin{pmatrix}A&0\\0&D\end{pmatrix}=\hr M(A)+\hr M(D),\qquad
\hr M(A)+\hr M(D)\le\hr M\begin{pmatrix}A&0\\C&D\end{pmatrix}
\]
for $A$, $C$, $D$ indexed by $I_a\times J_1$, $I_b\times J_1$, $I_b\times J_2$; and
$\hr M(\pad A)=\hr M(A)$ for every $A$ indexed by $I\times J$.
\item Let $M\in\FM wKR$. For finite sets $I,J$ and $A$ indexed by $I\times J$,
$\rk M(\pad A)=\hr M(A)/\dm M$. For $A$, $C$, $B$ as in \cref{def:block},
$\rk M(\blk ACB)=\hr M\begin{pmatrix}A&0\\C&B\end{pmatrix}/\dm M$. For every $A\in\Mat R$,
$0\le\rk M(A)\le\cols A$. If $\dm M>0$, then $\rk M$ is Sylvester.
\item If $V$ is finite-dimensional, then $\dim P(\ker Q)+\dim\im Q=\dim\im(Q,P)$ for all linear maps
$Q\colon V\to W$ and $P\colon V\to W'$.
\end{enumerate}
\end{lemma}
% Lean: finrank_map_add_finrank_inf_ker, finrank_range_equiv_comp_comp, finrank_map_ker, matAct_apply, rankOn, matAct_mul, matAct_one, matAct_zero, rankOn_fromRows, rankOn_one, rankOn_le_cols, rankOn_le_rows, rankOn_mul_le_left, rankOn_mul_le_right, rankOn_fromBlocks_zero, rankOn_fromBlocks_lower, toMat, rankOn_toMat, normRank_mk, normRank_eq, normRank_toMat, normRank_blockMat, normRank_nonneg, normRank_le, normRank_isSylvester (B0037/Act.lean)

\begin{proof}
(a) is rank--nullity for the restriction of $f$ to $S$, and (g) follows from rank--nullity for $Q$,
for $(Q,P)$ and, by (a), for $P$ on $\ker Q$, since $\ker(Q,P)=\ker Q\cap\ker P$. (b) holds since
$\im(e\circ f\circ e')=e(\im f)$. (c) follows by expanding the entries and $(ab)x=a(bx)$. (d) holds
since, after the identification of $M^{I_a\sqcup I_b}$ with $M^{I_a}\times M^{I_b}$, the stacked
matrix acts as $(\act{(A_1)}M,\act{(A_2)}M)$, and by (b). In (e), $\act{(1_I)}M$ is the identity by
(c). The column bound follows from the dimension of the domain $M^J$, for arbitrary row set $I'$.
When the row set $I$ is finite, containment of the image in $M^I$ gives the row bound. By (c),
$\im\act{(AB)}M=\act AM(\im\act BM)\subseteq\im\act AM$. The action of the block triangular matrix
is $(x,y)\mapsto(\act AMx,\act CMx+\act DMy)$; its image maps onto $\im\act AM$ under the first
projection, and the kernel of this projection on the image contains $0\times\im\act DM$, so (a)
gives the lower bound; for $C=0$ the image is $\im\act AM\times\im\act DM$. The padded matrix is a
reindexing of $\begin{pmatrix}A&0\\0&0\end{pmatrix}$, so (b), the block identity and $\hr M(0)=0$, which follows from (c), give
$\hr M(\pad A)=\hr M(A)$. (f) follows by division by $\dm M$: $\blk ACB$ is a reindexing of the
block matrix, $\hr M(A)\le\cols A\,\dm M$ by (e), and conditions (i) to (iv) of
\cref{def:sylvester} follow from $\hr M(1_{\nset1})=\dm M$, the block identity, the lower bound
and the product bounds of (e).
\end{proof}

The next lemma compares the ranks of isomorphic spaces, of products and powers, and of a module and
a submodule; (a) and (b) are immediate from the definitions, since an $R$-linear bijection and the
interchange of the two indices of a product commute with the actions.

\begin{lemma}\label{lem:sums}
Let $K$ be a field and $R$ a $K$-algebra.
\begin{enumerate}[label=(\alph*)]
\item If $X$ and $Y$ are $(K,R)$-spaces with an $R$-linear bijection $X\to Y$, then
$\hr X(A)=\hr Y(A)$ for every set $I$, every finite set $J$ and every matrix $A$ over $R$ indexed by
$I\times J$.
\item Let $\Lambda$ be a finite set and $(X_\lambda)_{\lambda\in\Lambda}$ a family of
finite-dimensional $(K,R)$-spaces, $\prod_\lambda X_\lambda$ with the coordinatewise operations. For
finite sets $I,J$ and every matrix $A$ over $R$ indexed by $I\times J$,
$\hr{\prod_\lambda X_\lambda}(A)=\sum_{\lambda\in\Lambda}\hr{X_\lambda}(A)$. In particular
$\hr{X^c}(A)=c\,\hr X(A)$ for every finite-dimensional $(K,R)$-space $X$ and $c\in\N$, and
$\rk{M^c}=\rk M$ for every $M\in\FM wKR$ and every $c\ge1$.
\item Let $M$ be a finite-dimensional $(K,R)$-space and $C\le M$ a submodule. For finite sets $I,J$
and every matrix $A$ over $R$ indexed by $I\times J$,
$\hr C(A)\le\hr M(A)\le\hr C(A)+\card J\,(\dim_KM-\dim_KC)$.
\item Let $M\in\FM wKR$ and let $C\le M$ be a submodule with $\dim_KC>0$, regarded as a module in
$\FM wKR$. For every $A\in\Mat R$,
\[
\abs{\rk M(A)-\rk C(A)}\le\frac{\cols A\,(\dm M-\dim_KC)}{\dm M}.
\]
\end{enumerate}
\end{lemma}
% Lean: rankOn_congr, piSubmoduleEquiv, finrank_pi_submodule, range_piMap, swapEquiv, rankOn_pi, rankOn_pow, normRank_pow, inclPi, inclPi_injective, matAct_inclPi, rankOn_submodule_le, rankOn_le_submodule, normRank_submodule_sub (B0037/RankBounds.lean)

\begin{proof}
(c) The coordinatewise inclusions $C^J\to M^J$ and $C^I\to M^I$ are injective and $K$-linear and
intertwine $\act AC$ and $\act AM$, so $\im\act AC$ embeds into $\im\act AM$. For the second
inequality choose a $K$-linear complement $Z$ of $C$ in $M$. Then
$\im\act AM\subseteq\act AM(C^J)+\act AM(Z^J)$; the first summand has dimension $\hr C(A)$, and the
second is the image of a space of dimension $\card J\dim_KZ=\card J\,(\dim_KM-\dim_KC)$.

(d) Put $x=\hr C(A)$, $y=\hr M(A)$, $c=\dim_KC$, $m=\dm M$ and $l=\cols A$. Then $0<c\le m$,
$0\le x\le lc$ by \cref{lem:matact}(e) applied to $C$, and $x\le y\le x+l(m-c)$ by (c). Hence
\begin{gather*}
\frac ym-\frac xc\le\frac{l(m-c)}m-\frac{x(m-c)}{mc}\le\frac{l(m-c)}m,\qquad
\frac xc-\frac ym\le\frac{x(m-c)}{cm}\le\frac{l(m-c)}m,
\end{gather*}
and $\rk M(A)=y/m$, $\rk C(A)=x/c$.
\end{proof}

\subsection{Reading homomorphisms from ranks}\label{sec:tests-hom}

For $(K,R)$-spaces $A$ and $Y$, $\Hom_R(A,Y)$ is a $K$-vector space under the pointwise operations,
since $K$ acts through the centre of $R$. Elek's Lemma~3.1 \cite[p.~9]{Elek2016v2} states that the
dimension of the solution space of a positive primitive formula is determined by the rank function.
The following lemma writes the equations of a homomorphism as one matrix.

\begin{lemma}\label{lem:hom-equations}
Let $K$ be a field, $R$ a $K$-algebra with a basis $b=(b_s)_{s\in I_R}$ over $K$ and $\iota\colon K\to
R$ the structure map. Let $A$ and $Y$ be $(K,R)$-spaces and $e=(e_k)_{k\in I_A}$ a basis of $A$ over
$K$ indexed by a finite set $I_A$. The \emph{structure array} $C(b,e)=(C_s)_{s\in I_R}$ is the family
of matrices over $K$ indexed by $I_A\times I_A$ with $b_se_k=\sum_{l\in I_A}(C_s)_{kl}e_l$. For a
family $C=(C_s)_{s\in I_R}$ of such matrices, $\HC C$ is the matrix over $R$ indexed by
$(I_R\times I_A)\times I_A$ with $\HC C_{(s,k),l}=[k=l]\,b_s-\iota((C_s)_{kl})$, where $[k=l]$ is $1$
if $k=l$ and $0$ otherwise. For $x=\sum_lx_le_l\in A$, $P_x$ is the matrix indexed by $\nset1\times
I_A$ with $(P_x)_{0,l}=\iota(x_l)$. The \emph{evaluation maps} are the $K$-linear maps
$\omega_e\colon\Hom_R(A,Y)\to Y^{I_A}$, $f\mapsto(f(e_l))_l$, and $\omega_x\colon\Hom_R(A,Y)\to Y$,
$f\mapsto f(x)$. Put $H=\HC{C(b,e)}$.
\begin{enumerate}[label=(\alph*)]
\item For every family $C$ as above, every $y\in Y^{I_A}$, $s\in I_R$ and $k\in I_A$,
$(\act{\HC C}Yy)_{(s,k)}=b_sy_k-\sum_l(C_s)_{kl}y_l$.
\item Every $f\in\Hom_R(A,Y)$ satisfies $f(x)=\sum_lx_lf(e_l)$ for $x=\sum_lx_le_l$. The map
$\omega_e$ is injective and its image is $\ker\act HY$.
\item If $Y$ is finite-dimensional, then $\dim_K\Hom_R(A,Y)+\hr Y(H)=\card{I_A}\dim_KY$.
\item If $Y$ is finite-dimensional, then for every $x\in A$,
$\dim\im\omega_x+\hr Y(H)=\hr Y\begin{pmatrix}H\\P_x\end{pmatrix}$; here
$\im\omega_x=\{f(x):f\in\Hom_R(A,Y)\}$, and $(\act{(P_x)}Y(\omega_ef))_0=f(x)$ for every
$f\in\Hom_R(A,Y)$.
\end{enumerate}
\end{lemma}
% Lean: code, homMat, coordRow, evalBasis, evalBasis_apply, evalAt, evalAt_apply, matAct_homMat_apply, evalBasis_injective, hom_apply_eq_sum, evalBasis_mem_ker, exists_hom_of_mem_ker, range_evalBasis, finrank_hom_add_rankOn, matAct_coordRow_evalBasis, constOne, finrank_range_evalAt (B0037/HomKer.lean)

\begin{proof}
(a) By \cref{def:normrank}(a), $(\act{\HC C}Yy)_{(s,k)}=\sum_l([k=l]b_s-\iota((C_s)_{kl}))y_l$, and
$\iota(\lambda)y=\lambda y$.

(b) An $R$-linear map is $K$-linear, which gives the formula for $f(x)$, and $f$ is determined by
$\omega_ef$. For $f\in\Hom_R(A,Y)$, (a) gives
$(\act HY(\omega_ef))_{(s,k)}=f(b_se_k)-f(\sum_l(C_s)_{kl}e_l)=0$. Conversely let
$y\in\ker\act HY$ and let $g\colon A\to Y$ be the $K$-linear map with $g(e_l)=y_l$. By (a),
$b_sy_k=\sum_l(C_s)_{kl}y_l$, so $g(b_se_k)=b_sg(e_k)$ for all $s,k$. For fixed $s$ the $K$-linear
maps $x\mapsto g(b_sx)$ and $x\mapsto b_sg(x)$ agree on the basis $e$, and for fixed $x$ the
$K$-linear maps $a\mapsto g(ax)$ and $a\mapsto ag(x)$ on $R$ agree on the basis $b$. Thus $g$ is
$R$-linear and $\omega_eg=y$.

(c) By (b), $\Hom_R(A,Y)\cong\ker\act HY$; apply rank--nullity to $\act HY$ on $Y^{I_A}$.

(d) By (b), $(\act{(P_x)}Y(\omega_ef))_0=\sum_l\iota(x_l)f(e_l)=f(x)$, so $\act{(P_x)}Y$ maps
$\ker\act HY=\im\omega_e$ onto the image of $\im\omega_x$ under the bijection $y\mapsto(y)$ of $Y$
onto $Y^{\nset1}$. Now \cref{lem:matact}(g) with $Q=\act HY$ and $P=\act{(P_x)}Y$ on $Y^{I_A}$, and
\cref{lem:matact}(d), give the identity.
\end{proof}

Elek remarks \cite[p.~43]{Elek2016v2} that his parameters $L_Q$ and $w_Q$, defined there, are testable for every
finite-dimensional algebra, because they can be computed from ranks of matrices. For the normalised
dimension of homomorphisms from a fixed module, \cref{lem:hom-equations} gives a single test over
every field when $\dim_KR<\infty$.

\begin{corollary}\label{cor:hom-param}
Let $K$ be a field, $R$ a $K$-algebra with $\dim_KR<\infty$ and $A\in\FM{w_1}KR$. Define
$p_A\colon\FM wKR\to\Rl$ by $p_A(M)=\dim_K\Hom_R(A,M)/\dm M$. There is $T_A\in\Mat R$ with
$p_A(M)=\dm A-\rk M(T_A)$ for every $M\in\FM wKR$ with $\dm M>0$, and $p_A$ is a stable and
testable parameter.
\end{corollary}
% Lean: homParam, homProbe, homParam_eq, cor_hom_testable, homParam_zero, cor_hom_stable (P0032/Limits.lean)

\begin{proof}
Fix bases $b$ of $R$ and $e$ of $A$ indexed by $\nset{\dim_KR}$ and $\nset{\dm A}$, and let
$T_A=\pad{\HC{C(b,e)}}$. By \cref{lem:hom-equations}(c),
$\dim_K\Hom_R(A,M)+\hr M(\HC{C(b,e)})=\dm A\,\dm M$, and $\rk M(T_A)=\hr M(\HC{C(b,e)})/\dm M$ by
\cref{lem:matact}(f); dividing by $\dm M>0$ gives the formula. For testability take, for
$\varepsilon>0$, $\delta=\varepsilon$, $t=1$, $T_0=T_A$, $n=1$ and $F(x)=\dm A-x_0$; the formula gives
$\abs{F(x)-p_A(M)}=\abs{\rk M(T_A)-x_0}$. For stability note $p_A(M)=0$ when $\dm M=0$. (i) $p_A(M)\ge0$ by
definition, and $p_A(M)\le\dm A$ by the formula and $\rk M(T_A)\ge0$ when $\dm M>0$. (ii) Isomorphic modules have the same
dimension and, by \cref{lem:sums}(a), the same ranks. (iii) Let $\varepsilon>0$, $c=\cols T_A$,
$\delta=\min(1/2,\varepsilon/(2c))$ and $P\le M$ with $(1-\delta)\dm M\le\dim_KP$. If $\dm M=0$,
then $p_A(M)=p_A(P)=0$. Otherwise $\dim_KP\ge\dm M/2>0$, and by the formula and \cref{lem:sums}(d),
$\abs{p_A(M)-p_A(P)}=\abs{\rk M(T_A)-\rk P(T_A)}\le c\delta\le\varepsilon/2$. (iv) For $k\ge1$,
$\rk{M^k}=\rk M$ by \cref{lem:sums}(b) and $\dm{M^k}=k\dm M$, so $p_A(M^k)=p_A(M)$.
\end{proof}

For a finite field $K$, every module in $\FM wKR$ is a finite set. The joint image of a tuple of
subspaces is then an image as in \cref{lem:hom-equations}(d), measured by two matrices.

\begin{definition}\label{def:jointtests}
Let $K$ be a finite field, $R$ a $K$-algebra, $t\in\N$ and $A_0,\dots,A_{t-1}\in\FM{w_1}KR$. For
every $U\in\tup$ we fix the following data.
\begin{enumerate}[label=(\alph*)]
\item The finite set $\Gamma_U=\{(c,u):c\in\nset t,\ u\in U_c\}$, the module
$D_U=\prod_{(c,u)\in\Gamma_U}A_c\in\FM{w_1}KR$ with the coordinatewise operations, and $z_U\in D_U$
with $(z_U)_{(c,u)}=u$.
\item If $\dim_KR$ is finite: a basis $b$ of $R$ indexed by $\nset{\dim_KR}$, the same for all $U$,
a basis $e_U$ of $D_U$ indexed by $\nset{\dim_KD_U}$, and the matrices
\[
H_U=\HC{C(b,e_U)},\qquad J_U=\begin{pmatrix}H_U\\P_{z_U}\end{pmatrix}
\]
over $R$ of \cref{lem:hom-equations}, with $P_{z_U}$ formed with respect to $e_U$.
\end{enumerate}
\end{definition}
% Lean: finite_carrier, Piece, finite_piece_fiber, BigMod, bigElt, homTest, jointTest (B0037/JointImage.lean)

\begin{lemma}\label{lem:joint-tests}
Let $K$ be a finite field, $R$ a $K$-algebra, $t\in\N$, $A_0,\dots,A_{t-1}\in\FM{w_1}KR$ and
$Y\in\FM{w_2}KR$, and let $\Gamma_U$, $D_U$, $z_U$ be as in \cref{def:jointtests}(a).
\begin{enumerate}[label=(\alph*)]
\item For every $U\in\tup$, $\jim UY=\{g(z_U):g\in\Hom_R(D_U,Y)\}$.
\item If $\dim_KR$ is finite, then $\dim_K\jim UY+\hr Y(H_U)=\hr Y(J_U)$ for every $U\in\tup$.
\item If $\dim_KR$ is finite and $\dm Y>0$, then for every $U\in\tup$
\[
\dim_K\jim UY=\dm Y\big(\rk Y(\pad{J_U})-\rk Y(\pad{H_U})\big).
\]
\end{enumerate}
\end{lemma}
% Lean: jointImage_eq_range, finrank_jointImage, finrank_jointImage_real (B0037/JointImage.lean)

\begin{proof}
(a) For $c\in\nset t$, $f\in\Hom_R(A_c,Y)$ and $u\in U_c$, the map $f\circ\pr_{(c,u)}$ is $R$-linear
and sends $z_U$ to $f(u)$, so every generator of $\jim UY$ lies in the right-hand side, which is
the subspace $\im\omega_{z_U}$. Conversely, for $g\in\Hom_R(D_U,Y)$ write
$z_U=\sum_{p\in\Gamma_U}\iota_p(u_p)$, where for $p=(c,u)$ we put $u_p=u$ and $\iota_p\colon A_c\to
D_U$ is the inclusion of the coordinate $p$; then $g(z_U)=\sum_p(g\circ\iota_p)(u_p)$ with
$(g\circ\iota_p)(u_p)\in\jim UY$.

(b) By (a), $\jim UY=\im\omega_{z_U}$; apply \cref{lem:hom-equations}(d) to $D_U$, $Y$, $b$, $e_U$
and $z_U$.

(c) By \cref{lem:matact}(f), $\rk Y(\pad{J_U})-\rk Y(\pad{H_U})=(\hr Y(J_U)-\hr Y(H_U))/\dm Y$;
multiply by $\dm Y$ and use (b).
\end{proof}

\subsection{A finite list of blocks}\label{sec:tests-list}

Over a finite field, and for an algebra of finite dimension over it, a module of bounded dimension
is determined up to isomorphism by its dimension and its structure array, which range over a finite
set. Hence, for each prescribed error, every member of a hyperfinite set contains a submodule of the
required relative dimension which is a sum of copies from a single finite list.

\begin{lemma}\label{lem:finite-list}
Let $K$ be a finite field and $R$ a $K$-algebra with $\dim_KR$ finite.
\begin{enumerate}[label=(\alph*)]
\item For every set $\mathcal P\subseteq\FM wKR$ and every $b\in\N$ with $\dm X\le b$ for all
$X\in\mathcal P$, there are $t\in\N$ and $A_0,\dots,A_{t-1}\in\FM wKR$ with $\dm{A_c}\le b$ for all
$c$ such that every $X\in\mathcal P$ is isomorphic to some $A_c$.
\item For every hyperfinite set $H\subseteq\FM wKR$ and every real $\eta>0$ there are $t,b\in\N$ and
$A_0,\dots,A_{t-1}\in\FM wKR$ with $\dm{A_c}\le b$ for all $c$ such that for every $M\in H$ there
are $s\in\N$, a map $\tau\colon\nset s\to\nset t$ and an injective $R$-linear map
$j\colon\prod_{i\in\nset s}A_{\tau(i)}\to M$ with $(1-\eta)\dm M\le\dim_K\im j$.
\end{enumerate}
\end{lemma}
% Lean: map_smul_of_basis, iso_of_code_eq, iso_of_tagged_code_eq (B0037/IsoDetect.lean), FinMod.zero, FinMod.zero_dim, finrank_mono_restrictScalars, iSupIndep.eq_zero_of_sum, tagCode, iso_of_tagCode_eq, exists_iso_list, Hyperfinite.exists_list (B0037/IsoList.lean), Bs (B0037/CommonMap.lean)

\begin{proof}
(a) Fix a basis $b^R$ of $R$. If $(K,R)$-spaces $X$, $X'$ have bases $e$, $e'$ indexed by the same
finite set with $C(b^R,e)=C(b^R,e')$, the $K$-linear bijection $\theta$ with $\theta(e_k)=e'_k$
satisfies $\theta(b^R_se_k)=b^R_s\theta(e_k)$ for all $s,k$, hence is $R$-linear by the argument in
the proof of \cref{lem:hom-equations}(b), and $X\cong X'$. Give every $X\in\mathcal P$ a basis
indexed by $\nset{\dm X}$ and the record $(\dm X,C(b^R,e_X))$: a number at most $b$ and a family,
indexed by $\nset{\dim_KR}$, of square matrices of that size over the finite field $K$. These records
form a finite set, and members of $\mathcal P$ with the same record are isomorphic. Taking one member
of $\mathcal P$ for each record that occurs, and the zero module for the other records, gives the
list.

(b) Let $b$ be given by the hyperfiniteness of $H$ for $\eta$ and let $P_{M,0},\dots,P_{M,s_M-1}$ be
the blocks of $M\in H$. Apply (a) to the set of all $P_{M,i}$. For $M\in H$ choose $\tau(i)$ and
isomorphisms $\sigma_i\colon A_{\tau(i)}\to P_{M,i}$ and put $j(x)=\sum_i\sigma_i(x_i)$. If
$j(x)=0$, independence gives $\sigma_i(x_i)=0$, so $x_i=0$, for every $i$; and $\im j=\sum_iP_{M,i}$,
whence $(1-\eta)\dm M\le\dim_K\im j$.
\end{proof}

\section{Common maps, deficiency and deletion}\label{sec:commonmap}

% A common homomorphism from a direct sum
This section proves \cref{thm:commonmap}.

Joint images are the quantities through which a partial decomposition passes from one module to
another. A family of independent blocks of a module $M$ isomorphic to $A_{\tau(i)}$, $i\in I$, is an
injective map from $\Bt\tau=\prod_{i\in I}A_{\tau(i)}$ into $M$, so by \cref{prop:counting}(d) below every tuple
$U$ has deficiency $\sigma(U)-\dim_K\jim UM\le0$. These deficiencies involve $M$ only through the
numbers $\dim_K\jim UM$, which \cref{lem:joint-tests} reads off from two ranks on $M$. If a module
$N$ has nearly the same normalised ranks, then, after the multiplicities are rescaled by the ratio
of the dimensions, the deficiencies with respect to $N$ are small compared with $\dm N$, and
\cref{prop:counting}(e) and \cref{lem:deleting} turn this into a map $\Bt\tau\to N$ that is injective on
most of the copies, that is into independent blocks of $N$ covering most of its dimension.

Throughout, $K$ is a field, $R$ a $K$-algebra, $t\in\N$, $A_0,\dots,A_{t-1}\in\FM wKR$ and
$Y\in\FM{w_2}KR$; $\tup$ and $\jim UY$ are as in \cref{def:jointimage}.

\begin{proposition}\label{prop:counting}
Let $I$ be a finite set and $\tau\colon I\to\nset t$ a map. Let $\Bt\tau=\prod_{i\in I}A_{\tau(i)}$
and $\Theta=\prod_{i\in I}\Hom_R(A_{\tau(i)},Y)$, with the coordinatewise operations. For $U\in\tup$
put $\sigma(U)=\sum_{i\in I}\dim_KU_{\tau(i)}$ and $\prod U=\{x\in\Bt\tau:x_i\in U_{\tau(i)}\text{ for
all }i\}$. For $\theta\in\Theta$ let $F_\theta\colon\Bt\tau\to Y$ be the $R$-linear map
$F_\theta(x)=\sum_i\theta_i(x_i)$; for $x\in\Bt\tau$ let $\ev_x\colon\Theta\to Y$ be the $K$-linear map
$\ev_x(\theta)=F_\theta(x)$ and $U(x)\in\tup$ the tuple with
$U(x)_c=\spn_K\{x_i:\tau(i)=c\}$.
\begin{enumerate}[label=(\alph*)]
\item For $m\colon\nset t\to\N$, $I=\{(c,k):c\in\nset t,\ k\in\nset{m_c}\}$ and $\tau(c,k)=c$,
$\sigma(U)=\sum_cm_c\dim_KU_c$ for every $U\in\tup$.
\item For every $U\in\tup$, $\dim_K\prod U=\sigma(U)$.
\item For every $x\in\Bt\tau$, $\im\ev_x=\jim{U(x)}Y$.
\item For every $R$-linear map $F\colon\Bt\tau\to Y$ and every $U\in\tup$,
$\sigma(U)\le\dim_K\ker F+\dim_K\jim UY$.
\item Let $K$ be finite with $q$ elements and let $\beta\in\N$ satisfy
$\sigma(U)\le\dim_K\jim UY+\beta$ for every $U\in\tup$. Then there is $\theta\in\Theta$ with
$q^{\dim_K\ker F_\theta}\le\card\tup\,q^\beta$.
\end{enumerate}
\end{proposition}
% Lean: Bs, Theta, sigmaU, piU, sumHom, sumHom_apply, evx, evx_apply, spanOf, mem_spanOf, sigmaU_sigma, finrank_piU, range_evx, finrank_ker_restrictScalars, lower_bound, finite_hom, finite_submodule, card_ker_evx, mem_piU_of_spanOf_eq, card_fiber_le, exists_small_kernel (B0037/CommonMap.lean), finrank_pi_submodule (B0037/RankBounds.lean), finrank_map_add_finrank_inf_ker (B0037/Act.lean)

\begin{proof}
(a) The fibre of $c$ is $\{c\}\times\nset{m_c}$, with $m_c$ elements. (b) $\prod U$ is linearly
isomorphic to $\prod_iU_{\tau(i)}$.

(c) Every $\ev_x(\theta)=\sum_i\theta_i(x_i)$ lies in $\jim{U(x)}Y$, since $x_i\in U(x)_{\tau(i)}$.
Conversely, for $c\in\nset t$, $f\in\Hom_R(A_c,Y)$ and $i$ with $\tau(i)=c$, the $\theta$ with
coordinate $f$ at $i$ and $0$ elsewhere has $\ev_x(\theta)=f(x_i)$; as $\im\ev_x$ is a subspace and
$f$ is $K$-linear, $f(U(x)_c)\subseteq\im\ev_x$.

(d) For $x\in\prod U$, $F(x)=\sum_i(F\circ\iota_i)(x_i)$ with $\iota_i\colon A_{\tau(i)}\to\Bt\tau$
the inclusion of the coordinate $i$ and $x_i\in U_{\tau(i)}$, so $F(\prod U)\subseteq\jim UY$. By
\cref{lem:matact}(a) for $F$ as a $K$-linear map and (b),
$\dim_KF(\prod U)+\dim_K(\prod U\cap\ker F)=\sigma(U)$; the first term is at most
$\dim_K\jim UY$, the second at most $\dim_K\ker F$.

(e) Since $K$ is finite, $A_c$, $Y$, $\Bt\tau$, $\Theta$ and $\tup$ are finite sets, and a
$K$-space $V$ has $q^{\dim_KV}$ elements. For $x\in\Bt\tau$ let $k(x)=\card{\ker\ev_x}$. First,
rank--nullity for $\ev_x$ and (c) give $k(x)\,q^{\dim_K\jim{U(x)}Y}=\card\Theta$, and the hypothesis
gives $q^{\sigma(U(x))}\le q^{\dim_K\jim{U(x)}Y}q^\beta$, so $k(x)\,q^{\sigma(U(x))}\le\card\Theta\,
q^\beta$. Second, for $U\in\tup$, every $x$ with $U(x)=U$ lies in $\prod U$, so by (b) there are at
most $q^{\sigma(U)}$ of them; summing the first bound over them and dividing by $q^{\sigma(U)}$
gives $\sum_{x:\,U(x)=U}k(x)\le\card\Theta\,q^\beta$. Third, counting the pairs
$(\theta,x)\in\Theta\times\Bt\tau$ with $F_\theta(x)=0$, that is $\ev_x(\theta)=0$, in both orders,
\[
\sum_{\theta\in\Theta}\card{\ker F_\theta}=\sum_{x\in\Bt\tau}k(x)
=\sum_{U\in\tup}\ \sum_{x:\,U(x)=U}k(x)\le\card\tup\,\card\Theta\,q^\beta
=\sum_{\theta\in\Theta}\card\tup\,q^\beta .
\]
If $\card{\ker F_\theta}=q^{\dim_K\ker F_\theta}$ exceeded $\card\tup\,q^\beta$ for every $\theta$,
the left-hand side would exceed the right-hand side, as $\Theta$ is nonempty. Hence some $\theta$
satisfies the claim.
\end{proof}

\begin{proof}[Proof of \cref{thm:commonmap}]
Put $I=\{(c,k):c\in\nset t,\ k\in\nset{m_c}\}$, $\tau(c,k)=c$, and let
$e\colon\Bt\tau\to\prod_cA_c^{m_c}$ be the $R$-linear bijection $e(x)_c(k)=x_{(c,k)}$; then
$\dim_K\ker(G\circ e)=\dim_K\ker G$ for every $R$-linear $G$ on $\prod_cA_c^{m_c}$. For (a),
\cref{prop:counting}(d) applied to $F\circ e$ and \cref{prop:counting}(a) give
$\sigma_m(U)=\sigma(U)\le\dim_K\ker F+\dim_K\jim UY$. For (b), by \cref{prop:counting}(a) the
hypothesis is that of \cref{prop:counting}(e), which gives $\theta$; take $F=F_\theta\circ e^{-1}$.
\Cref{prop:counting} assumes neither $\dim_KR<\infty$ nor, except in (e), that $K$ is finite, which
gives the general form stated after \cref{thm:commonmap}. For the zero map, $\ker0=B$ has dimension
$\sum_cm_c\dm{A_c}\le\beta$, and $L\ge1$, so $q^{\dim_K\ker0}\le q^\beta\le Lq^\beta$.
\end{proof}

Taking for $\beta$ the largest deficiency turns \cref{thm:commonmap} into an estimate of the least
kernel, and the deficiencies of tuples are compared with deficiencies of subspaces of a direct sum.

\begin{corollary}\label{cor:deficiency}
Let $K$ be a field, $R$ a $K$-algebra, $t\in\N$, $A_0,\dots,A_{t-1}\in\FM wKR$, $m\colon\nset t\to\N$
and $Y\in\FM wKR$. Let $B$, $\tup$ and $\sigma_m$ be as in \cref{thm:commonmap}. In (a), put
$L=\card\tup$. For $U\in\tup$ let $\operatorname{def}(U)=\sigma_m(U)-\dim_K\jim UY\in\mathbb Z$.
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be finite with $q$ elements and $\dim_KR<\infty$. There are $D\in\N$ and an $R$-linear
map $F_0\colon B\to Y$ such that $\operatorname{def}(U)\le D$ for every $U\in\tup$ with equality for
some $U$, $\dim_K\ker F_0\le\dim_K\ker F$ for every $R$-linear $F\colon B\to Y$, and
$D\le\dim_K\ker F_0\le D+\fl{\log_qL}$.
\item Let $I_m=\{(c,k):c\in\nset t,\ k\in\nset{m_c}\}$ and $B'=\prod_{(c,k)\in I_m}A_c$, and for a
$K$-subspace $X\subseteq B'$ let $\Sigma(X)=\sum_{F\in\Hom_R(B',Y)}F(X)\subseteq Y$. For every
$K$-subspace $X\subseteq B'$ there is $U\in\tup$ with $\dim_KX-\dim_K\Sigma(X)\le\operatorname{def}(U)$,
and for every $U\in\tup$ there is a $K$-subspace $X\subseteq B'$ with
$\operatorname{def}(U)\le\dim_KX-\dim_K\Sigma(X)$.
\end{enumerate}
\end{corollary}
% Lean: deficiency, deficiency_bot, cor_deficiency, imageSum, cor_deficiency_subspaces (P0032/Kernel.lean), piU, finrank_piU, sigmaU_sigma (B0037/CommonMap.lean)

In (b), $\Hom_R(B',Y)$ is a space of $K$-linear maps $B'\to Y$; (b) bounds the amount
$\dim_KX-\dim_K\Sigma(X)$ by which a subspace $X$ of $B'$ exceeds its image under this whole space
by the deficiency of a tuple, and the deficiency of every tuple by such an amount. Fortin and
Reutenauer \cite[Theorem~1, p.~4]{FortinReutenauer2004} state that for an $n\times p$ linear matrix
over a free algebra and $r<\min(n,p)$, the rank of the matrix in the free field,
equivalently its inner rank, is at most $r$ if and only if invertible constant row and column
operations produce a zero block of size $(n-i)\times(p-j)$ with $i+j=r$.

\begin{proof}
(a) $\tup$ is finite and contains the zero tuple, with $\operatorname{def}(0)=0$. Let $U_0$ maximise
$\operatorname{def}$ and $D=\operatorname{def}(U_0)\in\N$. By \cref{thm:commonmap}(a) at $U_0$,
$D\le\dim_K\ker F$ for every $F$, and \cref{thm:commonmap}(b) for $\beta=D$ gives $F_1$ with
$q^{\dim_K\ker F_1}\le Lq^D$. Let $F_0$ have $\dim_K\ker F_0=D+e$ least among all $R$-linear maps
$B\to Y$, $e\in\N$. Then $q^eq^D\le q^{\dim_K\ker F_1}\le Lq^D$, so $q^e\le L$ and $e\le\fl{\log_qL}$ as $q\ge2$.

(b) For $X\subseteq B'$ let $U_c=\sum_k\pr_{(c,k)}(X)$. Then $X\subseteq\prod_{(c,k)\in I_m}U_c$, a
space of dimension $\sigma_m(U)$, and $f(U_c)=\sum_k(f\circ\pr_{(c,k)})(X)\subseteq\Sigma(X)$ for
$f\in\Hom_R(A_c,Y)$, so $\jim UY\subseteq\Sigma(X)$; this gives the first inequality. Conversely, for $U\in\tup$ let
$X=\prod_{(c,k)\in I_m}U_c$, of dimension $\sigma_m(U)$. For $F\in\Hom_R(B',Y)$ and $x\in X$,
$F(x)=\sum_{(c,k)}(F\circ\iota_{(c,k)})(x_{(c,k)})$ with $F\circ\iota_{(c,k)}\in\Hom_R(A_c,Y)$ and
$x_{(c,k)}\in U_c$, so $\Sigma(X)\subseteq\jim UY$, which gives the second inequality.
\end{proof}

The estimate of \cref{prop:counting}(e) controls the kernel of $F_\theta$ in dimension. We now pass
to a submodule on which the map is injective.

\begin{lemma}\label{lem:deleting}
Let $I$ be a finite set and $\tau\colon I\to\nset t$ a map, with $\Bt\tau$ and $\sigma$ as in
\cref{prop:counting}. For $S\subseteq I$, the submodule $B_S\le\Bt\tau$ of \emph{vectors supported on
$S$} is $B_S=\{x\in\Bt\tau:x_i=0\text{ for all }i\in I\setminus S\}$.
\begin{enumerate}[label=(\alph*)]
\item If $S\subseteq S'\subseteq I$, then $B_S\le B_{S'}$.
\item For every $R$-linear map $F\colon\Bt\tau\to Y$ there is $S\subseteq I$ with
$\card I-\card S\le\dim_K\ker F$ such that every $x\in B_S$ with $F(x)=0$ is $0$.
\item Let $K$ be finite with $q$ elements, and let $\beta,c_0\in\N$ satisfy $\card\tup\le q^{c_0}$
and $\sigma(U)\le\dim_K\jim UY+\beta$ for every $U\in\tup$. Then there are $S\subseteq I$ and an
$R$-linear map $F\colon\Bt\tau\to Y$ with $\card I-\card S\le\beta+c_0$ such that every $x\in B_S$
with $F(x)=0$ is $0$.
\item For every $S\subseteq I$ and every $a\in\N$ with $\dm{A_c}\le a$ for all $c\in\nset t$,
$\dim_K\Bt\tau\le\dim_KB_S+(\card I-\card S)\,a$.
\end{enumerate}
\end{lemma}
% Lean: supported, mem_supported, supported_mono, drop_copies, packing (B0037/CommonMap.lean), finrank_Bs_le (B0037/FiniteTest.lean)

\begin{proof}
(a) is clear. (b) We show by induction on $k\in\N$: for every $S\subseteq I$ with
$\dim_K(\ker F\cap B_S)\le k$ there is $S'\subseteq S$ with $\card S-\card{S'}\le k$ and
$\ker F\cap B_{S'}=0$. If $\ker F\cap B_S=0$, take $S'=S$; this settles $k=0$. Otherwise choose
$v\ne0$ in $\ker F\cap B_S$ and $i$ with $v_i\ne0$; then $i\in S$, and
$\ker F\cap B_{S\setminus\{i\}}$ is a proper subspace of $\ker F\cap B_S$ by (a), since it does not
contain $v$. So its dimension is at most $k-1$ when $\dim_K(\ker F\cap B_S)\le k$, and the induction
hypothesis applied to $S\setminus\{i\}$ gives $S'$ with $\card S-\card{S'}\le k$. Apply this to
$S=I$ and $k=\dim_K\ker F$.

(c) \Cref{prop:counting}(e) gives $\theta$ with
$q^{\dim_K\ker F_\theta}\le\card\tup\,q^\beta\le q^{\beta+c_0}$, so $\dim_K\ker F_\theta\le\beta+c_0$
as $q>1$; apply (b) to $F_\theta$.

(d) The projection of $\Bt\tau$ onto the coordinates outside $S$ has kernel $B_S$ and an image of
dimension at most $(\card I-\card S)\,a$; apply rank--nullity.
\end{proof}

\section{Finite tests, transfer and the infinite-field obstruction}\label{sec:finite}

% Finite tests, compatible metrics and infinite fields
This section proves \cref{thm:close,thm:transfer}. The first clause of \cref{thm:close}(a) is
\cref{lem:matact}(f). Over a finite field, equal ranks on the matrices $\HC C$ of
\cref{lem:hom-equations} detect isomorphism in bounded dimension (\cref{lem:exact-detection}). In
large dimension the joint images of two modules are compared through \cref{lem:joint-tests}, and
the common map of \cref{lem:deleting} carries most of a sum of blocks of one module into the other
(\cref{prop:finite-tests}). Compactness turns the finite list of tests into a tolerance for every
compatible metric (\cref{sec:finite-metrics}), and over an infinite field the two-dimensional
modules $D_x$ of $\Kr2K$ give part (b) (\cref{prop:infinite-fields}). In \cref{sec:transfer} the
multiplicities of the blocks are rescaled, which proves \cref{thm:transfer}.

\subsection{Exact detection and finite tests}\label{sec:finite-tests}

\begin{lemma}\label{lem:exact-detection}
Let $K$ be a finite field, $R$ a $K$-algebra and $b=(b_s)_{s\in I_R}$ a basis of $R$ over $K$,
indexed by a set $I_R$. Let $X$ and $Y$ be $(K,R)$-spaces (\cref{sec:tests}) of finite dimension
over $K$ with $\dim_KX=\dim_KY$. Suppose that for every $d\in\N$ with $d\le\dim_KX$ and every
family $C=(C_s)_{s\in I_R}$ of $d\times d$ matrices over $K$, with rows and columns indexed by
$\nset d$, we have $\hr X(\HC C)=\hr Y(\HC C)$, where $\HC C$ is the matrix of
\cref{lem:hom-equations} formed with the basis $b$. Then there is an $R$-linear bijection $X\to Y$.
\end{lemma}
% Lean: iso_of_rank_eq, finite_hom_of_fd, finiteDimensional_quot, finrank_quot_le, finrank_lt_of_lt, finrank_submodule_le, homQuotEquiv, card_le_ker_eq, card_le_ker_split (B0037/IsoDetect.lean)

\begin{proof}
Let $q=\card K$. Since $K$ is finite, all spaces below are finite sets, and so are the sets of
$R$-linear maps between them and the set of $R$-submodules of $X$. For an $R$-submodule $W\le X$
and $Z\in\{X,Y\}$ let $a_Z(W)$ and $k_Z(W)$ be the numbers of $f\in\Hom_R(X,Z)$ with
$W\subseteq\ker f$ and with $\ker f=W$, respectively. The maps with $W\subseteq\ker f$ correspond
bijectively, by $f\mapsto\bar f$, to $\Hom_R(X/W,Z)$, where the $(K,R)$-space $X/W$ has dimension
$d\le\dim_KX$. Let $e$ be a basis of $X/W$ indexed by $\nset d$ and $C=C(b,e)$ its structure array.
By \cref{lem:hom-equations}(c), $\dim_K\Hom_R(X/W,Z)=d\dim_KZ-\hr Z(\HC C)$, which by hypothesis is
the same for $Z=X$ and $Z=Y$; as a $K$-vector space of dimension $r$ has $q^r$ elements,
$a_X(W)=a_Y(W)$. Sorting maps by their kernels gives $a_Z(W)=\sum_{W'}k_Z(W')$, the sum over the
submodules $W'\supseteq W$ of $X$. Every $W'\supsetneq W$ has $\dim_KW'>\dim_KW$, so downward
induction on $\dim_KW$ gives $k_X(W)=k_Y(W)$ for every $W$. For $W=0$ the identity of $X$ shows
$k_X(0)\ge1$, so there is an injective $R$-linear map $X\to Y$, which is bijective since
$\dim_KX=\dim_KY$.
\end{proof}

\begin{remark}\label{rem:equality}
Let $K$ be a field, $R$ a $K$-algebra, $M\in\FM{w_1}KR$ and $N\in\FM{w_2}KR$ with $\dm M>0$,
$\dm N>0$ and $\rk M=\rk N$. By \cref{lem:matact}(f), $\hr M(B)\dm N=\hr N(B)\dm M$ for every
matrix $B$ over $R$ indexed by finite sets. If moreover $K$ is finite and $\dim_KR<\infty$, then by
\cref{lem:sums}(b) and \cref{lem:exact-detection} there is an $R$-linear bijection
$M^{\dm N}\to N^{\dm M}$, and an $R$-linear bijection $M\to N$ if $\dm M=\dm N$. Conversely, let
$K$ be any field, $R$ a $K$-algebra, $M,N\in\FM wKR$ and $a,b\ge1$ with $M^a\cong N^b$. Then
$a\dm M=b\dm N$ and, by \cref{lem:sums}(a),(b), $a\hr M(A)=b\hr N(A)$ for every $A\in\Mat R$; if
$\dm M=0$, then $\dm N=0$ and both ranks vanish, and otherwise
\[
\rk M(A)=\frac{a\hr M(A)}{a\dm M}=\frac{b\hr N(A)}{b\dm N}=\rk N(A).
\]
Hence, over a finite field with $\dim_KR<\infty$, modules $M,N\in\FM wKR$ of positive dimension
satisfy $\rk M=\rk N$ if and only if $M^{\dm N}\cong N^{\dm M}$. Elek
\cite[Proposition~4.1, p.~10]{Elek2016v2} states that two modules have equal rank functions if and
only if every indecomposable module has the same normalised weight in both.
\end{remark}
% Lean: rankOn_mul_eq_of_normRank_eq, cor_pow_iso_of_normRank_eq, cor_normRank_eq_of_pow_iso, cor_normRank_eq_iff, cor_iso_of_normRank_eq (P0032/Powers.lean)

The following proposition is the second clause of \cref{thm:close}(a).

\begin{proposition}\label{prop:finite-tests}
Let $K$ be a finite field, $R$ a $K$-algebra with $\dim_KR<\infty$ and $H\subseteq\FM wKR$ a
hyperfinite set. For every real number $\varepsilon>0$ there are $t\in\N$, a list
$T_0,\dots,T_{t-1}$ in $\Mat R$ and a real number $\delta>0$ such that for every $M\in H$ and every
$N\in\FM wKR$ with $\dm N>0$,
\[
1-\delta\le\frac{\dm M}{\dm N}\le1+\delta\quad\text{and}\quad
\abs{\rk M(T_i)-\rk N(T_i)}<\delta\ \text{for every }i\in\nset t
\]
imply $M\close\varepsilon N$.
\end{proposition}
% Lean: finite_test, epsClose_of_one_le, packing_dim_bounds, epsClose_of_iso, finrank_top_restrictScalars, jointImage_close, epsClose_of_dim_lt (B0037/FiniteTest.lean)

\begin{proof}
If $\varepsilon\ge1$, take $t=0$ and $\delta=1$: the zero submodules witness $M\close\varepsilon N$
for all $M,N$. Let $0<\varepsilon<1$ and $q=\card K$. By \cref{lem:finite-list}(b) for the error
$\varepsilon/4$ there are $t_0,L\in\N$ and $A_0,\dots,A_{t_0-1}\in\FM wKR$ with $\dm{A_c}\le L$ such
that every $M\in H$ admits $s\in\N$, $\tau\colon\nset s\to\nset{t_0}$ and an injective $R$-linear
map $j\colon\Bt\tau\to M$ with $(1-\varepsilon/4)\dm M\le\dim_K\im j$. Put $a=\max(1,L)$, let
$\tup$ be the set of tuples of subspaces of $A_0,\dots,A_{t_0-1}$ and $c_0=\card\tup$, so that
$\card\tup\le q^{c_0}$, and put
\[
n_0=\cl{8a(c_0+1)/\varepsilon}+1,\qquad
\delta=\min\Bigl\{\frac12,\ \frac{\varepsilon}{24a},\ \frac1{2n_0}\Bigr\}.
\]
Fix a basis of $R$ indexed by $\nset{\dim_KR}$. The tests are the matrices $\pad{J_U}$ and
$\pad{H_U}$ of \cref{lem:joint-tests} for $U\in\tup$, and $\pad{\HC C}$ for the families $C$ of
$d\times d$ matrices over $K$ indexed by $\nset{\dim_KR}$ with $d<n_0$; there are finitely many,
since $\tup$ and $K$ are finite. Let $M\in H$ and $N$ satisfy the hypotheses, and write $m=\dm M$
and $n=\dm N$. Then $(1-\delta)n\le m\le(1+\delta)n$, and $m\ge n/2>0$.

Let $n<n_0$. Then $\abs{m-n}\le\delta n<\delta n_0\le\frac12$, so $m=n$. For $d\le m$ and $C$ as
above, $d<n_0$, and \cref{lem:matact}(f) gives
$\abs{\hr M(\HC C)-\hr N(\HC C)}=n\abs{\rk M(\pad{\HC C})-\rk N(\pad{\HC C})}<\delta n<1$, so these
natural numbers are equal. By \cref{lem:exact-detection}, $M\cong N$, and $P=M$, $Q=N$ witness
$M\close\varepsilon N$.

Let $n\ge n_0$, and take $s$, $\tau$ and $j$ for $M$. Let $U\in\tup$ and put
$e_X=\rk X(\pad{J_U})-\rk X(\pad{H_U})$ for $X\in\{M,N\}$, so that $\dim_K\jim UX=\dm Xe_X$ by
\cref{lem:joint-tests}(c) and $0\le e_M\le1$ as $\jim UM\le M$. The tests give $e_M-e_N<2\delta$, and
$(m-n)e_M\le\delta n$, since the left side is at most $0$ if $m\le n$ and at most $m-n$ otherwise.
Hence $\dim_K\jim UM=(m-n)e_M+ne_M\le\dim_K\jim UN+3\delta n$. As $\ker j=0$,
\cref{prop:counting}(d) for $F=j$ gives $\sigma(U)\le\dim_K\jim UM$, so with $\beta=\cl{3\delta n}$
we have $\sigma(U)\le\dim_K\jim UN+\beta$ for every $U\in\tup$. By \cref{lem:deleting}(c) there are
$S\subseteq\nset s$ and an $R$-linear map $F\colon\Bt\tau\to N$ with $s-\card S\le\beta+c_0$ that
is injective on $B_S$. Then $P=j(B_S)\le M$ and $Q=F(B_S)\le N$ are both isomorphic to $B_S$. Since
$8a(c_0+1)\le\varepsilon n$, $a\delta\le\varepsilon/24$ and $n\le2m$,
\[
(s-\card S)a\le(3\delta n+1+c_0)a\le\frac{\varepsilon n}8+\frac{\varepsilon n}8\le\frac{\varepsilon m}2,
\]
and, since $\dim_K\Bt\tau=\dim_K\im j\ge(1-\varepsilon/4)m$, \cref{lem:deleting}(d) gives
$\dim_KB_S\ge\dim_K\Bt\tau-(s-\card S)a\ge(1-\tfrac34\varepsilon)m\ge(1-\varepsilon)m$. With
$m\ge(1-\delta)n$ and $\delta\le\varepsilon/24$ also $\dim_KB_S\ge(1-\tfrac34\varepsilon-\delta)n
\ge(1-\varepsilon)n$. Thus $P$ and $Q$ witness $M\close\varepsilon N$.
\end{proof}

\subsection{Compatible metrics}\label{sec:finite-metrics}

For a ring $S$ the box $\mathcal B(S)=\prod_{A\in\Mat S}[0,\cols A]\subseteq\Rl^{\Mat S}$ is
compact by Tychonoff's theorem. For fixed sizes and matrices each clause of
\cref{def:sylvester} is an equality or a weak inequality between finitely many of the continuous
evaluations $r\mapsto r(A)$, so the Sylvester functions form a closed subset of $\Rl^{\Mat S}$ and
$\mathcal B_{\Syl}(S)=\{x\in\Syl S:x\in\mathcal B(S)\}$ is compact. By \cref{lem:matact}(f),
$\rk M\in\mathcal B(R)$ for every $M\in\FM wKR$. Let $d$ be a compatible metric on a space $X$ and
$C\subseteq X$ compact. Finitely many continuous functions $f_i$ on $X$ are uniformly continuous on
$C$ by the theorem of Heine and Cantor, so for every $\varepsilon>0$ there is $\delta>0$ with
$\abs{f_i(x)-f_i(y)}<\varepsilon$ for all $i$ and all $x,y\in C$ with $d(x,y)<\delta$. For every
infinite set $\Omega$, every map $p\colon\Omega\to C$ and every $\delta>0$ there are $a\ne b$ in
$\Omega$ with $d(p(a),p(b))<\delta$, since $C$ is covered by finitely many balls of radius
$\delta/2$.

This proves the third clause of \cref{thm:close}(a). Let $K$, $R$, $H$, $d$ and $\varepsilon$ be as
there, and let $T_0,\dots,T_{t-1}$ and $\delta_1$ be given by \cref{prop:finite-tests}. Uniform
continuity of the evaluations $x\mapsto x(T_i)$ on $\mathcal B_{\Syl}(R)$ gives $\delta_2>0$ with
$\abs{x(T_i)-y(T_i)}<\delta_1$ for all $i$ and all $x,y\in\mathcal B_{\Syl}(R)$ with
$d(x,y)<\delta_2$. For $\delta=\min(\delta_1,\delta_2)$, every $M\in H$ and $N$ as in
\cref{thm:close}(a)(iii) satisfy the hypotheses of \cref{prop:finite-tests}, since
$\rk M,\rk N\in\mathcal B_{\Syl}(R)$, so $M\close\varepsilon N$.

If a ring $R$ is countable, then $\Mat R$ is countable, $\Rl^{\Mat R}$ is a countable product of
metrisable spaces and hence metrisable, and so is its subspace $\Syl R$: there is a compatible
metric on $\Syl R$. In particular, for a countably infinite field $K$ the algebra $\Kr2K$, a set of
$3\times3$ matrices over $K$, is countable, and there is a compatible metric $d$ on $\Syl{\Kr2K}$
such that for every real number $\delta>0$ there are $M,N\in\FM uK{\Kr2K}$ with $\dm M=\dm N=2$ such that
$\rk M$ and $\rk N$ lie in $\Syl{\Kr2K}$, $d(\rk M,\rk N)<\delta$, and $M\close{1/4}N$ does not hold
(\cref{thm:close}(b)(iii)).
% Lean: box, sylBox, isCompact_box, isClosed_sylSet, isCompact_sylBox, normRank_mem_box, uniform_close_on_compact, exists_close_pair, metric_form (B0037/SylTopology.lean), cor_exists_metric, cor_countable_metric (P0032/Folner.lean)

\subsection{Infinite fields}\label{sec:finite-infinite}

Let $K$ be a field and $x\in K$. The map $\phi_x\colon\Kr2K\to K^{2\times2}$,
\[
\phi_x(A)=\begin{pmatrix}A_{0,0}&0\\A_{1,0}+xA_{2,0}&A_{1,1}\end{pmatrix},
\]
is a homomorphism of $K$-algebras: it is $K$-linear and sends $1$ to $1$, and by the product entries
of \cref{lem:kronecker} the lower left entry of $\phi_x(AB)$ is
$(A_{1,0}+xA_{2,0})B_{0,0}+A_{1,1}(B_{1,0}+xB_{2,0})$, that of $\phi_x(A)\phi_x(B)$, while the other
entries agree directly. Let $D_x\in\FM uK{\Kr2K}$ be the space $K^2$ of vectors $v=(v_0,v_1)$ with
$A\cdot v=\phi_x(A)v$, so $\dm{D_x}=2$, and let $D_x^k$ be its $k$-th power (\cref{def:finmod}),
of dimension $2k$. For $a,b,c,e\in K$ the matrix
\[
\langle a,b,c,e\rangle=\begin{pmatrix}a&0&0\\b&c&0\\e&0&c\end{pmatrix}\in\Kr2K
\]
acts by $\langle a,b,c,e\rangle\cdot v=(av_0,\ (b+xe)v_0+cv_1)$ on $D_x$, and coordinatewise on
$D_x^k$.

\begin{proposition}\label{prop:infinite-fields}
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a field, $R$ a $K$-algebra, $H\subseteq\FM wKR$ and $L\in\N$ with $\dm M\le L$ for
every $M\in H$. Then $H$ is hyperfinite.
\item Let $K$ be a field and $x,y\in K$. If $D_x\cong D_y$, then $x=y$. For every $k\in\N$,
$D_x^k\close{1/2}D_y^k$. If $x\ne y$, then for every $k\ge1$ and every real number
$\varepsilon<1/2$, $D_x^k\close\varepsilon D_y^k$ does not hold.
\item For every field $K$ the set $\{M\in\FM uK{\Kr2K}:\dm M=2\}$ is hyperfinite.
\end{enumerate}
Let $K$ be an infinite field in the universe $u$. There is a hyperfinite set
$H\subseteq\FM uK{\Kr2K}$ such that for every real number $\varepsilon<1/2$ and every $k\in\N$
with $k\ge1$:
\begin{enumerate}[label=(\alph*),resume]
\item for every $t\in\N$ and every list $T_0,\dots,T_{t-1}$ in $\Mat{\Kr2K}$ there are $M,N\in H$
with $\dm M=\dm N=2k$ and $\rk M(T_i)=\rk N(T_i)$ for every $i\in\nset t$ such that
$M\close\varepsilon N$ does not hold;
\item for every compatible metric $d$ on $\Syl{\Kr2K}$ and every real number $\delta>0$ there are
$M,N\in H$ with $\dm M=\dm N=2k$ such that $\rk M$ and $\rk N$ lie in $\Syl{\Kr2K}$,
$d(\rk M,\rk N)<\delta$, and $M\close\varepsilon N$ does not hold.
\end{enumerate}
\end{proposition}
% Lean: kron2Mat, kron_entries, kron2Hom, kron2End, kmod2, kmod2_smul, kmod2_dim, kel, kel_smul, iSupIndep_single, hyperfinite_of_bounded, eq_of_kmod2_iso, hyperfinite_dim2, finite_test_fails, metric_fails (B0037/InfiniteField.lean), pow_dim, kel_pow_smul, finrank_le_of_iso, sinkSub, sink_smul_eq, sinkEquiv, le_finrank_sinkSub, pow_close_half, pow_not_close_lt, hyperfinite_pows, exists_ne_normRank_eq, cor_infinite_pow_lt (P0032/Witnesses.lean)

\begin{proof}
(a) For $\eta>0$ take $b=L$, and for $M\in H$ the family with the single member $P_0=M$, which is
independent, has $\dim_KP_0\le L$ and has sum $M$.

(b) Let $\phi\colon D_x\to D_y$ be an $R$-linear bijection, $R=\Kr2K$; it is $K$-linear. Put
$w=\phi((1,0))$. In $D_x$ we have $\langle1,0,0,0\rangle\cdot(1,0)=(1,0)$,
$\langle0,1,0,0\rangle\cdot(1,0)=(0,1)$ and $\langle0,0,0,1\rangle\cdot(1,0)=x(0,1)$. Applying
$\phi$ gives $w=(w_0,0)$, $\phi((0,1))=(0,w_0)$ and
$(0,yw_0)=\langle0,0,0,1\rangle\cdot w=\phi(x(0,1))=x(0,w_0)$. Since $\phi$ is injective, $w\ne0$,
so $w_0\ne0$ and $x=y$.

Let $k\in\N$ and let $P_x\le D_x^k$ be the set of $v$ with $v_{j,0}=0$ for every $j\in\nset k$. The
first coordinate of $\phi_x(A)v_j$ is $A_{0,0}v_{j,0}$, so $P_x$ is a submodule, and for $v_{j,0}=0$
we get $\phi_x(A)v_j=(0,A_{1,1}v_{j,1})$, which does not depend on $x$. Hence the identity of the
underlying vectors is an $R$-linear bijection $P_x\to P_y$. As $p\mapsto(p_{j,1})_{j\in\nset k}$
maps $P_x$ onto $K^k$, $\dim_KP_x\ge k=\frac12\cdot2k$, and $D_x^k\close{1/2}D_y^k$.

Now let $x\ne y$, $k\ge1$, and let $\phi\colon P\to Q$ be an $R$-linear bijection
between submodules $P\le D_x^k$ and $Q\le D_y^k$. For $a=\langle0,1,0,0\rangle$ and
$a'=\langle0,0,0,1\rangle$ the action formula gives $a'v=x(av)$ on $D_x^k$ and $a'v=y(av)$ on
$D_y^k$. For $p\in P$,
\[
x\,\phi(ap)=\phi(a'p)=a'\phi(p)=y\,a\phi(p)=y\,\phi(ap),
\]
so $\phi(ap)=0$ and $ap=0$, that is $p_{j,0}=0$ for every $j\in\nset k$. Hence
$p\mapsto(p_{j,1})_{j\in\nset k}$ is an injective $K$-linear map $P\to K^k$, and
$\dim_KP\le k<(1-\varepsilon)\,2k$ for $\varepsilon<1/2$: $D_x^k\close\varepsilon D_y^k$ does not hold.

(c) This is (a) with $L=2$.

For (d) and (e) let $H=\{D_x^k:x\in K,\ k\in\N\}$. It is hyperfinite with $b=2$ for every $\eta$,
since the $k$ coordinate copies of $D_x$ in $D_x^k$ are independent submodules of dimension $2$ whose
sum is $D_x^k$; by (b), $D_x^k\close\varepsilon D_y^k$ does not hold for $x\ne y$.

(d) By \cref{lem:matact}(e), $\hr{D_x}(T_i)$ is at most twice the number of rows of $T_i$, so the
map $x\mapsto(\hr{D_x}(T_i))_{i\in\nset t}$ on the infinite set $K$ has finite range, and there are
$x\ne y$ with $\rk{D_x}(T_i)=\rk{D_y}(T_i)$ for every $i$. By \cref{lem:sums}(b),
$\rk{D_x^k}=\rk{D_x}$ and $\rk{D_y^k}=\rk{D_y}$, and $M=D_x^k$, $N=D_y^k$ satisfy (d).

(e) For $\xi\in K$ the function $p(\xi)=\rk{D_\xi}$ is Sylvester by \cref{lem:matact}(f) and lies in
the compact set $\mathcal B_{\Syl}(\Kr2K)$ (\cref{sec:finite-metrics}). For the infinite set $K$
there are $\xi\ne\zeta$ with $d(p(\xi),p(\zeta))<\delta$, and by \cref{lem:sums}(b) the modules
$M=D_\xi^k$ and $N=D_\zeta^k$ satisfy (e).
\end{proof}

\begin{proof}[Proof of \cref{thm:close}]
Let $K$ be finite, $\dim_KR<\infty$ and $H\subseteq\FM wKR$ hyperfinite. Clause (i) of (a) is
\cref{lem:matact}(f), clause (ii) is \cref{prop:finite-tests}, and clause (iii) is proved in
\cref{sec:finite-metrics}. Let $K$ be infinite. Clause (i) of (b) is
\cref{prop:infinite-fields}(c), and clauses (ii) and (iii) are \cref{prop:infinite-fields}(d) and
(e) with $\varepsilon=1/4$ and $k=1$.
\end{proof}

If $K$ is uncountable, there is no compatible metric on $\Syl{\Kr2K}$. For $x\in K$ let $T_x$ be the
$1\times1$ matrix $[\langle0,-x,0,1\rangle]$. It acts on $D_y$ by $v\mapsto(0,(y-x)v_0)$, so
$\rk{D_x}(T_x)=0$ and $\rk{D_y}(T_x)\ge1/2$ for $y\ne x$. Suppose that $d$ is a compatible metric.
The set $V_x=\{r\in\Syl{\Kr2K}:r(T_x)<1/4\}$ is open and contains $p(x)=\rk{D_x}$, but no $p(y)$
with $y\ne x$; choose $r_x>0$ such that the $d$-ball of radius $r_x$ about $p(x)$ lies in $V_x$.
Since $K$ is uncountable, for some $n\in\N$ the set of $x$ with $r_x>1/(n+1)$ is infinite. As all
$p(x)$ lie in the compact set $\mathcal B_{\Syl}(\Kr2K)$, this set contains $a\ne b$ with
$d(p(a),p(b))<1/(n+1)<r_a$ (\cref{sec:finite-metrics}); then $p(b)\in V_a$, a contradiction.
% Lean: countable_of_separated, testMat, normRank_testMat_self, normRank_testMat_ne, no_compatible_metric (P0032/Folner.lean)

\subsection{Transfer of hyperfiniteness}\label{sec:transfer}

% Transfer of hyperfiniteness
We prove \cref{thm:transfer}. A member $M_i$ of the first sequence contains a large injected
direct sum of blocks from the finite list of \cref{lem:finite-list}. The multiplicities of the blocks
are rescaled by the ratio of the dimensions of $N_i$ and $M_i$ and rounded down, which loses less
than one block of each type in the rescaled multiplicities. The joint images are compared through
\cref{lem:joint-tests}, and the common map of \cref{lem:deleting} sends the rescaled direct sum into
$N_i$, injectively on all copies but a number that is small compared with $\dm{N_i}$. The images of
the remaining single copies are independent blocks of bounded dimension in $N_i$.

\begin{proof}[Proof of \cref{thm:transfer}]
Let $q=\card K$, $\eta>0$ and $h=\eta/3$. By \cref{lem:finite-list}(b) for the set
$\{M_n:n\in\N\}$ and the error $h$ there are $t,L\in\N$ and $A_0,\dots,A_{t-1}\in\FM{w_1}KR$ with
$\dm{A_c}\le L$ such that every $M_i$ admits $s\in\N$, $\tau\colon\nset s\to\nset t$ and an
injective $R$-linear map $j\colon\Bt\tau\to M_i$ with $(1-h)\dm{M_i}\le\dim_K\im j$. Put
$a=\max(1,L)$, let $\tup$ be the set of tuples of subspaces of $A_0,\dots,A_{t-1}$, $c_0=\card\tup$,
so that $\card\tup\le q^{c_0}$, and $\gamma=h/(2a)$. As $\tup$ is finite, the hypothesis gives
$i_0\in\N$ with $\abs{\rk{M_i}(X)-\rk{N_i}(X)}<\gamma$ for all $i\ge i_0$ and all matrices
$X\in\{\pad{J_U},\pad{H_U}:U\in\tup\}$ of \cref{lem:joint-tests}. Put
\[
C=\frac{a(t+1+c_0)}{h},\qquad b'=\max\Bigl(L,\ \cl C,\ \max_{i<i_0}\dm{N_i}\Bigr),
\]
with the empty maximum $0$. We show that $b'$ is a bound as in \cref{def:hyperfinite} for the error
$\eta$ and every $N_i$. If $i<i_0$ or $\dm{N_i}<C$, the family with the single member $N_i$, of
dimension at most $b'$, will do.
% Lean: hyperfinite_by_ranks (B0037/ByRanks.lean), HyperfiniteByRanks (B0037/Statements/Main.lean)

Let $i\ge i_0$, $n=\dm{N_i}\ge C$, $m=\dm{M_i}$ and $\lambda=n/m$, and take $s$, $\tau$ and $j$ for
$M_i$. For $c\in\nset t$ let $m_c=\card{\tau^{-1}(c)}$ and $m'_c=\fl{\lambda m_c}$, and let
$\tau'\colon I'\to\nset t$ be the map $\tau'(c,k)=c$ on $I'=\{(c,k):c\in\nset t,\ k\in\nset{m'_c}\}$.
Grouping indices by their value under $\tau$ and $\tau'$, and by \cref{prop:counting}(a), we have
$\sigma_\tau(U)=\sum_cm_c\dim_KU_c$ and $\sigma_{\tau'}(U)=\sum_cm'_c\dim_KU_c$ for the numbers
$\sigma(U)$ of \cref{prop:counting} formed with $\tau$ and $\tau'$, and
$\dim_K\Bt\tau=\sum_cm_c\dm{A_c}$, $\dim_K\Bt{\tau'}=\sum_cm'_c\dm{A_c}$. Let $U\in\tup$ and
$e_X=\rk X(\pad{J_U})-\rk X(\pad{H_U})$ for $X\in\{M_i,N_i\}$, so that $\dim_K\jim UX=\dm Xe_X$ by
\cref{lem:joint-tests}(c) and $e_{M_i}-e_{N_i}<2\gamma$. Since $\ker j=0$, \cref{prop:counting}(d)
for $F=j$ gives $\sigma_\tau(U)\le\dim_K\jim U{M_i}$, and with $m'_c\le\lambda m_c$ and
$\beta=\cl{2\gamma n}$,
\[
\sigma_{\tau'}(U)\le\lambda\sigma_\tau(U)\le\lambda me_{M_i}=ne_{M_i}<ne_{N_i}+2\gamma n
\le\dim_K\jim U{N_i}+\beta .
\]
By \cref{lem:deleting}(c), applied to $\tau'$ and $Y=N_i$, there are $S\subseteq I'$ and an
$R$-linear map $F\colon\Bt{\tau'}\to N_i$, injective on $B_S$, with $\card{I'}-\card S\le\beta+c_0$.
% Lean: mult, sum_copies, sigmaU_eq_mult, finrank_Bs_eq, finrank_Bs_sigma (B0037/ByRanks.lean)

For $k\in S$ let $P_k=F(B_{\{k\}})$, and index the $P_k$ by $\nset{\card S}$ through a bijection.
The family is independent: if $v=F(x)$ with $x\in B_{\{k\}}$ also lies in the sum of the other
members, then $v=F(y)$ with $y\in B_{S\setminus\{k\}}$, and $x-y\in B_S$ with $F(x-y)=0$ gives
$x=y\in B_{\{k\}}\cap B_{S\setminus\{k\}}=0$. The projection to the coordinate $k$ is injective on
$B_{\{k\}}$, so $\dim_KP_k\le\dm{A_{\tau'(k)}}\le L\le b'$, and $B_S=\sum_{k\in S}B_{\{k\}}$ gives
$F(B_S)\subseteq\sum_kP_k$, so that $\dim_KB_S=\dim_KF(B_S)\le\dim_K\sum_kP_k$.
% Lean: pieces_indep, finrank_supported_single_le, map_supported_le_iSup (B0037/ByRanks.lean)

It remains to show $\dim_KB_S\ge(1-\eta)n$. Since $j$ is injective,
$(1-h)m\le\dim_K\Bt\tau=\sum_cm_c\dm{A_c}$, so $(1-h)n\le\lambda\sum_cm_c\dm{A_c}$, and
$m'_c\ge\lambda m_c-1$ with $\dm{A_c}\le a$ gives $\dim_K\Bt{\tau'}\ge(1-h)n-ta$. By
\cref{lem:deleting}(d), $\card{I'}-\card S\le\beta+c_0<2\gamma n+1+c_0$ and $2\gamma a=h$,
\[
\dim_KB_S\ge\dim_K\Bt{\tau'}-(\beta+c_0)a\ge(1-h)n-ta-hn-(1+c_0)a\ge(1-3h)n=(1-\eta)n,
\]
where the last step uses $a(t+1+c_0)\le hn$, that is $n\ge C$.
\end{proof}

The theorem, applied in both directions, gives the following.

\begin{corollary}\label{cor:common-limit}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Assume the field, algebra, positivity and rank-difference hypotheses of \cref{thm:transfer}.
Then the two ranges are hyperfinite simultaneously.
\item Let $K$ be a finite field, $R$ a $K$-algebra with $\dim_KR<\infty$, $(M_n)$ a sequence in
$\FM{w_1}KR$ and $(N_n)$ a sequence in $\FM{w_2}KR$ with $\dm{M_n}>0$ and $\dm{N_n}>0$ for every $n$,
and $l\colon\Mat R\to\Rl$ a function with $\rk{M_n}(A)\to l(A)$ and $\rk{N_n}(A)\to l(A)$ for every
$A\in\Mat R$. Then $(M_n)$ has hyperfinite range if and only if $(N_n)$ has hyperfinite range.
\end{enumerate}
\end{corollary}
% Lean: cor_hyperfinite_iff_of_tendsto, cor_hyperfinite_iff_of_common_limit (P0032/Limits.lean)

\begin{proof}
(a) \Cref{thm:transfer} applies also with the two sequences exchanged, since
$\rk{N_n}(A)-\rk{M_n}(A)=-(\rk{M_n}(A)-\rk{N_n}(A))\to0$. (b) The differences tend to $l(A)-l(A)=0$,
and (a) applies.
\end{proof}

\section{Stable parameters}\label{sec:testing}

This section proves \cref{thm:testing}. When all modules form a hyperfinite set, every module of
large dimension contains, up to a small loss of dimension, a submodule whose normalised rank
function equals that of one member of a fixed finite list. The estimator returns the limit of the
parameter along the powers of the list member whose ranks fit the given noisy values, and a power
of that member of almost the same dimension as the module is compared with the module by
\cref{prop:finite-tests} and the stability of the parameter.

\begin{proof}[Proof of \cref{thm:testing}]
Let $p$ be a stable parameter and $\varepsilon>0$. By condition~(iii) of \cref{def:stable} there is
$\delta_1>0$ with $\abs{p(M)-p(P)}<\varepsilon/8$ for every $M$ and every submodule $P\le M$ with
$(1-\delta_1)\dm M\le\dim_KP$. \Cref{prop:finite-tests}, applied to the hyperfinite set of all
modules and to $\delta_1$, gives $t\in\N$, $T_0,\dots,T_{t-1}\in\Mat R$ and $\delta_2'>0$; put
$\delta_2=\min(\delta_2',1/2)$. Then
\begin{equation*}\tag{$\ast$}
\abs{p(M)-p(N)}<\varepsilon/4\quad\text{whenever }\dm N>0,\ 1-\delta_2\le\frac{\dm M}{\dm N}\le1+\delta_2
\text{ and }\abs{\rk M(T_i)-\rk N(T_i)}<\delta_2\text{ for all }i,
\end{equation*}
since \cref{prop:finite-tests} gives submodules $P\le M$ and $Q\le N$ with $P\cong Q$,
$(1-\delta_1)\dm M\le\dim_KP$ and $(1-\delta_1)\dm N\le\dim_KQ$, condition~(ii) of
\cref{def:stable} gives $p(P)=p(Q)$, and the triangle inequality applies.
% Lean: stable_testable (B0037/Testing.lean), StableTestable (B0037/Statements/Main.lean)

Tiling. For every real number $\lambda$ with $0<\lambda<1$ there are $s,n_1\in\N$ and
$Q_0,\dots,Q_{s-1}\in\FM wKR$ with $\dm{Q_j}>0$ such that every $M$ with $\dm M\ge n_1$ has a
submodule $C$ with $(1-\lambda)\dm M\le\dim_KC$ and $\rk C=\rk{Q_j}$ for some $j\in\nset s$. Indeed,
\cref{lem:finite-list}(b) for the set of all modules and the error $\lambda/2$ gives $t',L\in\N$ and
$A_0,\dots,A_{t'-1}$ with $\dm{A_c}\le L$ such that every $M$ admits $s'$,
$\tau\colon\nset{s'}\to\nset{t'}$ and an injective $R$-linear map $\jmath\colon\Bt\tau=\prod_{i\in\nset{s'}}A_{\tau(i)}\to M$ with
$(1-\lambda/2)\dm M\le\dim_K\im\jmath$. Put $a=\max(1,L)$, $D=\cl{4(t'+1)a/\lambda}$ and $n_1=D$, and
for $d\colon\nset{t'}\to\{0,\dots,D\}$ let $Q(d)=\prod_cA_c^{d_c}$; by \cref{lem:sums}(b),
$\hr{Q(d)}=\sum_cd_c\hr{A_c}$ and $\dm{Q(d)}=\sum_cd_c\dm{A_c}$. The list consists of the $Q(d)$
with $\dm{Q(d)}>0$. Let $m=\dm M\ge D$ and $\jmath$ as above, so that
$z=\lambda m/(2(t'+1)a)\ge2$, and let $l=\fl z$; then $z/2\le l\le z$. For $c\in\nset{t'}$ let
$m_c=\card{\tau^{-1}(c)}$, and $d_c=0$ if $\dm{A_c}=0$, $d_c=\fl{m_c/l}$ otherwise. Then
$ld_c\le m_c$, and $d_c\le m/l\le D$, since $m_c\le\sum_{c'}m_{c'}\dm{A_{c'}}=\dim_K\Bt\tau\le m$
when $\dm{A_c}>0$. Choose $S\subseteq\nset{s'}$ with exactly $ld_c$ elements in each fibre
$\tau^{-1}(c)$, let $B_S\le\Bt\tau$ be the submodule of vectors supported on $S$
(\cref{lem:deleting}), and let $C=\jmath(B_S)\cong B_S$. The map $x\mapsto(x_i)_{i\in S}$ is an $R$-linear
bijection $B_S\to\prod_{i\in S}A_{\tau(i)}$, so by \cref{lem:sums}(a),(b)
\[
\hr C=\sum_{i\in S}\hr{A_{\tau(i)}}=l\,\hr{Q(d)},\qquad \dim_KC=l\,\dm{Q(d)}.
\]
Writing $m_c=ld_c+y_c$ with $0\le y_c<l$ when $\dm{A_c}>0$, we get
$m_c\dm{A_c}\le ld_c\dm{A_c}+la$ for every $c$, hence $\dim_K\Bt\tau\le\dim_KC+t'la$, and
$t'la\le\lambda m/2$ by $l\le z$. Therefore $\dim_KC\ge(1-\lambda/2)m-\lambda m/2=(1-\lambda)m>0$, so
$\dm{Q(d)}>0$, $Q(d)$ is in the list, and $\rk C=\rk{Q(d)}$. Elek's tiling lemmas are \cite[Lemma~9.1, p.~24]{Elek2016v2}, a counting lemma on nonnegative
integer combinations, and \cite[Lemma~9.2, p.~25]{Elek2016v2}, which states that for a hyperfinite
family indexed by a set in an ultrafilter and every error one module tiles the members indexed by
a subset that also lies in the ultrafilter.
% Lean: supportedEquiv, sum_subtype_fiberwise, rankOn_supported, finrank_supported, sumMod, rankOn_sumMod, dim_sumMod, tiling (B0037/Testing.lean)

Let $w=1+\sum_{i\in\nset t}\cols T_i$ and $\lambda=\min(1/2,\delta_2/(4w))$, and take $s$, $n_1$ and
$Q_0,\dots,Q_{s-1}$ from the tiling step for $\lambda$. By condition~(iv) of \cref{def:stable} there
are $v_j\in\Rl$ with $p(Q_j^k)\to v_j$, and $c_j\in\N$ with $\abs{p(Q_j^k)-v_j}<\varepsilon/4$ for
$k\ge c_j$. Put
\[
n=\max\Bigl(1,\ n_1,\ \max_{j\in\nset s}\cl{(1+\delta_2)\dm{Q_j}/\delta_2},\
\max_{j\in\nset s}(c_j+1)\dm{Q_j}\Bigr),
\]
with empty maxima $0$. For $x\in\Rl^{\nset t}$, if some $j\in\nset s$ has
$\abs{x_i-\rk{Q_j}(T_i)}\le\delta_2/2$ for every $i$, choose one, $j(x)$, and put $F(x)=v_{j(x)}$;
otherwise put $F(x)=0$. We show that $\delta=\delta_2/4$, $t$, the list $T$, $n$ and $F$ satisfy
\cref{def:testable} for $\varepsilon$.

Let $m=\dm M\ge n$ and $\abs{x_i-\rk M(T_i)}\le\delta_2/4$ for every $i$. The tiling step gives
$j_0$ and $C\le M$ with $(1-\lambda)m\le\dim_KC$, so $\dim_KC>0$, and $\rk C=\rk{Q_{j_0}}$. By
\cref{lem:sums}(d), $\abs{\rk M(T_i)-\rk{Q_{j_0}}(T_i)}\le\cols T_i\,(m-\dim_KC)/m\le w\lambda\le
\delta_2/4$. Hence $j=j(x)$ is defined, $F(x)=v_j$, and
$\abs{\rk M(T_i)-\rk{Q_j}(T_i)}\le\delta_2/4+\delta_2/2<\delta_2$ for every $i$. Let $b=\dm{Q_j}$ and
$k=\fl{m/b}$. Then $k\ge c_j+1$ and $kb\le m<kb+b$, and $(1+\delta_2)b\le\delta_2m$ gives
$(1+\delta_2)m<(1+\delta_2)kb+\delta_2m$, that is $m<(1+\delta_2)kb$. Thus
$1-\delta_2\le m/(kb)\le1+\delta_2$, and $\rk{Q_j^k}=\rk{Q_j}$ by \cref{lem:sums}(b). By ($\ast$)
with $N=Q_j^k$ and by $k\ge c_j$,
\[
\abs{F(x)-p(M)}\le\abs{v_j-p(Q_j^k)}+\abs{p(Q_j^k)-p(M)}<\varepsilon/2.\qedhere
\]
\end{proof}

\begin{corollary}\label{cor:parameter-limit}
Let $K$ be a finite field and $R$ a $K$-algebra with $\dim_KR<\infty$ such that $\FM wKR$ is
hyperfinite, and let $p\colon\FM wKR\to\Rl$ be a stable parameter. Let $(M_i)_{i\in\N}$ and
$(M'_i)_{i\in\N}$ be sequences in $\FM wKR$ with $\dm{M_i}\to\infty$ and $\dm{M'_i}\to\infty$, and
let $l\colon\Mat R\to\Rl$ be a function with $\rk{M_i}(A)\to l(A)$ and $\rk{M'_i}(A)\to l(A)$ for
every $A\in\Mat R$. Then there is $x\in\Rl$ with $p(M_i)\to x$ and $p(M'_i)\to x$.
\end{corollary}
% Lean: eventually_close_of_testable, cor_parameter_converges, cor_parameter_limit_eq, cor_parameter_common_limit (P0032/Limits.lean)

\begin{proof}
Let $\varepsilon>0$. \Cref{thm:testing} gives $\delta>0$, $t$, $T_0,\dots,T_{t-1}$, $n\ge1$ and $F$
for the error $\varepsilon/3$; put $G=F((l(T_j))_{j\in\nset t})$. For all large $i$ we have
$\dm{M_i}\ge n$ and $\abs{l(T_j)-\rk{M_i}(T_j)}\le\delta$ for the finitely many $j$, so
$\abs{G-p(M_i)}\le\varepsilon/3$, and the same holds for $(M'_i)$. Hence
$\abs{p(M_i)-p(M_{i'})}<\varepsilon$ for all large $i,i'$, the sequence $(p(M_i))$ converges to some
$x$, and likewise $p(M'_i)\to x'$. For each $\varepsilon>0$ the same argument with estimation error
$\varepsilon/2$ gives a number $G_\varepsilon$ within $\varepsilon/2$ of each sufficiently late term
of both sequences. Passing to the two limits gives $\abs{x-x'}\le\varepsilon$. As $\varepsilon$ is
arbitrary, $x=x'$.
\end{proof}

\section{Regular realisation of limiting ranks and the F{\o}lner counterexample}\label{sec:expander}

This section proves \cref{thm:counterexample}. For twelve square matrices $X_1,\dots,X_{12}$ of
size $n$ the module $V(X)$ of \cref{def:kmod} has dimension $2n$. If the matrices expand every
subspace of at most half the dimension by the factor $3/2$ (\cref{def:expander}), which some choice
achieves over every finite field once $n\ge4$ (\cref{lem:expander}), then independent submodules of
$V(X)$ of dimension at most $n/2$ cover at most five sixths of $V(X)$, and every sequence of such
modules with dimensions tending to infinity has nonhyperfinite range (\cref{prop:small-blocks}).
For a fixed sequence of expanders, the image of $\Kr{12}K$ under the corresponding representations
lies in a countable regular subalgebra $D$ obtained by repeatedly adjoining chosen inner inverses
and closing under the algebra operations; along a subsequence the normalised ranks of the modules
converge on all matrices over $D$, and the limit induces a faithful rank on the quotient of $D$ by
the elements of rank zero (\cref{lem:regular-closure}). \Cref{sec:rankalg} adds a factor with an
exhaustive F{\o}lner sequence, and \cref{sec:nolimit} excludes a hyperfinite approximation by
\cref{thm:transfer} and \cref{prop:small-blocks}.

\subsection{The modules \texorpdfstring{$V(X)$}{V(X)}}\label{sec:expander-modules}

The twelve-arrow Kronecker quiver has two vertices, a source and a sink, and twelve arrows from the
source to the sink. By \cref{def:kronecker} an element $A\in\Kr{12}K$ is determined by the entries
$A_{0,0}$, $A_{j,0}$ ($1\le j\le12$) and $A_{1,1}$, and we write $A=(A_{0,0},(A_{1,0},\dots,A_{12,0}),A_{1,1})$.
We write elements of $K^n\oplus K^n$ as pairs $(u,z)$, with $u$ at the source and $z$ at the sink,
and $\pr_1(u,z)=u$, $\pr_2(u,z)=z$.

\begin{definition}\label{def:kmod}
Let $K$ be a field, $n\in\N$ and $X=(X_1,\dots,X_{12})$ a list of $n\times n$ matrices over $K$.
\begin{enumerate}[label=(\alph*)]
\item $V(X)$ is the representation of the twelve-arrow Kronecker quiver with $K^n$ at both vertices
and the maps $X_1,\dots,X_{12}$ along the arrows, regarded as a module in $\FM uK\RT$ ($u$ the
universe of $K$): the element $(b,A)\in\RT$ acts on $K^n\oplus K^n$ by $\kappa_X(A)$, where
\[
\kappa_X(A)(u,z)=\Bigl(A_{0,0}u,\ \sum_{j=1}^{12}A_{j,0}X_ju+A_{1,1}z\Bigr).
\]
\item For an $\RT$-submodule $W$ of $V(X)$, $U(W)=\pr_1(W)\subseteq K^n$ and
$Z(W)=W\cap\ker\pr_1$. For a $K$-subspace $U$ of $K^n$, $J_X(U)=\sum_{j=1}^{12}X_jU\subseteq K^n$.
\end{enumerate}
\end{definition}
% Lean: Kr, Vn, kronAct, kronAct_apply, kronHom, kmodR, fstK, sndK, inrK, subU, subZ, joinJ (B0037/KronModule.lean)

\begin{lemma}\label{lem:kron-modules}
Let $K$ be a field, $n\in\N$ and $X=(X_1,\dots,X_{12})$ a list of $n\times n$ matrices over $K$.
\begin{enumerate}[label=(\alph*)]
\item $\kappa_X\colon\Kr{12}K\to\End_K(K^n\oplus K^n)$ is a homomorphism of $K$-algebras.
Consequently $V(X)$ is a left $\RT$-module with $(\lambda a)x=\lambda(ax)$ for $\lambda\in K$,
$a\in\RT$, $x\in V(X)$, and $\dm{V(X)}=2n$.
\item For $b,a,c\in K$, $v=(v_1,\dots,v_{12})\in K^{12}$ and $(u,z)\in V(X)$,
\[
(b,(a,v,c))\cdot(u,z)=\Bigl(au,\ \sum_{j=1}^{12}v_jX_ju+cz\Bigr).
\]
\item For every $\RT$-submodule $W$ of $V(X)$,
\[
\dim_KW=\dim_KU(W)+\dim_KZ(W),\qquad \dim_KU(W)\le\dim_KW,\qquad
\dim_KJ_X(U(W))\le\dim_KZ(W).
\]
\end{enumerate}
\end{lemma}
% Lean: kron_mul_00, kron_mul_j0, kron_mul_jj, kron_diag, kronAct_apply, kronHom, kmodR, kmodR_dim, kgen, kgen_succ_succ, kronAct_kgen, fstK_smul, sndK_smul, inrK_injective, eq_zero_of_fst_snd, ext_fst_snd, fstK_inrK, sndK_inrK, finrank_split, finrank_subU_le, finrank_joinJ_le (B0037/KronModule.lean)

\begin{proof}
(a) The map $\kappa_X$ is $K$-linear and sends $\lambda I_{13}$ to multiplication by $\lambda$. By
\cref{lem:kronecker} and $A_{j,j}=A_{1,1}$ we have $(AB)_{0,0}=A_{0,0}B_{0,0}$,
$(AB)_{j,0}=A_{j,0}B_{0,0}+A_{1,1}B_{j,0}$ and $(AB)_{1,1}=A_{1,1}B_{1,1}$, and substituting these
into the definition gives $\kappa_X(A)\kappa_X(B)=\kappa_X(AB)$. The action of $\RT$ is $\kappa_X$
composed with the second projection, a homomorphism of $K$-algebras, and $\lambda\in K$ acts as
$\kappa_X(\lambda I_{13})$. Finally $\dim_K(K^n\oplus K^n)=2n$. (b) is the definition of $\kappa_X$.

(c) The first identity is \cref{lem:matact}(a) for the restriction of $\pr_1$ to $W$, and the
inequality follows. For $x\in W$ with $\pr_1(x)=u$ and $1\le j\le12$, by (b) the element
$(0,(0,e_j,0))$, $e_j$ the $j$-th unit vector of $K^{12}$, sends $x$ to $(0,X_ju)\in W\cap\ker\pr_1$.
Hence the injective map $z\mapsto(0,z)$ sends $J_X(U(W))$ into $Z(W)$.
\end{proof}

\subsection{Expansion}\label{sec:expander-expansion}

\begin{definition}\label{def:expander}
Let $K$ be a field and $n\in\N$. A list $X=(X_1,\dots,X_{12})$ of $n\times n$ matrices over $K$ is an
\emph{expander} if $3\dim_KU\le2\dim_KJ_X(U)$ for every $K$-subspace $U$ of $K^n$ with
$2\dim_KU\le n$.
\end{definition}
% Lean: IsExpander (B0037/KronModule.lean)

\begin{lemma}\label{lem:expander}
Let $K$ be a finite field. For every $n\in\N$ with $n\ge4$ there is an expander
$X=(X_1,\dots,X_{12})$ of $n\times n$ matrices over $K$.
\end{lemma}
% Lean: finite_submodule_fin, fintype_submodule_fin, padTuple, span_padTuple, card_subspaces_le, card_maps_into_le, geom_bound, exponent_bound, exists_expander (B0037/Expander.lean), IsExpander (B0037/KronModule.lean)

\begin{proof}
Let $q=\card K$, $N=12n^2$ and $m=\fl{n/2}$. Two counts are used. A subspace $W$ of $K^n$ with
$\dim_KW\le d$ is the span of the list of length $d$ formed by a basis of $W$ followed by zeros, so
there are at most $q^{nd}$ such subspaces. For subspaces $U,W$ of $K^n$ and a complement $C$ of $U$,
an $n\times n$ matrix $Y$ with $YU\subseteq W$ is determined by its restrictions $U\to W$ and
$C\to K^n$, so there are at most $q^{\dim U\dim W+(n-\dim U)n}$ such matrices.

If a list $X$ is not an expander, there is a subspace $U$ with $s=\dim_KU$, $2s\le n$ and
$2\dim_KJ_X(U)<3s$; then $1\le s\le m$, $W=J_X(U)$ has dimension at most $r=\fl{(3s-1)/2}$, and
$X_jU\subseteq W$ for every $j$. By the two counts the number of lists that are not expanders is at
most $\sum_{s=1}^mq^{e(s)}$ with $e(s)=ns+nr+12(sr+(n-s)n)$. Since $2r\le3s$, $2s\le n$ and $n\ge4$, we
have $2nr\le3ns$, $12sr\le18s^2\le9ns$ and $2s\le\frac12ns$, so $ns+nr+12sr+2s\le12ns$, that is
$e(s)\le N-2s$. Finally, $3\sum_{s=1}^{m}q^{N-2s}+q^{N-2m}\le q^N$ by induction on $m$, since
$4q^{N-2(m+1)}\le q^{N-2m}$; hence $\sum_{s=1}^mq^{N-2s}<q^N$, the number of all lists.
\end{proof}

For every $k\ge2$ and every $\eta>0$, Jezernik and Reineke
\cite[Theorem~3.3, p.~3]{JezernikReineke2026} show that a random $k$-tuple $T_1,\dots,T_k$ of
$n\times n$ matrices over $\mathbb F_q$ satisfies
$\dim(U+\sum_jT_jU)\ge(1+\varepsilon-\eta)\dim U$ for every subspace $U$ with $\dim U\le n/2$, with
probability tending to $1$ as $n\to\infty$, where $\varepsilon$ is the smaller root of
$x^2-(k+1)x+k-1$.

\begin{proposition}\label{prop:small-blocks}
Let $K$ be a field.
\begin{enumerate}[label=(\alph*)]
\item Let $n\in\N$ and let $X$ be an expander of $n\times n$ matrices over $K$. For every $s\in\N$
and every independent family $P_0,\dots,P_{s-1}$ of submodules of $V(X)$ with $2\dim_KP_i\le n$ for
every $i\in\nset s$,
\[
3\sum_{i\in\nset s}\dim_KP_i\le5n.
\]
\item Let $(m_k)_{k\in\N}$ be a sequence of natural numbers with $m_k\to\infty$, and for every $k$
let $X(k)$ be an expander of $m_k\times m_k$ matrices over $K$. Then the set
$\{V(X(k)):k\in\N\}\subseteq\FM uK\RT$ is not hyperfinite.
\end{enumerate}
\end{proposition}
% Lean: five_sixths, finrank_iSup_le_sum, not_hyperfinite (B0037/KronModule.lean), iSupIndep.eq_zero_of_sum (B0037/IsoList.lean)

\begin{proof}
The argument is that of \cite[Proposition~15, pp.~8--9]{Eckert2022}. (a) Write $U_i=U(P_i)$ and
$Z_i=Z(P_i)$. By \cref{lem:kron-modules}(c), $2\dim_KU_i\le n$, and since $X$ is an expander,
$3\dim_KU_i\le2\dim_KJ_X(U_i)\le2\dim_KZ_i$; hence $3\dim_KP_i\le5\dim_KZ_i$. The $K$-linear map
$\prod_iZ_i\to K^n$, $(z_i)_i\mapsto\sum_i\pr_2(z_i)$, is injective: if $\sum_i\pr_2(z_i)=0$, then
$\sum_iz_i=0$ because $\pr_1(z_i)=0$, and independence gives $z_i=0$ for every $i$. So
$\sum_i\dim_KZ_i\le n$ and $3\sum_i\dim_KP_i\le5n$.

(b) Suppose that the set is hyperfinite, and let $b$ be the bound of \cref{def:hyperfinite} for
$\eta=1/12$. Choose $k$ with $n=m_k\ge2b+1$ and independent submodules $P_0,\dots,P_{s-1}$ of
$V(X(k))$ with $\dim_KP_i\le b$ and $\frac{11}{12}\cdot2n\le\dim_K\sum_iP_i\le\sum_i\dim_KP_i$. Since
$2\dim_KP_i\le n$, (a) gives $\frac{11}2n\le5n$, which contradicts $n\ge1$.
\end{proof}

\subsection{A rank algebra with an exhaustive F{\o}lner sequence}\label{sec:rankalg}

% A rank algebra with an exhaustive Folner sequence
We construct the rank algebra $(S,r)$ and the homomorphism $\rho\colon\RT\to S$ of
\cref{thm:counterexample}, and an exhaustive F{\o}lner sequence of $S$. The algebra $S$ is a product
$T\times S_0$. The factor $S_0$ carries the expanding part: it is the quotient of the regular algebra
$D$ by the elements of rank zero for the limiting rank of the modules $V(X(k))$
(\cref{lem:regular-closure}). The factor $T$ is the algebraic closure of $K$ with its natural rank;
its finite-dimensional subalgebras grow fast enough to dominate the dimensions of the F{\o}lner
spaces taken in $S_0$ (\cref{prop:exhaustion}).

For a ring $S$ and $x\in S$ we write $[x]\in\Mat S$ for the $1\times1$ matrix with entry $x$, and for
a matrix $A$ over $S$ with entries $A_{ij}$ we write $[A_{ij}]$ accordingly. A function
$r\colon\Mat S\to\Rl$ is a \emph{rank function} if it is Sylvester and for all $a,b\in\N$, all
$(a+1)\times(b+1)$ matrices $A,A'$ over $S$ and all $i\in\nset{a+1}$, $j\in\nset{b+1}$,
\[
r(A)\ge0,\quad r(0)=0,\quad r(A+A')\le r(A)+r(A'),\quad r(-A)=r(A),\quad
r([A_{ij}])\le r(A)\le\sum_{i'\in\nset{a+1}}\sum_{j'\in\nset{b+1}}r([A_{i'j'}]).
\]
For a rank function $r$ on $\Mat S$ put $p(x)=r([x])$ and $I=\{x\in S:p(x)=0\}$, let
$\pi\colon S\to S/I$ be the quotient map, fix a map $\varphi\colon S/I\to S$ with
$\pi(\varphi(y))=y$ for every $y$, and put $\bar r(A)=r(\matmap\varphi A)$ for $A\in\Mat{(S/I)}$. If
$S$ is a $K$-algebra for a field $K$, then $S/I$, the quotient by the two-sided ideal $I$ of
\cref{lem:quotient}(d), is a $K$-algebra and $\pi$ is a homomorphism of $K$-algebras.

\begin{lemma}\label{lem:quotient}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a field, $R$ a $K$-algebra and $N\in\FM wKR$ with $\dm N>0$. Then $\rk N$ is a
rank function.
\item Let $S$ and $S'$ be rings and $f\colon S\to S'$ a map with $f(0)=0$, $f(1)=1$,
$f(x+y)=f(x)+f(y)$ and $f(xy)=f(x)f(y)$ for all $x,y$. If $r\colon\Mat{S'}\to\Rl$ is Sylvester, or
a rank function, then so is the function $A\mapsto r(\matmap fA)$ on $\Mat S$.
\item Let $S$ be a ring, $(r_i)_{i\in\N}$ a sequence of rank functions on $\Mat S$ and
$r\colon\Mat S\to\Rl$ a function with $r_i(A)\to r(A)$ for every $A\in\Mat S$. Then $r$ is a rank
function.
\end{enumerate}
Let $S$ be a ring and $r$ a rank function on $\Mat S$, with $p$, $I$, $\pi$, $\varphi$ and $\bar r$
as above.
\begin{enumerate}[label=(\alph*),resume]
\item For all $x,y\in S$: $p(x)\ge0$, $p(0)=0$, $p(x+y)\le p(x)+p(y)$, $p(-x)=p(x)$,
$p(xy)\le p(x)$ and $p(xy)\le p(y)$. The set $I$ is a two-sided ideal of $S$; $\pi(x)=\pi(y)$ if
and only if $p(x-y)=0$, $\pi(x)=0$ if and only if $p(x)=0$, and $\pi$ is surjective.
\item Let $a,b\in\N$ and let $A,A'$ be $(a+1)\times(b+1)$ matrices over $S$ with
$\pi(A_{ij})=\pi(A'_{ij})$ for all $i,j$. Then $r(A)=r(A')$. If $A$ is an $(a+1)\times(b+1)$ matrix
over $S/I$ and $\pi(A'_{ij})=A_{ij}$ for all $i,j$, then $\bar r(A)=r(A')$; in particular
$\bar r(\matmap\pi A)=r(A)$ for every $A\in\Mat S$.
\item $\bar r$ is Sylvester, $\bar r(A)\ge0$ for every $A\in\Mat{(S/I)}$, and $\bar r$ is faithful.
\item If for every $x\in S$ there is $y\in S$ with $xyx=x$, then for every $x\in S/I$ there is
$y\in S/I$ with $xyx=x$. If $S$ is countable, then $S/I$ is countable.
\end{enumerate}
\end{lemma}
% Lean: IsRankFn, isRankFn_normRank, IsRankFn.comp, IsRankFn.of_tendsto, of1, rank1, IsRankFn.rank1_nonneg, IsRankFn.rank1_zero, IsRankFn.rank1_add_le, IsRankFn.rank1_neg, IsRankFn.rank1_mul_le_right, IsRankFn.rank1_mul_le_left, IsRankFn.zeroIdeal, IsRankFn.Quo, IsRankFn.liftQ, IsRankFn.mkQr, IsRankFn.mkQ, IsRankFn.mkQr_liftQ, IsRankFn.mkQr_eq_iff, IsRankFn.mkQr_eq_zero, IsRankFn.mkQr_surjective, IsRankFn.rank_congr, IsRankFn.rankQ, IsRankFn.rankQ_eq, IsRankFn.rankQ_mk, IsRankFn.rankQ_isSylvester, IsRankFn.rankQ_nonneg, IsRankFn.rankQ_faithful, IsRankFn.quo_regular, IsRankFn.quo_countable (B0037/RankFn.lean), entryMat (B0037/RankBounds.lean), isSylvester_comp, isSylvester_comp' (B0037/LimitRank.lean)

\begin{proof}
(a) By \cref{lem:matact}(f), $\rk N$ is Sylvester and nonnegative. The action of a matrix on $N$ is
additive in the matrix, so $\hr N(0)=0$, $\hr N(-A)=\hr N(A)$, and the image of $\act{(A+A')}N$ lies in
$\im\act AN+\im\act{A'}N$, which gives $\hr N(A+A')\le\hr N(A)+\hr N(A')$. With $E$ the
$1\times(a+1)$ matrix with entry $1$ in column $i$ and $F$ the $(b+1)\times1$ matrix with entry $1$
in row $j$, zero elsewhere, $[A_{ij}]=EAF$, and the product bounds of \cref{lem:matact}(e) give
$\hr N([A_{ij}])\le\hr N(A)$. In the same way the matrix with the single entry $A_{ij}$ at $(i,j)$
is $E'[A_{ij}]F'$ for the transposes $E'$ of $E$ and $F'$ of $F$, so its value is at most $\hr N([A_{ij}])$, and $A$ is the
sum of these matrices, so subadditivity gives the last inequality. Dividing by $\dm N>0$ proves (a).

(b) The map $f$ is a unital ring homomorphism; applied entrywise it commutes with $\one$, with
block matrices (as $f(0)=0$), with products, with sums and with negation. Hence each condition for
$A\mapsto r(\matmap fA)$ is the same condition for $r$ at the images of the matrices concerned.

(c) The Sylvester functions form a closed subset of $\Rl^{\Mat S}$ (\cref{sec:finite-metrics}), which
contains every $r_i$ and hence $r$. The remaining conditions are weak inequalities or equations
between finitely many values, and pass to pointwise limits.

(d) We have $[x+y]=[x]+[y]$, $[-x]=-[x]$, $[0]=0$ and $[xy]=[x][y]$, so the first four assertions
are conditions of a rank function at $1\times1$ matrices and the last two are the product
inequalities of \cref{def:sylvester}. They show that $I$ is a two-sided ideal; the rest holds by
the definition of $\pi$ and by $\pi\varphi=\mathrm{id}$.

(e) For $X=A$ and $Y=A'$, subadditivity, the last inequality of a rank function and (d) give
$r(X)\le r(Y)+r(X-Y)\le r(Y)+\sum_{i,j}p(X_{ij}-Y_{ij})=r(Y)$, and symmetrically. The second
assertion follows since $\pi(\varphi(A_{ij}))=A_{ij}$, and the third is the case $A'=A$.

(f) By (e), $\bar r(A)=r(A')$ for every entrywise lift $A'$ of $A$. Entrywise application of $\pi$
commutes with $\one$, with block matrices and with products, so the conditions of
\cref{def:sylvester} for $\bar r$ follow from those for $r$ at the lifts $\matmap\varphi A$,
$\matmap\varphi B$, $\matmap\varphi C$ and their block matrices and products. Nonnegativity is that
of $r$. If $\bar r(A)=0$, then $0\le p(\varphi(A_{ij}))\le r(\matmap\varphi A)=0$, so
$A_{ij}=\pi(\varphi(A_{ij}))=0$ by (d).

(g) If $\varphi(x)y\varphi(x)=\varphi(x)$, then $x\pi(y)x=\pi(\varphi(x))=x$. The surjection $\pi$
maps a countable set onto a countable set.
\end{proof}

Elek's proof of \cite[Proposition~1.1, Section~2, p.~7]{Elek2016v2} passes to the quotient of an
ultraproduct of rank algebras by the elements whose rank tends to zero and represents convex
combinations of rank functions by products of rank algebras, and his Lemma~2.1 with its proof
(p.~7) gives a countable-dimensional von Neumann regular subalgebra containing the image of a
homomorphism from a finite-dimensional algebra over a finite field into a rank algebra.

Let $K$ be a finite field in the universe $u$. For $k\in\N$ let $n_k=k+4$, let $X(k)$ be an expander
of $n_k\times n_k$ matrices over $K$ chosen by \cref{lem:expander}, and let $V_k=K^{n_k}\oplus K^{n_k}$,
regarded as a module in $\FM uK{\End_K(V_k)}$ on which endomorphisms act by evaluation. Let
$P=\prod_{k\in\N}\End_K(V_k)$ with the coordinatewise operations, $\kappa\colon\Kr{12}K\to P$,
$\kappa(A)=(\kappa_{X(k)}(A))_{k}$, and let $g\colon P\to P$ be a map with $a_kg(a)_ka_k=a_k$ for
every $a\in P$ and every $k$ (it exists by (a) below). Let $G_0=\kappa(\Kr{12}K)\cup\{1\}$,
\[
G_{j+1}=G_j\cup\{x+y,\ xy:x,y\in G_j\}\cup\{\lambda x:\lambda\in K,\ x\in G_j\}\cup g(G_j),
\]
and $D=\bigcup_{j\in\N}G_j$. For $k\in\N$ let $\ev_k\colon D\to\End_K(V_k)$, $x\mapsto x_k$, and
$\nu_k(A)=\rk{V_k}(\matmap{\ev_k}A)$ for $A\in\Mat D$.

\begin{lemma}\label{lem:regular-closure}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $F$ be a field, $V$ an $F$-vector space and $f\in\End_F(V)$. There is $g\in\End_F(V)$
with $fgf=f$.
\end{enumerate}
Let $K$ be a finite field, with the notation above.
\begin{enumerate}[label=(\alph*),resume]
\item The map $\kappa$ is a homomorphism of $K$-algebras, and $D$ is a countable $K$-subalgebra of
$P$ containing $\kappa(\Kr{12}K)$ such that for every $x\in D$ there is $y\in D$ with $xyx=x$.
\item For every $k$, $\dm{V_k}>0$, and $\nu_k$ is a rank function on $\Mat D$ with
$0\le\nu_k(A)\le\cols A$ for every $A$.
\item There are a rank function $r_\infty$ on $\Mat D$ with $0\le r_\infty(A)\le\cols A$ for every
$A$ and a strictly increasing map $\sigma\colon\N\to\N$ with $\nu_{\sigma(i)}(A)\to r_\infty(A)$ as
$i\to\infty$ for every $A\in\Mat D$.
\end{enumerate}
Fix $r_\infty$ and $\sigma$ as in (d), write $\kappa$ also for the homomorphism $\Kr{12}K\to D$ given by (b), let $S_0=D/I$ be the quotient for the rank function
$r_\infty$, a $K$-algebra whose underlying set lies in $u$, let $\pi_0\colon D\to S_0$ be the
quotient map, $r_0=\bar r_\infty$ and $\rho_0=\pi_0\circ\kappa\colon\Kr{12}K\to S_0$.
\begin{enumerate}[label=(\alph*),resume]
\item $S_0$ is countable, for every $x\in S_0$ there is $y\in S_0$ with $xyx=x$, $r_0$ is
Sylvester, nonnegative and faithful, and $r_0(\matmap{\rho_0}A)=r_\infty(\matmap\kappa A)$ for every
$A\in\Mat{\Kr{12}K}$.
\end{enumerate}
\end{lemma}
% Lean: End.exists_regular (B0037/RankBounds.lean), nk, expMats, expMats_spec, PiE, phi, reg, reg_spec, gen, gen_succ_sub, gen_mono, gen_add, gen_mul, gen_smul, gen_reg, finite_Kr, gen_countable, regClosure, mem_regClosure, countable_regClosure, reg_mem, phi0, endMod, endMod_dim, evk, nu, nu_mem_box, countable_matrix, countable_mat, exists_limit, rinf, subseq, subseq_spec, tendsto_nu (B0037/LimitRank.lean), normRank_nonneg, normRank_le (B0037/Act.lean), box, isCompact_box (B0037/SylTopology.lean), nu_isRankFn, rinf_isRankFn, regClosure_regular, S0, mk0, rank0, rho0, rank0_isSylvester, rank0_nonneg, rank0_faithful, rank0_regular, countable_S0, rank0_rho0 (B0037/QuotRank.lean)

\begin{proof}
(a) Let $s\colon\im f\to V$ be a linear right inverse of $V\to\im f$, $x\mapsto f(x)$, and
$\pi'\colon V\to\im f$ a linear left inverse of the inclusion. Then $g=s\circ\pi'$ satisfies
$f(g(f(x)))=f(s(f(x)))=f(x)$.

(b) Each $\kappa_{X(k)}$ is a homomorphism of $K$-algebras by \cref{lem:kron-modules}(a), and the
operations of $P$ are coordinatewise. Since $G_j\subseteq G_{j+1}$, any two elements of $D$ lie in a
common $G_j$, and their sum and product lie in $G_{j+1}$; $\lambda\cdot1\in G_1$; so $D$ is a
$K$-subalgebra containing $G_0$. For $x\in G_j$ the element $y=g(x)$ lies in $G_{j+1}$ and satisfies
$xyx=x$ in every coordinate. The set $\Kr{12}K$ is finite, so $G_0$ is countable, and by induction
every $G_j$ and hence $D$ is countable.

(c) $\dm{V_k}=2(k+4)$. The map $\ev_k$ preserves $0$, $1$, sums, products and the number of columns,
so $\nu_k$ is a rank function by \cref{lem:quotient}(a),(b), and the bounds are those of
\cref{lem:matact}(f).

(d) Since $D$ is countable, so is $\Mat D$, a countable union of finite powers of $D$. The set of
functions $r$ with $0\le r(A)\le\cols A$ for every $A$ is compact in $\Rl^{\Mat D}$ by Tychonoff's
theorem (\cref{sec:finite-metrics}), and $\Rl^{\Mat D}$ is a countable product of metrisable spaces,
hence metrisable. So the sequence $(\nu_k)_k$, which lies in this set by (c), has a subsequence
converging to a point of it, and convergence in the product topology is convergence at every $A$.
The limit is a rank function by \cref{lem:quotient}(c).

(e) The first four assertions are \cref{lem:quotient}(g),(f) for $D$ and $r_\infty$, with (b). For
$A\in\Mat{\Kr{12}K}$, $\matmap{\rho_0}A=\matmap{\pi_0}{\matmap\kappa A}$, and \cref{lem:quotient}(e)
gives the last identity.
\end{proof}

Let $K$ be a field in the universe $u$ and $T=\aclo K$ its algebraic closure, a $K$-algebra through
the inclusion $\iota_T\colon K\to T$, whose underlying set lies in $u$. We regard $T$ as a module in
$\FM uTT$ and write $\rk T$ for its normalised rank; here, as the exception announced in
\cref{sec:defs}, the dimension is taken over $T$. If $K$ is finite, we fix a surjection $\N\to T$,
$j\mapsto z_j$ (by (b) below), let $T_n$ be the $K$-subalgebra of $T$ generated by $z_0,\dots,z_n$
and $t_n=\dim_KT_n$, and we let $S=T\times S_0$ with the componentwise operations,
\[
r(A)=\tfrac12\rk T(\matmap{\pr_1}A)+\tfrac12r_0(\matmap{\pr_2}A)\quad(A\in\Mat S),\qquad
\rho(b,a)=(\iota_T(b),\rho_0(a))\quad(b\in K,\ a\in\Kr{12}K).
\]

\begin{proposition}\label{prop:product-rank}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item Let $K$ be a field. Then $\dm T=1$, $\rk T$ is a faithful rank function, and for every $x\in T$
there is $y\in T$ with $xyx=x$.
\item Let $K$ be finite. Then $T$ is countable; every $T_n$ is finite-dimensional over $K$;
$T_m\subseteq T_n$ and $t_m\le t_n$ for $m\le n$; $z_i\in T_n$ for $i\le n$; every $x\in T$ lies in
some $T_n$; and $t_n\to\infty$.
\item Let $S'$ be a ring and $r_1,r_2\colon\Mat{S'}\to\Rl$ Sylvester functions. Then
$A\mapsto\frac12r_1(A)+\frac12r_2(A)$ is Sylvester.
\item Let $K$ be finite. Then $\rho$ is a homomorphism of $K$-algebras, and $(S,r)$ is a rank
algebra over $K$.
\end{enumerate}
\end{proposition}
% Lean: Tf, selfMod, rankT, tEnum, tEnum_surj, tField, tSpace, Tf_regular, selfMod_dim, rankT_isRankFn, rankT_faithful, countable_Tf, tSpace_fg, finiteDimensional_tSpace, tField_mono, tSpace_mono, tEnum_mem, exists_mem_tField, finrank_tSpace_mono, tendsto_finrank_tSpace (B0037/ClosureRank.lean), Algebra.IsAlgebraic.cardinalMk_le_max (Mathlib/RingTheory/Algebraic/Cardinality.lean), isSylvester_avg, SS, rankS, rho, rho_apply, rankS_isSylvester, rankS_faithful, SS_regular, prodRankAlg (B0037/ProductRank.lean)

\begin{proof}
(a) A field has dimension $1$ over itself, so $\rk T$ is a rank function by
\cref{lem:quotient}(a). If $\rk T(A)=0$ and $A_{ij}\ne0$, then
$1=\rk T(\one)=\rk T([A_{ij}][A_{ij}^{-1}])\le\rk T([A_{ij}])\le\rk T(A)=0$, a contradiction. For
$x\ne0$ take $y=x^{-1}$, and $y=0$ for $x=0$.

(b) Every element of $T$ is a root of one of the countably many nonzero polynomials over the finite
field $K$, each of which has finitely many roots; so $T$ is countable. A $K$-subalgebra generated by
finitely many algebraic elements is finite-dimensional, and the inclusions and memberships hold by
construction, $x=z_i$ lying in $T_i$. If $t_n<B$ for all $n$, a subset of $T$ with $q^B+1$ elements,
$q=\card K$, which exists since the algebraically closed field $T$ is infinite, lies in some $T_N$,
which has $q^{t_N}\le q^B$ elements; a contradiction.

(c) The conditions of \cref{def:sylvester} are equations and weak inequalities that are preserved
by the average.

(d) $\rho$ is the product of two homomorphisms of $K$-algebras. The projections of $S$ preserve
$0$, $1$, sums and products, so $r$ is Sylvester by (a), \cref{lem:regular-closure}(e) and
\cref{lem:quotient}(b) with (c). If $r(A)=0$, both nonnegative terms vanish, and faithfulness of
$\rk T$ and $r_0$ gives $A=0$ entrywise. Inner inverses are taken componentwise by (a) and
\cref{lem:regular-closure}(e).
\end{proof}

Since $S_0$ is countable and nonempty, we fix a surjection $\N\to S_0$, $j\mapsto y_j$, and put
$s_n=\fl{\sqrt{t_n}}$, $V'_n=\spn_K\{1,y_0,\dots,y_{s_n-1}\}\subseteq S_0$ and $W_n=T_n\times V'_n$.

\begin{proposition}\label{prop:exhaustion}
Let $K$ be a finite field. Then $(W_n)_{n\in\N}$ is an exhaustive F{\o}lner sequence of $S$.
\end{proposition}
% Lean: sEnum, sEnum_surj, sqrtDim, vGens, vSpace, wSpace, sqrtDim_mono, tendsto_sqrtDim, finiteDimensional_vSpace, finrank_vSpace_le, vSpace_mono, one_mem_vSpace, sEnum_mem_vSpace, finrank_wSpace, sup_map_le, le_finrank_sup_map, finrank_sup_map_le, ratio_bound, ratio_bound_at, finiteDimensional_wSpace, wSpace_mono, one_mem_wSpace, exists_mem_wSpace, tendsto_ratio (B0037/ProductRank.lean)

\begin{proof}
By \cref{prop:product-rank}(b), $(t_n)$ and hence $(s_n)$ are nondecreasing and tend to infinity.
So $V'_m\subseteq V'_n$ and $W_m\subseteq W_n$ for $m\le n$, $\dim_KV'_n\le s_n+1$, every $W_n$ is
finite-dimensional with $\dim_KW_n=t_n+\dim_KV'_n$, the unit $(1,1)$ lies in $W_0$, and every
$a\in S$, written $a=(z_i,y_j)$, lies in $W_n$ as soon as $n\ge i$ and $s_n>j$. Let $a=(a_1,a_2)\in S$ and let $n$ be so
large that $a_1\in T_n$ and $s_n\ge1$. Since $T_n$ is a subalgebra,
$W_n+aW_n\subseteq T_n\times(V'_n+a_2V'_n)$. With $t=t_n$, $v=\dim_KV'_n$, $s=s_n$ and
$x=\dim_K(W_n+aW_n)$ we get $t+v\le x\le t+2v$, $v\le s+1\le2s$ and $s^2\le t$, so
\[
1\le\frac x{t+v}\le1+\frac vt\le1+\frac{2s}{s^2}=1+\frac2s,
\]
which tends to $1$ as $n\to\infty$.
\end{proof}

Let $(W_n)$ be an exhaustive F{\o}lner sequence of a $K$-algebra $S$ with $1\ne0$. For a finite set
$F\subseteq S$ and $\varepsilon>0$, every $a\in F$ lies in $W_n$ and satisfies
$\dim_K(W_n+aW_n)<(1+\varepsilon)\dim_KW_n$ for all large $n$, and $W_n$ contains $1\ne0$. So for
every finite set $F\subseteq S$ and every real number $\varepsilon>0$ there is a finite-dimensional
$K$-subspace $W\subseteq S$ with $\dim_KW>0$, $1\in W$ and $F\subseteq W$ such that
$\dim_K(W+aW)\le(1+\varepsilon)\dim_KW$ for every $a\in F$: $S$ has proper algebraic amenability in
the sense of \cite[Definition~3.1, p.~13]{AraLiLledoWu2018}, with the unit in $W$.
% Lean: cor_folner_finset (P0032/Folner.lean)
A ring $S$ with a Sylvester function $r$ has $1\ne0$: otherwise all matrices of a given size over $S$
coincide, and $\blk\one0\one$ is the product $(c\one)d$ of a $2\times1$ matrix $c\one$ and a
$1\times2$ matrix $d$, so that $2=r(\blk\one0\one)\le r(c\one)\le r(\one)=1$. Hence the rank algebra $(S,r)$ and $\rho$ of
\cref{thm:counterexample} can be chosen such that $S$ moreover has this property.
% Lean: nontrivial_of_isSylvester, cor_counterexample_folner (P0032/Folner.lean)

\subsection{Detecting the expanding factor}\label{sec:nolimit}

% Detecting the expanding factor
We prove \cref{thm:counterexample}. The element $e=(0,1)\in\RT=K\times\Kr{12}K$ is a central
idempotent, and the rank $r\circ\rho$ gives $[e]$ the value $1/2$. If the ranks of a sequence $(N_n)$
converged to $r\circ\rho$, the normalised ranks of the submodules $eN_n$, computed from those of
$N_n$ by dividing by $\rk{N_n}([e])$, would converge to the limit of the ranks of the expanding modules
$V(X(\sigma(i)))$; for a hyperfinite sequence this contradicts \cref{thm:transfer} and
\cref{prop:small-blocks}.

\begin{definition}\label{def:central}
Let $K$ be a field and $e=(0,1)\in\RT$. For $N\in\FM wK\RT$ let $C=eN$ be the image of the map
$N\to N$, $x\mapsto ex$, which is $\RT$-linear by \cref{lem:central}(a); we regard the submodule $C$
as a module in $\FM wK\RT$. For a matrix $B$ over $\RT$ with column set $J$ let
$B_e=B\diag_J(e)$, where $\diag_J(e)$ is the diagonal $J\times J$ matrix with diagonal entries $e$.
\end{definition}
% Lean: RR, ee, eLin, eSub, eMod (B0037/NoLimit.lean)

\begin{lemma}\label{lem:central}
Let $K$ be a field, $N\in\FM wK\RT$ and $C=eN$.
\begin{enumerate}[label=(\alph*)]
\item $ex'=x'e$ for every $x'\in\RT$, and $e^2=e$. For every $x\in N$ we have $ex\in C$, and $ex=x$
for every $x\in C$.
\item For finite sets $I$ and $J$ and every matrix $B$ over $\RT$ indexed by $I\times J$,
$\hr C(B)=\hr N(B_e)$.
\item $\hr N([e])=\dm C$ and $\rk N([e])=\dm C/\dm N$.
\item If $\dm N>0$, then for all $a,b\in\N$ and every $(a+1)\times(b+1)$ matrix $B$ over $\RT$,
$\rk C(B)=\rk N(B_e)/\rk N([e])$.
\item Let $(N_n)_{n\in\N}$ be a sequence in $\FM wK\RT$ with hyperfinite range such that
$\dm{N_n}\le3\dm{eN_n}$ for every $n$. Then the sequence $(eN_n)_{n\in\N}$ has hyperfinite range.
\end{enumerate}
Let $K$ be finite, with $r$ and $\rho$ as in \cref{prop:product-rank}, let $a,b\in\N$, $B$ an
$(a+1)\times(b+1)$ matrix over $\RT$ and $B_2=\matmap{\pr_2}B\in\Mat{\Kr{12}K}$.
\begin{enumerate}[label=(\alph*),resume]
\item $r(\matmap\rho{[e]})=1/2$ and $r(\matmap\rho{B_e})=\frac12r_\infty(\matmap\kappa{B_2})$.
\item For every $k$, $\rk{V(X(k))}(B)=\nu_k(\matmap\kappa{B_2})$, and
$\rk{V(X(\sigma(i)))}(B)\to r_\infty(\matmap\kappa{B_2})$ as $i\to\infty$.
\end{enumerate}
\end{lemma}
% Lean: ee_comm, ee_idem, ee_smul_mem, ee_smul_of_mem, rankOn_eSub, rankOn_ee, normRank_ee, normRank_eMod, iSupIndep_comap_subtype, finrank_comap_subtype_le, hyperfinite_eMod, rankS_def, mat_map_mk, rankS_ee, rankS_eB, matAct_kmodR, normRank_kmodR, tendsto_kmodR (B0037/NoLimit.lean)

\begin{proof}
(a) For $x'=(b,a)$ both $ex'$ and $x'e$ equal $(0,a)$, and $e^2=e$; so $e(x'x)=x'(ex)$, and $ex=x$
for $x=ey\in C$.

(b) The action of $\diag_J(e)$ on $N^J$ is $y\mapsto(ey_j)_j$, whose image is $C^J$ by (a). By
\cref{lem:matact}(c), $\act{(B_e)}N=\act BN\circ\act{\diag_J(e)}N$, so $\im\act{(B_e)}N$ is the
image of $C^J$ under $\act BN$, that is the image of $\act BC$ under the inclusion $C^I\subseteq N^I$,
and the dimensions agree.

(c) Apply (b) to $B=\one$, the action of which on $C$ is the identity, and divide by $\dm N$. (d)
follows from (b) and (c), both sides being $0$ when $\dm C=0$ by the convention $x/0=0$.

(e) Let $\eta>0$ and let $b$ be the bound of \cref{def:hyperfinite} for the range of $(N_n)$ and
$\eta/3$. For $N=N_n$ choose independent submodules $P_i$ of $N$ with $\dim_KP_i\le b$ and sum $D'$
with $(1-\eta/3)\dm N\le\dim_KD'$. The submodules $Q_i=P_i\cap C$ of $C$ are independent and satisfy
$\dim_KQ_i\le b$. The surjection $g\colon N\to C$, $x\mapsto ex$, maps $P_i$ into $Q_i$, so
$g(D')\subseteq\sum_iQ_i$, and \cref{lem:matact}(a) for $g$ on $D'$ and on $N$ gives
$\dim D'+\dm C\le\dim g(D')+\dm N$. With $\dm N\le3\dm C$ we obtain
$\dim\sum_iQ_i\ge\dm C-\frac\eta3\dm N\ge(1-\eta)\dm C$.

(f) $\rho(e)=(0,1)$, so the components of $\matmap\rho{[e]}$ are the zero matrix over $T$ and $\one$
over $S_0$, and $r(\matmap\rho{[e]})=\frac12\cdot0+\frac12r_0(\one)=\frac12$. The entries of $B_e$
are $(0,(B_2)_{ij})$, so the components of $\matmap\rho{B_e}$ are $0$ and $\matmap{\rho_0}{B_2}$, and
\cref{lem:regular-closure}(e) gives the second identity.

(g) An element $(b',a')\in\RT$ acts on $V(X(k))$ as $\kappa_{X(k)}(a')=\ev_k(\kappa(a'))$, so the
actions of $B$ on $V(X(k))$ and of $\matmap{\ev_k}{\matmap\kappa{B_2}}$ on $V_k$ coincide; this gives
the identity, and \cref{lem:regular-closure}(d) the limit.
\end{proof}

\begin{proposition}\label{prop:no-limit}
Let $K$ be a finite field, and let $r$ and $\rho$ be as in \cref{prop:product-rank}. Let
$(N_n)_{n\in\N}$ be a sequence in $\FM wK\RT$ with $\dm{N_n}>0$ for every $n$ and hyperfinite range.
Then it is not the case that $\rk{N_n}(A)\to r(\matmap\rho A)$ for every $A\in\Mat\RT$.
\end{proposition}
% Lean: no_hyperfinite_limit, finiteDimensional_Kr (B0037/NoLimit.lean)

\begin{proof}
Suppose that $\rk{N_n}(A)\to r(\matmap\rho A)$ for every $A$. By \cref{lem:central}(f),
$\rk{N_n}([e])\to1/2$, so there is $i_0\in\N$ with $\rk{N_n}([e])>1/3$ for $n\ge i_0$. Put
$N'_n=N_{n+i_0}$. By
\cref{lem:central}(c), $\dm{N'_n}\le3\dm{eN'_n}$ and $\dm{eN'_n}>0$, and since the range of
$(N'_n)$ lies in that of $(N_n)$, \cref{lem:central}(e) shows that $(eN'_n)$ has hyperfinite range.
Let $E_n=V(X(\sigma(n)))$, of dimension $2n_{\sigma(n)}>0$. For a matrix $B$ over $\RT$ put
$l(B)=r_\infty(\matmap\kappa{B_2})$. By \cref{lem:central}(d),(f),
$\rk{eN'_n}(B)=\rk{N'_n}(B_e)/\rk{N'_n}([e])\to l(B)$, and by \cref{lem:central}(g),
$\rk{E_n}(B)\to l(B)$; so $\rk{eN'_n}(B)-\rk{E_n}(B)\to0$ for every $B\in\Mat\RT$.

The algebra $\RT$ is finite-dimensional over $K$, since $\Kr{12}K$ consists of $13\times13$
matrices. By \cref{thm:transfer}, applied to $(eN'_n)$ and $(E_n)$, the sequence $(E_n)$ has
hyperfinite range. Since $\sigma$ is strictly increasing, $n_{\sigma(n)}=\sigma(n)+4\to\infty$. The
matrices $X(\sigma(n))$ are expanders by their choice before \cref{lem:regular-closure}.
\Cref{prop:small-blocks}(b), applied to $m_n=n_{\sigma(n)}$, therefore contradicts hyperfiniteness
of the range of $(E_n)$.
\end{proof}

\begin{corollary}\label{cor:exp-limit}
Let $K$ be a finite field in the universe $u$, and for $A\in\Mat\RT$ let
$l(A)=r_\infty(\matmap\kappa{A_2})$, where $A_2=\matmap{\pr_2}A\in\Mat{\Kr{12}K}$. There is a
sequence $(E_n)$ in $\FM uK\RT$ with $\dm{E_n}>0$ for every $n$ and $\rk{E_n}(A)\to l(A)$ for every
$A\in\Mat\RT$, and for every universe $w$ there is no sequence $(N_n)$ in $\FM wK\RT$ with
$\dm{N_n}>0$ for every $n$, hyperfinite range and $\rk{N_n}(A)\to l(A)$ for every $A\in\Mat\RT$.
\end{corollary}
% Lean: expLimit, cor_exp_limit (P0032/Limits.lean)

\begin{proof}
Let $E_n=V(X(\sigma(n)))$; then $\dm{E_n}=2n_{\sigma(n)}>0$ by \cref{lem:kron-modules}(a), and $\rk{E_n}(A)\to l(A)$ by \cref{lem:central}(g). If
$(N_n)$ had the stated properties, $(E_n)$ would have hyperfinite range by
\cref{cor:common-limit}(b), which contradicts \cref{prop:small-blocks}(b) as in the proof of
\cref{prop:no-limit}.
\end{proof}

The limit $l$ of \cref{cor:exp-limit} is the rank of the expanding factor alone, whereas
\cref{thm:counterexample} concerns the rank $r\circ\rho$, the average of the ranks of the two
factors.

\begin{corollary}\label{cor:approx}
Let $K$ be a finite field in the universe $u$, and let $r$ and $\rho$ be as in
\cref{prop:product-rank}. There is a sequence $(N_i)_{i\in\N}$ in $\FM uK\RT$ with $\dm{N_i}>0$ for
every $i$ and $\rk{N_i}(A)\to r(\matmap\rho A)$ for every $A\in\Mat\RT$.
\end{corollary}
% Lean: rank_fromBlocks_zero, rank_normal, rank_map_square, rank_map_eq, rankOn_self, prodMod, prodMod_dim, prodEquivSub, rankOn_prod, oneMod, oneMod_dim, rankOn_oneMod, rankT_eq, baseMod, seqMod, baseMod_dim_pos, seqMod_dim, normRank_seqMod, exists_tendsto_rankS (P0032/Closure.lean)

\begin{proof}
Let $F\in\FM uK\RT$ be the space $K$ on which $(b,a)\in\RT$ acts as multiplication by $b$, so
$\dm F=1$, and for a matrix $A$ over $\RT$ let $A_1=\matmap{\pr_1}A$ and $A_2=\matmap{\pr_2}A$. The
action of $A$ on $F$ is that of $A_1$ on $K$, so $\hr F(A)=\operatorname{rank}A_1$, the rank of
$A_1$ over $K$. Let $E_i=V(X(\sigma(i)))$, $d_i=\dm{E_i}>0$, and $N_i=E_i\times F^{d_i}$, of dimension
$2d_i$. The action of $A$ on $N_i$ is the product of its actions on $E_i$ and on $F^{d_i}$, so by
\cref{lem:sums}(b)
\[
\rk{N_i}(A)=\tfrac12\rk{E_i}(A)+\tfrac12\operatorname{rank}A_1\to
\tfrac12r_\infty(\matmap\kappa{A_2})+\tfrac12\operatorname{rank}A_1
\]
by \cref{lem:central}(g). The rank of a matrix does not change under an injective homomorphism of
fields: invertible matrices $P,Q$ over $K$ with $PA_1Q$ equal to the block matrix with blocks $I_s$
and zeros, $s=\operatorname{rank}A_1$, keep this property over $T$. As $\dm T=1$ over $T$, this
gives $\rk T(\matmap{\iota_T}{A_1})=\operatorname{rank}A_1$, and by \cref{lem:regular-closure}(e)
$r_0(\matmap{\rho_0}{A_2})=r_\infty(\matmap\kappa{A_2})$. So the limit is $r(\matmap\rho A)$.
\end{proof}

\begin{proof}[Proof of \cref{thm:counterexample}]
By \cref{prop:product-rank}(d), $(S,r)$ is a rank algebra over $K$ whose underlying set lies in $u$,
and $\rho\colon\RT\to S$ is a homomorphism of $K$-algebras. By \cref{prop:exhaustion},
$(W_n)_{n\in\N}$ is an exhaustive F{\o}lner sequence of $S$, and \cref{prop:no-limit} gives the
last assertion.
\end{proof}

\section{Further questions}\label{sec:open}

Elek writes that string algebras are of amenable representation type and the wild Kronecker
algebras are not, and that these results ``suggest a relation between the tame/wild and the
amenable/non-amenable dichotomies'' \cite[p.~5]{Elek2016v2}; Conjecture~1 of the journal edition
\cite{Elek2017} concerns tame and amenable representation types over countable algebraically closed
fields. Eckert proves that for every field $k$ and every acyclic quiver $Q$ of extended Dynkin type
the path algebra $kQ$ is of amenable representation type \cite[Main Theorem, p.~1]{Eckert2019}, and
that for a finite field $k$ and a wild acyclic quiver $Q$ the path algebra $kQ$ is not of amenable
representation type \cite[Theorem~17, p.~13]{Eckert2019}.

Let $K$ be a finite field and $R$ a $K$-algebra with $\dim_KR<\infty$. Is the set of all modules
in $\FM{w}{K}{R}$ hyperfinite if and only if the $\aclo K$-algebra $\aclo K\otimes_KR$ has finite
or tame representation type?

\section*{Disclosure on AI Use}

AI systems were used in this work under the author's direction. The proofs were found and
formalised in Lean~4 with large language models, and the Lean kernel checked every formalised
statement. The text was drafted with Claude (Anthropic) from the formal proofs, and the literature
search and the reference list were prepared with its assistance. The author assumes responsibility
for all content.

\printbibliography

\appendix
\crefalias{section}{appendix}

\section{Correspondence with the Lean development}\label{app:lean}

Each row lists the declarations corresponding to the numbered result, including definitions and
auxiliary declarations where the printed statement combines several facts, and the files that
contain them. A path such as \texttt{B0037/Statements/Main.lean} denotes the file
\path{batches/B0037/B0037/Statements/Main.lean} of \cite{clarelab2026math} at commit
\href{https://github.com/clareLab/math/tree/\rev}{\texttt{\StrLeft{\rev}{8}}}, the commit of the tag
\texttt{B0037}; the names in the files \texttt{B0037/Statements/Main.lean} and
\texttt{B0037/Statements/Counterexample.lean} are relative to the namespace
\texttt{B0037.Statements}, and the names in the other files of the batch are relative to the
namespace \texttt{B0037}. A path such as \texttt{P0032/Theorems.lean} denotes the file
\path{papers/P0032/lean/P0032/Theorems.lean} of \cite{li2026math}, and the names in it are relative
to the namespace \texttt{P0032}. A path such as \path{Mathlib/RingTheory/Algebraic/Cardinality.lean}
denotes that file of Mathlib at the commit \texttt{fc4f59e5} recorded in
\path{papers/P0032/lean/lake-manifest.json}, and the names in it are full names. The Lake project \texttt{papers/P0032/lean} requires Mathlib and
batch \texttt{B0037}.

In the declarations, fields, algebras and the underlying sets of modules are taken from universes
of sets indexed by letters $u$, $v$, $w$, $w_1$, $w_2$; distinct letters denote independent
universes, a statement made for letters $u,v,w$ holds for every choice of universes for them, and
unless another universe is named a field $K$ lies in $u$, an algebra $R$ in $v$ and the underlying
set of a module in $w$, so that $\FM wKR$ is the class of modules whose underlying set lies in $w$.
For a ring $S$, a matrix in $\Mat S$ of size $(k+1)\times(l+1)$, with rows indexed by $\nset{k+1}$ and columns
indexed by $\nset{l+1}$, is stored as the triple $(k,l,A)$, so that every matrix in $\Mat S$ has
at least one row and at least one column. The matrix $\blk ACB$ of \cref{def:block} is the block
matrix reindexed along the order-preserving bijections $\nset k\sqcup\nset{k'}\to\nset{k+k'}$ and
$\nset l\sqcup\nset{l'}\to\nset{l+l'}$.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{thm:close}] \path{EpsCloseFiniteFields}, \path{eps_close_finite_fields}, \path{R0082}, \path{thm_close}, in \path{B0037/Statements/Main.lean}, \path{B0037/Main.lean}, \path{B0037/Verify.lean}, \path{P0032/Theorems.lean}
\item[\cref{thm:commonmap}] \path{CommonMapKernel}, \path{common_map_kernel}, \path{R0083}, \path{thm_kernel}, in \path{B0037/Statements/Main.lean}, \path{B0037/Main.lean}, \path{B0037/Verify.lean}, \path{P0032/Theorems.lean}
\item[\cref{thm:transfer}] \path{HyperfiniteByRanks}, \path{hyperfinite_by_ranks}, \path{R0084}, \path{thm_transfer}, in \path{B0037/Statements/Main.lean}, \path{B0037/ByRanks.lean}, \path{B0037/Verify.lean}, \path{P0032/Theorems.lean}
\item[\cref{thm:testing}] \path{StableTestable}, \path{stable_testable}, \path{R0085}, \path{thm_testable}, in \path{B0037/Statements/Main.lean}, \path{B0037/Testing.lean}, \path{B0037/Verify.lean}, \path{P0032/Theorems.lean}
\item[\cref{thm:counterexample}] \path{RankAlgebra}, \path{ExhaustiveFolner}, \path{AmenableRankAlgebraCounterexample}, \path{amenable_rank_algebra_counterexample}, \path{R0086}, \path{thm_counterexample}, in \path{B0037/Statements/Counterexample.lean}, \path{B0037/NoLimit.lean}, \path{B0037/Verify.lean}, \path{P0032/Theorems.lean}
\item[\cref{def:finmod}] \path{FinMod}, \path{FinMod.dim}, \path{FinMod.pow}, \path{FinMod.ofSubmodule}, \path{finiteDimensional_submodule_restrictScalars}, in \path{B0037/Statements/Main.lean}, \path{B0037/Act.lean}
\item[\cref{def:mat}] \path{Mat}, \path{Mat.map}, \path{blockMat}, in \path{B0037/Statements/Main.lean}
\item[\cref{def:normrank}] \path{matAct}, \path{normRank}, \path{matAct_apply}, \path{rankOn}, \path{normRank_eq}, \path{toMat}, in \path{B0037/Statements/Main.lean}, \path{B0037/Act.lean}
\item[\cref{def:sylvester}] \path{IsSylvester}, \path{Syl}, in \path{B0037/Statements/Main.lean}
\item[\cref{def:close}] \path{EpsClose}, \path{Hyperfinite}, in \path{B0037/Statements/Main.lean}
\item[\cref{def:jointimage}] \path{jointImage}, in \path{B0037/Statements/Main.lean}
\item[\cref{def:stable}] \path{IsStableParameter}, \path{IsTestable}, in \path{B0037/Statements/Main.lean}
\item[\cref{def:kronecker}] \path{kroneckerSet}, \path{kronecker}, in \path{B0037/Statements/Main.lean}
\item[\cref{lem:kronecker}] \path{kroneckerSet_add_mem}, \path{kroneckerSet_mul_mem}, \path{kroneckerSet_algebraMap_mem}, \path{kronecker}, \path{kron_mul_00}, \path{kron_mul_j0}, \path{kron_mul_jj}, in \path{B0037/Statements/Main.lean}, \path{B0037/KronModule.lean}
\item[\cref{def:rankalg}] \path{RankAlgebra}, \path{ExhaustiveFolner}, in \path{B0037/Statements/Counterexample.lean}
\item[\cref{lem:matact}] \path{finrank_map_add_finrank_inf_ker}, \path{finrank_range_equiv_comp_comp}, \path{finrank_map_ker}, \path{matAct_apply}, \path{rankOn}, \path{matAct_mul}, \path{matAct_one}, \path{matAct_zero}, \path{rankOn_fromRows}, \path{rankOn_one}, \path{rankOn_le_cols}, \path{rankOn_le_rows}, \path{rankOn_mul_le_left}, \path{rankOn_mul_le_right}, \path{rankOn_fromBlocks_zero}, \path{rankOn_fromBlocks_lower}, \path{toMat}, \path{rankOn_toMat}, \path{normRank_mk}, \path{normRank_eq}, \path{normRank_toMat}, \path{normRank_blockMat}, \path{normRank_nonneg}, \path{normRank_le}, \path{normRank_isSylvester}, in \path{B0037/Act.lean}
\item[\cref{lem:sums}] \path{rankOn_congr}, \path{piSubmoduleEquiv}, \path{finrank_pi_submodule}, \path{range_piMap}, \path{swapEquiv}, \path{rankOn_pi}, \path{rankOn_pow}, \path{normRank_pow}, \path{inclPi}, \path{inclPi_injective}, \path{matAct_inclPi}, \path{rankOn_submodule_le}, \path{rankOn_le_submodule}, \path{normRank_submodule_sub}, in \path{B0037/RankBounds.lean}
\item[\cref{lem:hom-equations}] \path{code}, \path{homMat}, \path{coordRow}, \path{evalBasis}, \path{evalBasis_apply}, \path{evalAt}, \path{evalAt_apply}, \path{matAct_homMat_apply}, \path{evalBasis_injective}, \path{hom_apply_eq_sum}, \path{evalBasis_mem_ker}, \path{exists_hom_of_mem_ker}, \path{range_evalBasis}, \path{finrank_hom_add_rankOn}, \path{matAct_coordRow_evalBasis}, \path{constOne}, \path{finrank_range_evalAt}, in \path{B0037/HomKer.lean}
\item[\cref{cor:hom-param}] \path{homParam}, \path{homProbe}, \path{homParam_eq}, \path{cor_hom_testable}, \path{homParam_zero}, \path{cor_hom_stable}, in \path{P0032/Limits.lean}
\item[\cref{def:jointtests}] \path{finite_carrier}, \path{Piece}, \path{finite_piece_fiber}, \path{BigMod}, \path{bigElt}, \path{homTest}, \path{jointTest}, in \path{B0037/JointImage.lean}
\item[\cref{lem:joint-tests}] \path{jointImage_eq_range}, \path{finrank_jointImage}, \path{finrank_jointImage_real}, in \path{B0037/JointImage.lean}
\item[\cref{lem:finite-list}] \path{map_smul_of_basis}, \path{iso_of_code_eq}, \path{iso_of_tagged_code_eq}, \path{FinMod.zero}, \path{FinMod.zero_dim}, \path{finrank_mono_restrictScalars}, \path{iSupIndep.eq_zero_of_sum}, \path{tagCode}, \path{iso_of_tagCode_eq}, \path{exists_iso_list}, \path{Hyperfinite.exists_list}, \path{Bs}, in \path{B0037/IsoDetect.lean}, \path{B0037/IsoList.lean}, \path{B0037/CommonMap.lean}
\item[\cref{prop:counting}] \path{Bs}, \path{Theta}, \path{sigmaU}, \path{piU}, \path{sumHom}, \path{sumHom_apply}, \path{evx}, \path{evx_apply}, \path{spanOf}, \path{mem_spanOf}, \path{sigmaU_sigma}, \path{finrank_piU}, \path{range_evx}, \path{finrank_ker_restrictScalars}, \path{lower_bound}, \path{finite_hom}, \path{finite_submodule}, \path{card_ker_evx}, \path{mem_piU_of_spanOf_eq}, \path{card_fiber_le}, \path{exists_small_kernel}, \path{finrank_pi_submodule}, \path{finrank_map_add_finrank_inf_ker}, in \path{B0037/CommonMap.lean}, \path{B0037/RankBounds.lean}, \path{B0037/Act.lean}
\item[\cref{cor:deficiency}] \path{deficiency}, \path{deficiency_bot}, \path{cor_deficiency}, \path{imageSum}, \path{cor_deficiency_subspaces}, \path{piU}, \path{finrank_piU}, \path{sigmaU_sigma}, in \path{P0032/Kernel.lean}, \path{B0037/CommonMap.lean}
\item[\cref{lem:deleting}] \path{supported}, \path{mem_supported}, \path{supported_mono}, \path{drop_copies}, \path{packing}, \path{finrank_Bs_le}, in \path{B0037/CommonMap.lean}, \path{B0037/FiniteTest.lean}
\item[\cref{lem:exact-detection}] \path{iso_of_rank_eq}, \path{finite_hom_of_fd}, \path{finiteDimensional_quot}, \path{finrank_quot_le}, \path{finrank_lt_of_lt}, \path{finrank_submodule_le}, \path{homQuotEquiv}, \path{card_le_ker_eq}, \path{card_le_ker_split}, in \path{B0037/IsoDetect.lean}
\item[\cref{prop:finite-tests}] \path{finite_test}, \path{epsClose_of_one_le}, \path{packing_dim_bounds}, \path{epsClose_of_iso}, \path{finrank_top_restrictScalars}, \path{jointImage_close}, \path{epsClose_of_dim_lt}, in \path{B0037/FiniteTest.lean}
\item[\cref{prop:infinite-fields}] \path{kron2Mat}, \path{kron_entries}, \path{kron2Hom}, \path{kron2End}, \path{kmod2}, \path{kmod2_smul}, \path{kmod2_dim}, \path{kel}, \path{kel_smul}, \path{iSupIndep_single}, \path{hyperfinite_of_bounded}, \path{eq_of_kmod2_iso}, \path{hyperfinite_dim2}, \path{finite_test_fails}, \path{metric_fails}, \path{pow_dim}, \path{kel_pow_smul}, \path{finrank_le_of_iso}, \path{sinkSub}, \path{sink_smul_eq}, \path{sinkEquiv}, \path{le_finrank_sinkSub}, \path{pow_close_half}, \path{pow_not_close_lt}, \path{hyperfinite_pows}, \path{exists_ne_normRank_eq}, \path{cor_infinite_pow_lt}, in \path{B0037/InfiniteField.lean}, \path{P0032/Witnesses.lean}
\item[\cref{cor:common-limit}] \path{cor_hyperfinite_iff_of_tendsto}, \path{cor_hyperfinite_iff_of_common_limit}, in \path{P0032/Limits.lean}
\item[\cref{cor:parameter-limit}] \path{eventually_close_of_testable}, \path{cor_parameter_converges}, \path{cor_parameter_limit_eq}, \path{cor_parameter_common_limit}, in \path{P0032/Limits.lean}
\item[\cref{def:kmod}] \path{Kr}, \path{Vn}, \path{kronAct}, \path{kronAct_apply}, \path{kronHom}, \path{kmodR}, \path{fstK}, \path{sndK}, \path{inrK}, \path{subU}, \path{subZ}, \path{joinJ}, in \path{B0037/KronModule.lean}
\item[\cref{lem:kron-modules}] \path{kron_mul_00}, \path{kron_mul_j0}, \path{kron_mul_jj}, \path{kron_diag}, \path{kronAct_apply}, \path{kronHom}, \path{kmodR}, \path{kmodR_dim}, \path{kgen}, \path{kgen_succ_succ}, \path{kronAct_kgen}, \path{fstK_smul}, \path{sndK_smul}, \path{inrK_injective}, \path{eq_zero_of_fst_snd}, \path{ext_fst_snd}, \path{fstK_inrK}, \path{sndK_inrK}, \path{finrank_split}, \path{finrank_subU_le}, \path{finrank_joinJ_le}, in \path{B0037/KronModule.lean}
\item[\cref{def:expander}] \path{IsExpander}, in \path{B0037/KronModule.lean}
\item[\cref{lem:expander}] \path{finite_submodule_fin}, \path{fintype_submodule_fin}, \path{padTuple}, \path{span_padTuple}, \path{card_subspaces_le}, \path{card_maps_into_le}, \path{geom_bound}, \path{exponent_bound}, \path{exists_expander}, \path{IsExpander}, in \path{B0037/Expander.lean}, \path{B0037/KronModule.lean}
\item[\cref{prop:small-blocks}] \path{five_sixths}, \path{finrank_iSup_le_sum}, \path{not_hyperfinite}, \path{iSupIndep.eq_zero_of_sum}, in \path{B0037/KronModule.lean}, \path{B0037/IsoList.lean}
\item[\cref{lem:quotient}] \path{IsRankFn}, \path{isRankFn_normRank}, \path{IsRankFn.comp}, \path{IsRankFn.of_tendsto}, \path{of1}, \path{rank1}, \path{IsRankFn.rank1_nonneg}, \path{IsRankFn.rank1_zero}, \path{IsRankFn.rank1_add_le}, \path{IsRankFn.rank1_neg}, \path{IsRankFn.rank1_mul_le_right}, \path{IsRankFn.rank1_mul_le_left}, \path{IsRankFn.zeroIdeal}, \path{IsRankFn.Quo}, \path{IsRankFn.liftQ}, \path{IsRankFn.mkQr}, \path{IsRankFn.mkQ}, \path{IsRankFn.mkQr_liftQ}, \path{IsRankFn.mkQr_eq_iff}, \path{IsRankFn.mkQr_eq_zero}, \path{IsRankFn.mkQr_surjective}, \path{IsRankFn.rank_congr}, \path{IsRankFn.rankQ}, \path{IsRankFn.rankQ_eq}, \path{IsRankFn.rankQ_mk}, \path{IsRankFn.rankQ_isSylvester}, \path{IsRankFn.rankQ_nonneg}, \path{IsRankFn.rankQ_faithful}, \path{IsRankFn.quo_regular}, \path{IsRankFn.quo_countable}, \path{entryMat}, \path{isSylvester_comp}, \path{isSylvester_comp'}, in \path{B0037/RankFn.lean}, \path{B0037/RankBounds.lean}, \path{B0037/LimitRank.lean}
\item[\cref{lem:regular-closure}] \path{End.exists_regular}, \path{nk}, \path{expMats}, \path{expMats_spec}, \path{PiE}, \path{phi}, \path{reg}, \path{reg_spec}, \path{gen}, \path{gen_succ_sub}, \path{gen_mono}, \path{gen_add}, \path{gen_mul}, \path{gen_smul}, \path{gen_reg}, \path{finite_Kr}, \path{gen_countable}, \path{regClosure}, \path{mem_regClosure}, \path{countable_regClosure}, \path{reg_mem}, \path{phi0}, \path{endMod}, \path{endMod_dim}, \path{evk}, \path{nu}, \path{nu_mem_box}, \path{countable_matrix}, \path{countable_mat}, \path{exists_limit}, \path{rinf}, \path{subseq}, \path{subseq_spec}, \path{tendsto_nu}, \path{normRank_nonneg}, \path{normRank_le}, \path{box}, \path{isCompact_box}, \path{nu_isRankFn}, \path{rinf_isRankFn}, \path{regClosure_regular}, \path{S0}, \path{mk0}, \path{rank0}, \path{rho0}, \path{rank0_isSylvester}, \path{rank0_nonneg}, \path{rank0_faithful}, \path{rank0_regular}, \path{countable_S0}, \path{rank0_rho0}, in \path{B0037/RankBounds.lean}, \path{B0037/LimitRank.lean}, \path{B0037/Act.lean}, \path{B0037/SylTopology.lean}, \path{B0037/QuotRank.lean}
\item[\cref{prop:product-rank}] \path{Tf}, \path{selfMod}, \path{rankT}, \path{tEnum}, \path{tEnum_surj}, \path{tField}, \path{tSpace}, \path{Tf_regular}, \path{selfMod_dim}, \path{rankT_isRankFn}, \path{rankT_faithful}, \path{countable_Tf}, \path{tSpace_fg}, \path{finiteDimensional_tSpace}, \path{tField_mono}, \path{tSpace_mono}, \path{tEnum_mem}, \path{exists_mem_tField}, \path{finrank_tSpace_mono}, \path{tendsto_finrank_tSpace}, \path{Algebra.IsAlgebraic.cardinalMk_le_max}, \path{isSylvester_avg}, \path{SS}, \path{rankS}, \path{rho}, \path{rho_apply}, \path{rankS_isSylvester}, \path{rankS_faithful}, \path{SS_regular}, \path{prodRankAlg}, in \path{B0037/ClosureRank.lean}, \path{Mathlib/RingTheory/Algebraic/Cardinality.lean}, \path{B0037/ProductRank.lean}
\item[\cref{prop:exhaustion}] \path{sEnum}, \path{sEnum_surj}, \path{sqrtDim}, \path{vGens}, \path{vSpace}, \path{wSpace}, \path{sqrtDim_mono}, \path{tendsto_sqrtDim}, \path{finiteDimensional_vSpace}, \path{finrank_vSpace_le}, \path{vSpace_mono}, \path{one_mem_vSpace}, \path{sEnum_mem_vSpace}, \path{finrank_wSpace}, \path{sup_map_le}, \path{le_finrank_sup_map}, \path{finrank_sup_map_le}, \path{ratio_bound}, \path{ratio_bound_at}, \path{finiteDimensional_wSpace}, \path{wSpace_mono}, \path{one_mem_wSpace}, \path{exists_mem_wSpace}, \path{tendsto_ratio}, in \path{B0037/ProductRank.lean}
\item[\cref{def:central}] \path{RR}, \path{ee}, \path{eLin}, \path{eSub}, \path{eMod}, in \path{B0037/NoLimit.lean}
\item[\cref{lem:central}] \path{ee_comm}, \path{ee_idem}, \path{ee_smul_mem}, \path{ee_smul_of_mem}, \path{rankOn_eSub}, \path{rankOn_ee}, \path{normRank_ee}, \path{normRank_eMod}, \path{iSupIndep_comap_subtype}, \path{finrank_comap_subtype_le}, \path{hyperfinite_eMod}, \path{rankS_def}, \path{mat_map_mk}, \path{rankS_ee}, \path{rankS_eB}, \path{matAct_kmodR}, \path{normRank_kmodR}, \path{tendsto_kmodR}, in \path{B0037/NoLimit.lean}
\item[\cref{prop:no-limit}] \path{no_hyperfinite_limit}, \path{finiteDimensional_Kr}, in \path{B0037/NoLimit.lean}
\item[\cref{cor:exp-limit}] \path{expLimit}, \path{cor_exp_limit}, in \path{P0032/Limits.lean}
\item[\cref{cor:approx}] \path{rank_fromBlocks_zero}, \path{rank_normal}, \path{rank_map_square}, \path{rank_map_eq}, \path{rankOn_self}, \path{prodMod}, \path{prodMod_dim}, \path{prodEquivSub}, \path{rankOn_prod}, \path{oneMod}, \path{oneMod_dim}, \path{rankOn_oneMod}, \path{rankT_eq}, \path{baseMod}, \path{seqMod}, \path{baseMod_dim_pos}, \path{seqMod_dim}, \path{normRank_seqMod}, \path{exists_tendsto_rankS}, in \path{P0032/Closure.lean}
\end{itemize}
\end{small}

The following rows list in the same way the declarations of results stated in the text of the named
section outside the numbered statements.

\begin{small}\raggedright
\begin{itemize}[leftmargin=8.5em,labelwidth=8em,labelsep=0.5em,align=left,itemsep=0.1em]
\item[\cref{sec:intro-main}] \path{epsClose_of_one_le}, \path{common_map_kernel_general}, \path{finrank_ker_comp_equiv}, \path{kernel_zero_of_le}, in \path{B0037/FiniteTest.lean}, \path{P0032/Kernel.lean}
\item[\cref{sec:finite-metrics}] \path{box}, \path{sylBox}, \path{isCompact_box}, \path{isClosed_sylSet}, \path{isCompact_sylBox}, \path{normRank_mem_box}, \path{uniform_close_on_compact}, \path{exists_close_pair}, \path{metric_form}, \path{cor_exists_metric}, \path{cor_countable_metric}, in \path{B0037/SylTopology.lean}, \path{P0032/Folner.lean}
\item[\cref{sec:finite-infinite}] \path{countable_of_separated}, \path{testMat}, \path{normRank_testMat_self}, \path{normRank_testMat_ne}, \path{no_compatible_metric}, in \path{P0032/Folner.lean}
\item[\cref{sec:rankalg}] \path{cor_folner_finset}, \path{nontrivial_of_isSylvester}, \path{cor_counterexample_folner}, in \path{P0032/Folner.lean}
\end{itemize}
\end{small}

\end{document}